\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{booktabs,enumitem,tikz}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{16476B}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\newcommand{\PaperTitle}{Universal Hilbert sets from rounded algebraic powers}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={YURI ODAGIRI},pdfsubject={Preprint}}
\title{\bfseries \PaperTitle}
\author{\href{https://orcid.org/0009-0001-2250-1784}{YURI ODAGIRI}}
\date{Preprint \enspace$\cdot$\enspace 30 December 2026}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\G}{\mathbb G_m}
\newcommand{\K}{K_*}
\newcommand{\UH}{\mathrm{UH}}
\newcommand{\U}{\mathrm U}

\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\dd}{\mathrm d}
\newcommand{\vJ}{\mathcal J}
\newcommand{\vE}{\mathcal E}
\newcommand{\cI}{\mathcal I}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Disc}{Disc}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Div}{div}

\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[1]
\begin{document}
\maketitle
\vspace{-1em}
\begin{abstract}
For a real algebraic number $X>1$ and distinct positive integers
$D_1,\ldots,D_k$, when do the vectors
$(\fl{X^{D_1m}},\ldots,\fl{X^{D_km}})$ eventually avoid every fixed
thin set? The answer depends only on $X$ and $k$. All $k$ work unless
some positive integral power of $X$ is Pisot or Salem. In that case
$k$ must be strictly smaller than the multiplicative rank of the
conjugates of the first such power, and this suffices.
A criterion for more general sequences gives the same answer for
every bounded rounding. It characterizes uniform preservation of
the Galois permutation action on roots, with bounded field and polynomial
degrees and a common budget for height, log discriminant and log error.
The proof uses local changes of basis, the truncated Vojta inequality
over a fixed number field and the Subspace Theorem. We also compute
the largest upper density of visits to one thin set. When two coordinates
are allowed, $\fl{X^{2m}}-\fl{X^m}^2$ is eventually never a perfect power.
At infinite threshold the product of the primes occurring exactly
once in this difference has logarithm $m\log X+o(m)$. A related
estimate gives the growth of discriminants of root fields.
\end{abstract}

\section{The number of coordinates}

Put $q=(3/2)^m$. The polynomial
\[
 x^5+qx^4+q^2x^3+q^3x^2+q^4x+q^5
 =(x+q)(x^2+qx+q^2)(x^2-qx+q^2)
\]
has splitting field $\Q(\sqrt{-3})$. Replace each $q^j$ by $\fl{q^j}$.
The relative change in that coefficient is less than $(2/3)^{jm}$,
yet for all sufficiently large $m$ the splitting field has degree $120$
and the group is $S_5$. No root can then be expressed by radicals
over $\Q$. We also verify the same conclusion for $1\le m\le 10000$
in Appendix~\ref{app:checks}. Even the first two coefficients raise a question.
How often is the discrepancy $\fl{q^2}-\fl{q}^2$ a square? At $m=23$,
\[
 125949925-11222^2=129^2 .
\]
Only finitely many indices $m$ give a perfect power, even when its
exponent may vary with $m$. Both assertions follow from a single
specialization property.

Let $K$ be a number field. A \emph{thin set} in $K^k$ is any subset of a
finite union of sets of the following two kinds. One consists of the
$K$-points of a proper closed subvariety of $\A^k_K$. The other is the
image on $K$-points of a dominant generically finite morphism to $\A^k_K$
of degree at least two from an integral $K$-variety. All varieties and
maps here are defined over the indicated field. Write $\UH_K(z_\bullet)$
if, for every fixed thin set $T$, only finitely many indices $m\ge1$
satisfy $z_m\in T$. This is the \emph{universal Hilbert property}.
It counts visits, including repeated visits to one point. An integer
vector is viewed in $K^k$ via $\Q$.

For $X>1$ real algebraic and $k\ge1$ write
\[
 a_m=\fl{X^m},\qquad P_{m,k}(X)=(a_m,a_{2m},\ldots,a_{km}).
\]
Before rounding, these vectors lie on a parametrized curve. Even when
the curve is proper in the ambient space, rounding can remove every
thin-set obstruction. Density estimates for Hilbert irreducibility in
large boxes alone give no such conclusion for a prescribed sequence
of exponential growth.

A Pisot number here is a real algebraic integer greater than one whose
other conjugates all have modulus less than one. This includes the
integers $2,3,\ldots$. For a Salem number we allow modulus at most one
for the other conjugates and require equality for at least one of them.
If possible, take the least $h\ge1$ for which $\beta=X^h$ is Pisot or
Salem and put $d=[\Q(\beta):\Q]$. Define
\begin{equation}\label{eq:rank}
 r(X)=
 \begin{cases}
 \infty & \text{if there is no such power},\\
 d & \text{if $\beta$ is a nonunit Pisot number},\\
 d-1 & \text{if $\beta$ is a Pisot unit},\\
 d/2 & \text{if $\beta$ is a Salem number}.
 \end{cases}
\end{equation}

\begin{samepage}\begin{mainthm}[Threshold]\label{rph:THRESH}
Fix distinct positive integers $D_1,\ldots,D_k$. Put $a=(X^{D_i})_i$
and let $z_m$ be any integer vectors with $z_{m,i}=X^{D_i m}+O(1)$.
The following four conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $k<r(X)$.
\item $\UH_{\Q}(z_\bullet)$ holds.
\item $\UH_K(z_\bullet)$ holds for every number field $K$.
\item The uniform specialization property $\U(a)$
of Definition~\ref{rph:DEF} holds.
\end{enumerate}
When finite, $r(X)$ is the rank of the multiplicative group generated
by all conjugates of $\beta$.
\end{mainthm}\end{samepage}

Taking $D_i=i$ and rounding down gives $P_{m,k}(X)$.
The boundary $k=r(X)$ already fails, however far apart the exponents
are. One thin set captures an infinite subsequence. The symbol
$\infty$ in \eqref{eq:rank} refers only to the threshold.
Section~\ref{sec:class} identifies the residue classes responsible
for failure and counts the visits they allow.

For $X=3/2$ or $X=\sqrt[3]{7/5}$ all $k$ work, since no positive power
is an algebraic integer. For $\sqrt 2$ the first exceptional power is
$2$, so even one coordinate fails. The same happens for the golden
ratio, a quadratic Pisot unit. One coordinate fails exactly when
some positive power of $X$ is an integer or a quadratic Pisot unit.
Indeed a Salem number has degree at least four and
positive powers of a Pisot or Salem number retain its degree and type
as shown in Section~\ref{sec:class}. In contrast, $1+\sqrt3$ is a
quadratic Pisot number of norm $-2$. One coordinate works, but for
every even $m$ the two coordinates satisfy
\[
 \frac{(a_m+1)^2-(a_{2m}+1)}2=(2^{m/2})^2 .
\]
Section~\ref{rph:EDGE} gives the underlying trace identities.
The largest real root of $x^4-x^3-x^2-x+1$ has the same threshold
two. Indeed $y=x+x^{-1}$ satisfies $y^2-y-3=0$ with one root above
$2$ and the other in $(-2,2)$. The norm of $y^2-4$ in this quadratic
field is negative, so $x^2-yx+1$ remains irreducible there and gives
the required Salem conjugates.

\subsection*{Relation to earlier work}
D\`ebes and Zannier \cite[Theorems 1 and 2]{DZ} proved universality
for $2^m+m$ and, among other examples, $2^m+5^m$.
Corvaja and Zannier \cite[Theorem 4 and Corollary 3]{CZ}
characterized universal Hilbert sets arising from integral power sums
with positive integral bases, including sums with multiplicatively
independent bases. In the present problem the error introduced by
rounding generally has no prescribed recurrence, and several
coordinates can come from powers of just one base. Zannier's
theorem on covers satisfying the pullback condition
\cite[Theorem 1]{Z} gives irreducibility along a coset of finite
index in a dense cyclic subgroup. Here the aim is to control every
sufficiently late index of the rounded sequence for each fixed cover.

Bary-Soroker, Garzoni and Matei \cite[Theorem 1.1]{BGM}
prove density-one irreducibility under GRH and a pullback condition
for a fixed polynomial specialized at integer bases of absolute value
greater than one, with independently varying exponents.

For ordinary power sums with distinct positive exponents,
Mel\'anov\'a, Sturmfels and Winter \cite[Proposition 3]{MSW}
prove dominance and reducedness of the general fiber of the expected
dimension for $p\le d$, with $p$ sums in $d$ variables.
For $p<d$ we need geometric integrality. We also treat
reciprocal pairs and a prescribed product.

Exponential proximity to integers forces a Pisot power for a single
algebraic base by Corvaja and Zannier \cite[Theorem 1]{CZapprox}.
Kulkarni, Mavraki and Nguyen \cite[Theorem 1.4]{KMN} treat linear
combinations with coefficients of sublinear logarithmic height.
We ask when integer approximations within a growing window can lift to
a finite cover. Even bounded conjugate contributions matter for this
question, hence the occurrence of Salem numbers.

For rational nonintegral bases, \cite[Corollary 3.1]{YO} proves
nonvanishing of polynomials of small height in the floors and the
underlying rational power. We adapt the local change of basis to
allow different approximations at different places. Nonvanishing
alone only excludes proper closed sets. To treat covers, we use the
truncated Vojta inequality \cite[Theorem A]{VJT} on a single model
of the covering field. A function with a pole on a ramified divisor then
has small total denominator away from finitely many places. Applying
the Subspace Theorem to spaces containing powers of this function
forces the cover to be \'etale on a torus times affine space. This
reduces the problem to power maps on the torus. The number field in
this argument stays fixed. Moving fields enter later through a trace
construction.

\paragraph{How the proofs fit together.}
Theorem~\ref{rph:TUPLE} reduces the problem to a geometric test
in each residue class. One can go directly to Section~\ref{sec:class}
for the computation of the threshold from this test.
Figure~\ref{fig:proof} locates each implication of the criterion.
The following examples use the same criterion with different centers.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Centers & What determines the answer? & Section\\
\midrule
$X^{D_i m}$, distinct $D_i$ & number of coordinates & \ref{rph:SPARSETHRESH}\\
$\sum_j A_{ji}X^{jm}$ & rational row conditions & \ref{rph:COEFFICIENTS}\\
$X^{m+i}$, $0\le i<k$ & overlap within a residue class & \ref{rph:SHIFTS}\\
$\alpha_i b^m$, $b$ an integer & independence of $1,\alpha_1,\ldots,\alpha_k$ & \ref{rph:DIGITS}\\
\bottomrule
\end{tabular}
\end{center}

Section~\ref{rph:SIMPLE} returns to the height argument of
Section~\ref{sec:poles}. Adding one divisor lets us estimate prime
multiplicities for polynomial values at the same integer points.
We apply the estimate to the floor difference above and to the
discriminants of the root fields of the two rounded quintics in
Section~\ref{rph:GROUP}.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,>=Latex,line width=.65pt,
 stage/.style={draw=ink,rounded corners=2pt,align=center,inner sep=5pt}]
\node[stage] (g) at (0,0) {geometric test\\in every class};
\node[stage] (u) at (5.5,0) {uniform\\specialization};
\node[stage] (v) at (10.85,0) {thin-set avoidance\\for the floors over $\Q$};
\draw[->] (g) -- (u) node[midway,above]
    {\S\S\ref{sec:generic}--\ref{sec:uniform}};
\draw[->] (u) -- (v) node[midway,above] {\S\ref{sec:U}};
\draw[->] (v.south) -- ++(0,-.60) -| (g.south);
\node[fill=white] at (5.5,-1.18) {\S\ref{rph:NEC}, by contraposition};
\end{tikzpicture}
\caption{The tuple criterion. Follow the top arrows for sufficiency.
For necessity, a failed geometric test in one class gives a fixed
thin set containing an infinite subsequence.}
\label{fig:proof}
\end{figure}

\section{Uniform specialization}\label{sec:U}
Let $\alpha_m\in\R^k$ be a sequence of centers, and write
$z^0_m=(\fl{\alpha_{m,i}})_i$. The special case
$\alpha_{m,i}=a_i^m$ for a tuple $a$ of real algebraic numbers
$a_i>1$ (possibly repeated) will be denoted by the tuple itself.
For $z\in\Z^k$ put
\[
 L_m(z)=\log\max(1,\max_i\abs{z_i-\alpha_{m,i}}),\qquad
 d(K)=\frac{\log\abs{\Disc K}}{[K:\Q]} .
\]
We use the absolute logarithmic projective height $h$ of a nonzero
coefficient vector for a polynomial. For an algebraic number $u$ we
use $h(u)=h([1:u])$. We distinguish the height function from the
integer exponent $h$ in \eqref{eq:rank} by its argument.

\begin{definition}\label{rph:DEF}
Property $\U(\alpha)$ uses the following order of choices.
\[
 \underbrace{\forall\,B,D\ge1}_{\text{degree bounds}}
 \quad\underbrace{\exists\,\eta>0,\ m_0\ge1}_{\text{uniform constants}}
 \quad\underbrace{\forall\,m\ge m_0,\ z,\ K,\ F}_{\text{specializations}} .
\]
Here $B,D,m_0,m$ are integers. For every $z\in\Z^k$, number field
$K$ with $[K:\Q]\le B$ and polynomial $F\in K[Y_1,\ldots,Y_k,H]$,
we require the conclusion below whenever
\begin{gather*}
 1\le\deg_H F\le\deg F\le D,\quad
 F\ \text{separable in }K(Y)[H],\\
 L_m(z)+h(F)+d(K)\le\eta m.
\end{gather*}
\emph{Conclusion.} The polynomial $F(z,H)$ retains its $H$-degree and separability.
There is a bijection of the two root sets conjugating the image of
the absolute Galois group of $K(Y)$ onto the image of the absolute
Galois group of $K$ on the specialized roots.
\end{definition}

Here $\deg F$ counts all variables together. Reducible and nonmonic
polynomials are allowed. The identification is of permutation groups,
with no requirement of equality of splitting fields. We obtain no
numerical value of $\eta$ or $m_0$.

For $I\subseteq\Z_{\ge1}$ write $\U_I(\alpha)$ if the time
quantifier is restricted to $m\in I$. We will use three elementary rules.
\begin{itemize}
\item Bounded changes of the centers preserve $\U_I$. If their
distance is at most $C$, then $L_m$ changes by at most $\log(1+C)$.
Halve $\eta$ and increase the cutoff.
\item A finite union of sets of times with this property also has it.
Take the minimum of the constants and maximum of the cutoffs.
\item On $I_c=\{m:m\equiv c\bmod M\}$, $0\le c<M$, the property
is equivalent to $\U$ for the reindexed centers $\alpha_{Mn+c}$.
Indeed $Mn\le Mn+c\le 2Mn$ for $n\ge1$.
\end{itemize}

\begin{proposition}\label{rph:AVOID}
Suppose $\U_I(\alpha)$ holds. For every fixed thin set $T\subset K^k$ there
is $c_T>0$ such that for all sufficiently large $m\in I$,
\[
 \inf_{z\in T\cap\Z^k}\max_i\abs{z_i-\alpha_{m,i}}>\exp(c_T m).
\]
The infimum of the empty set is $+\infty$.
\end{proposition}
\begin{proof}
\emph{From thin sets to polynomial tests.}
For a nonzero equation $A(Y)$ apply degree preservation to $A(Y)H-1$ or $A(Y)H$.
For a generically finite map in the definition of thinness, cover
its source by finitely many nonempty affine opens. On each open
choose a regular function outside $K(Y)$, where $Y$ denotes the
target coordinates. Such a function exists since otherwise the
whole fraction field would lie in $K(Y)$. Clear denominators in
its minimal polynomial. This gives an equation of degree at least
two in $H$, irreducible over $K(Y)$, which holds on the entire
open. Each rational lift in this open gives a $K$-root after
specialization, impossible by preservation of degree and transitivity.

\smallskip\noindent\emph{From a root test to a thin set.}
Remove the zero locus of the content of such an equation.
The primitive part defines an integral affine hypersurface by Gauss's
lemma. Its generic coordinate ring is the field obtained by adjoining
a root over $K(Y)$, of the indicated degree. This proves thinness
of the rational-root locus, including the discarded closed set.
For a finite Galois extension a primitive element realizes the regular
action, so degree and action preservation apply to this test as well.

\smallskip\noindent\emph{The avoidance radius.}
Use the finitely many resulting tests and let $\eta>0$ be the
minimum of their specialization constants. Set $c_T=\eta/4$.
The fixed heights and $d(K)$ fit in the margin $\eta m/2$ for large
$m$. Every distance in the infimum then exceeds $\exp(2c_Tm)$,
giving the strict inequality even after taking the infimum.
\end{proof}

To prove $\U_I$ for any centers, we can work with little-oh bounds.
If it fails, fix $B,D$ witnessing the failure. For $j=1,2,\ldots$
take $\eta=1/j$ and a cutoff beyond the previous time. Keep the
field, polynomial and point witnessing failure at the chosen $m\in I$.
At these strictly increasing times we have
\begin{equation}\label{eq:small}
 L_m(z_m)=o(m),\qquad h(F_m)=o(m),\qquad d(K_m)=o(m)
\end{equation}
by nonnegativity. On every subsequence we retain the actual time $m$
as denominator. Once the degree and a nonzero coefficient position
are fixed along a subsequence, scaling that coefficient to one makes
every coefficient have height $o(m)$.
\section{A criterion for tuples}\label{sec:criterion}

\subsection{Comparing local approximations}\label{rph:TOR}
Choose a finite Galois extension $\K/\Q$ inside $\C$ containing all
conjugates of the entries of the power tuple $a$. For places of a number field $K$ over $p$ use
absolute values with the usual value on $\Q$ raised to
$[K_v:\Q_p]/[K:\Q]$, also at infinity. Thus
$h([x])=\sum_v\log\norm{x}_v$ for the maximum norm, and
$\sum_v\log|b|_v=0$ for $b\ne0$. Write $\log^+ r=\log\max(1,r)$.
For fixed rational expressions in finitely many elements of height
$o(n)$ the resulting heights are $o(n)$ wherever defined. This follows
from subadditivity for products, invariance under inversion and the
sum bound with additive constant $\log 2$. We will also use the
corresponding $O(n)$ statement.

\paragraph{One power per coordinate.}
Take a positive multiple $M$ of the exponent of the torsion subgroup
of the multiplicative group generated by the conjugates. Their $M$-th
powers generate a free group with basis $g_1,\ldots,g_s$, $s\ge1$.
Work in a residue class
\[
 m=Mn+c,\quad 0\le c<M,\qquad t_n=(g_1^n,\ldots,g_s^n)\in\G^s(\K).
\]
For $u\in\Z^s$ abbreviate $\prod_jg_j^{u_j}$ to $g^u$, and use the same
convention for $t^u$. For each infinite place $v$ of $\K$ represented
by $\sigma_v\in\Gal(\K/\Q)$ define
\[
 (P_v(t))_i=\sigma_v^{-1}(a_i^c)t^{u(i,v)},\qquad
 g^{u(i,v)}=\sigma_v^{-1}(a_i^M).
\]
Either representative of a complex place gives the same expression
because the $a_i$ are real. At finite places put $P_v=0$.
For $L_m(z)=o(m)$ the error $z-P_v(t_n)$ has local norm at most
$e^{o(n)}$ at infinity and at most one at finite places.
Every term of $P_v$ grows at $v$.

\paragraph{Allowing several terms.}\label{rph:CENTER}
Now allow general centers. The field $\K$ can be any fixed finite
Galois extension of $\Q$ in $\C$. Use a common $M$ and a free, Galois-stable
group $\langle g_1,\ldots,g_s\rangle\subset\K^\times$ with the
displayed elements as basis. For each representative $0\le c<M$
suppose that a vector $P_*(t)$ of Laurent polynomials over $\K$ satisfies
\[
             \alpha_{Mn+c}=P_*(t_n)+O(1).
\]
Here $P_*(t_n)$ is real in the chosen embedding. A constant term is
allowed. Write $P_*(t)=\sum_u p_{*,u}t^u$. For an infinite place define
$P_v$ by the rule
\[
 p_{v,u}=\sigma_v^{-1}(p_{*,\sigma_v u}),
 \qquad g^{\tau u}=\tau(g^u)
 \quad(\tau\in\Gal(\K/\Q)).
\]
Continue to take $P_v=0$ at finite places.
The rule is unambiguous. The sequences $(g^{nu})_n$ for distinct $u$
are linearly independent by the Vandermonde determinant, so real values
force conjugate terms to have conjugate coefficients.
Conversely the same formulas apply to any equivariant family at
infinity, by taking the identity chart as $P_*$.

In this setting the error bounds just proved still hold, since
$\sigma_v P_v(t_n)=P_*(t_n)$ at infinity. Work on each class
with the exact centers $P_*(t_n)$, which have size at most
$e^{O(n)}$. A term may now stay bounded at its own place.
Only the places where it grows enter the comparison.

Write $P_v(t)=\sum_u p_{v,u}t^u$, filling missing coefficients by zero.
At places where the same character grows, compare the coefficients by
forming the subspace
\begin{equation}\label{eq:W}
 W=\operatorname{span}_{\K}
 \{p_{v,u}-p_{w,u}: |g^u|_v>1,\ |g^u|_w>1\}\ \subset\K^k .
\end{equation}
Only exponents occurring at some place and places at infinity or where
a $g_j$ fails to be a unit need be considered. For $\tau\in\Gal(\K/\Q)$
use $|x|_{\tau v}=|\tau^{-1}x|_v$.
The representative $\sigma_v\tau^{-1}$ gives
$p_{\tau v,\tau u}=\tau(p_{v,u})$. This also holds at finite places.
Thus $W$ is Galois stable and has a rational basis by uniqueness of
reduced row echelon form.

Set $l=\dim W$. Choose a rational surjection $\pi:\K^k\to\K^{k-l}$
with kernel $W$, and extract $l$ original coordinates by $J$ such that
$J|_W$ is an isomorphism. Then $(\pi,J)$ is invertible. For each
occurring $u$ let $C_u$ be the common value of $\pi p_{v,u}$ at
all places of growth. Set $C_u=0$ if there are none. Put
\[
 P(t)=\sum_u C_u t^u,\qquad Z_n=Jz.
\]

\begin{lemma}\label{rph:SMALL}
For integer vectors $z$ with $L_m(z)=o(m)$,
\[
 b_n=\pi z-P(t_n)\in\Q^{k-l},\qquad h([1:b_n])=o(n).
\]
For uniformly bounded errors $z_i-\alpha_{m,i}$, only finitely many $b_n$ occur.
\end{lemma}
\begin{proof}
If $C_u\ne0$, $g^u$ is integral, since growth at a finite place would
force $C_u=0$. Equivariance makes $P(t_n)$ rational and the finitely
many coefficients give uniformly bounded denominators. At infinity
$P(t_n)-\pi P_v(t_n)$ contains only terms of bounded size at $v$.
This gives the height assertion and, in the bounded case, finiteness.
\end{proof}

\subsection{The geometric condition}\label{rph:GEOM}
Write $[N]t=(t_1^N,\ldots,t_s^N)$. For the data in residue class $c$
consider the condition
\begin{equation*}\tag{$\mathrm G_c$}\label{eq:G}
 \begin{gathered}
 \text{For every $N\ge1$, the map $P\circ[N]\colon\G^s\to\A^{k-l}$}\\
 \text{is dominant with integral geometric generic fiber.}
 \end{gathered}
\end{equation*}
The fiber is taken over an algebraic closure of the target function
field. Equivalently, over algebraically closed constants the pullback
embeds the target function field as a relatively algebraically closed
subfield of the source function field. To see this, write $T\subset H$
for this inclusion in the dominant case. Integrality of the geometric
generic fiber is equivalent to $H\otimes_T\bar T$ being a domain.
Indeed scalar extension is flat, so passage from the affine ring to
its fraction field both preserves and detects this condition.

\smallskip\noindent\emph{The field criterion.}
Work in an algebraic closure of $H$. If $T$ is relatively algebraically
closed in $H$, a $T$-basis of $H$ stays independent over $\bar T$.
Otherwise take a shortest dependence and normalize one coefficient to
one. Subtracting any conjugate over $H$ gives a shorter relation.
Hence all coefficients are fixed and lie in $H$ by characteristic
zero. They are therefore in $T$, a contradiction. This independence
embeds the tensor product in the common overfield. Conversely, a
proper finite subextension of $H/T$ splits over $\bar T$, giving zero
divisors in the tensor product. For $l=k$ the target is a point and
the condition is automatic.

\smallskip\noindent\emph{Restoring the other coordinates.}
Adding independent variables $Z=(Z_1,\ldots,Z_l)$, translating by
a constant vector $b$ and changing target coordinates gives the same
test for
\begin{equation}\label{eq:Psi}
 \Psi_b([N]t,Z)=(\pi,J)^{-1}(P([N]t)+b,Z).
\end{equation}
Here is a field argument that also permits extension of the
constants before choosing $b$. Write $Y=P([N]t)$ and start with
the given embedding of $\K$ in $\C$. Suppose $Y$ is algebraically
independent over $\C$ and $\C(Y)$ is relatively algebraically closed
in $\C(t)$. For any field $F$ over $\K$, a proposed polynomial
relation over $F$ involves just finitely many constants. The subfield
they generate over $\K$ embeds in $\C$ over $\K$, so the relation is
trivial.

If $x\in F(t)$ is algebraic over $F(Y)$, include the
coefficients of $x$ and its equation in this subfield, say $B$.
In $\C(t)$ the image of $x$ is a rational function of $Y$. A coprime
presentation in $Y$ with one denominator coefficient fixed to $1$
is unique. Its coefficients are fixed by all automorphisms of $\C$
over $B$ and hence lie in $B$. Indeed $B$ is countable, so a
transcendental element can be moved by permuting a transcendence
basis and an algebraic element outside $B$ has a distinct conjugate.
It follows that $x\in F(Y)$.

Apply this result with constants $F(Z)$. The coordinates of
$\Psi_b$ generate $F(Z)(Y)$ over $F$, since the change of variables
in the target is invertible. They are independent since the $Z_i$
are free and $Y$ is independent over $F(Z)$. Conversely it suffices
to assume the test for $\Psi_b$ with $F=\C$ and one prescribed $b$.
Projection recovers $Y$ after subtraction of $b$, so it is independent.
An $x\in\C(t)$ algebraic over $\C(Y)$ now lies in $\C(Z)(Y)$.
Keep the coefficients of $x$ fixed and embed the field generated
over $\K$ by them and the finitely many coefficients of this
expression in $Y$ into $\C$. This gives $x\in\C(Y)$.
Figure~\ref{fig:split} shows how the two parts of $z$ enter this map.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,>=Latex,box/.style={draw=ink,rounded corners=2pt,
 inner sep=5pt,align=center},every path/.style={line width=.55pt}]
\node[box] (in) at (0,0) {integer point\\$z$};
\node[box] (a) at (4.2,.83) {$\pi z=P(t_n)+b_n$\\$h([1:b_n])=o(n)$};
\node[box] (b) at (4.2,-.83) {$Z_n=Jz$\\local models $JP_v(t_n)$};
\node[box] (out) at (9.5,0) {$z=\Psi_{b_n}(t_n,Z_n)$};
\draw[->] (in.east) -- (a.west) node[midway,above left] {$\pi$};
\draw[->] (in.east) -- (b.west) node[midway,below left] {$J$};
\draw[->] (a.east) -- ([yshift=3pt]out.west);
\draw[->] (b.east) -- ([yshift=-3pt]out.west);
\end{tikzpicture}
\caption{For $m=Mn+c$ and $L_m(z)=o(m)$, compare $p_{v,u}$ and
$p_{w,u}$ for each fixed $u$ such that $g^u$ grows at both places.
All differences lie in $\ker\pi$. As $(u,v,w)$ varies, their images
under $J$ span all $l$ directions. The right-hand arrows recombine the two
coordinates by $(\pi,J)^{-1}$.}\label{fig:split}
\end{figure}

\begin{samepage}\begin{mainthm}[Tuple criterion]\label{rph:TUPLE}
For the centers $\alpha$ of Section~\ref{rph:TOR}, including every
power tuple $a$, the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Condition \eqref{eq:G} holds in every residue class $c$.
\item $\UH_\Q(z^0_\bullet)$ holds.
\item $\UH_K(z^0_\bullet)$ holds for every number field $K$.
\item $\U(\alpha)$ holds.
\end{enumerate}
In \textup{(ii)} and \textup{(iii)} one may replace the floors by
any one sequence of integer vectors with uniformly bounded errors.
\end{mainthm}\end{samepage}
We prove necessity below and sufficiency in Section~\ref{sec:uniform}.
Consequently the test is independent of the auxiliary choices.
Two cases where it succeeds automatically are given in
Proposition~\ref{rph:FULL}.

\begin{theorem}[Visits by residue class]\label{rph:RATE}
For a sequence of centers as in Section~\ref{rph:TOR}, let $I$
be the union of the classes satisfying \eqref{eq:G}. Then $\U_I(\alpha)$
holds. For any fixed $C$ there is a single thin set over $\Q$ containing
every $z\in\Z^k$ with
\[
        \max_i |z_i-\alpha_{m,i}|\le C
        \quad\text{at any }m\notin I.
\]
In particular, if $b$ of the $M$ classes fail and $z_m$ is any bounded
rounding, every thin set $T$ over $\Q$ satisfies
\[
 \#\{1\le m\le H:z_m\in T\}\le (b/M)H+O_T(1).
\]
For one such $T$ the count is $(b/M)H+O(1)$. Thus $b/M$ is the largest
upper density of visits to a fixed thin set.
\end{theorem}

On a successful class use $n$ as the index and $P_*(t_n)$ as the
center. This model has period one. Sufficiency on that class and
the finite union rule give $\U_I(\alpha)$. On each failed class,
Section~\ref{rph:NEC} gives a thin set containing the entire window
of width $C$. Their union is thin and accounts for all $b$ failed
times in every complete block of $M$ times. For any fixed bounded
rounding, take $C$ to be its error bound. Proposition~\ref{rph:AVOID}
allows only finitely many visits on $I$ to any fixed thin set,
including this union. The final incomplete block contributes at most $M$ visits.

\begin{proposition}[Finite test]\label{rph:KUM}
In each residue class choose one rational projection with kernel $W$.
After the test for $N=1$ succeeds, condition \eqref{eq:G} reduces to
finitely many tests for powers in the function field of that fiber.
\end{proposition}
\begin{proof}
Two choices of projection differ by a change of target coordinates.
We first translate integrality into a degree test, then reduce the
exponent to a finite list of primes.

\smallskip\noindent\emph{Degree of the pullback.}
Use $T\subset H$ as above for $N=1$, and set
$C_0=\bar T$ and $L=\operatorname{Frac}(H\otimes_T C_0)$.
The pullback of $[N]$ adjoins roots $y_j^N=t_j$ of the torus
coordinates. Its algebra is free of rank $N^s$ by successive monic
division and is \'etale since each $Ny_j^{N-1}$ is a unit.
This description commutes with scalar extension. Over $H$ the algebra
is the rational function field in the $y_j$. Indeed every nonzero
polynomial in them divides a nonzero polynomial in the $y_j^N$ by
taking the product over changes of lifts.

By freeness the algebra on the geometric generic fiber embeds into
its localization over $L$. Thus it is integral precisely when
adjoining a tuple of roots to $L$ gives a field of degree $N^s$.
In fact evaluation at such a tuple is a surjection from the
localized algebra onto this field. That degree is the order of the
group acting on the roots, a subgroup of $\mu_N^s$.
A character $u$ is trivial on the subgroup exactly when $y^u\in L$,
equivalently when $t^u$ is an $N$-th power in $L$, since $\mu_N\subset L$.
A proper subgroup has a nontrivial annihilating character.
This proves the criterion $t^u\in L^{\times N}\Rightarrow u\in N\Z^s$.

\smallskip\noindent\emph{Reduction to prime exponents.}
It suffices to check injectivity of
\[
 (\Z/p\Z)^s\longrightarrow L^\times/L^{\times p},
 \qquad u\longmapsto t^u
\]
for primes $p$. If $p\mid N$ and $t^u=v^N$, write $u=pu'$.
Then $t^{u'}/v^{N/p}\in\mu_p$ is itself an $(N/p)$-th power
in $C_0$, allowing induction on $N$.

\smallskip\noindent\emph{Which primes remain?}
Take as rows of an integer matrix
the vectors $(v(t_1),\ldots,v(t_s))$ for homomorphisms
$v\colon L^\times\to\Z$. The intersection of the kernels of these
homomorphisms on $L^\times$ is $C_0^\times$. Constants are divisible. For a nonconstant $x$ extend $x$ to a
transcendence basis over $C_0$ and let $D$ be generated over $C_0$
by the remaining elements. The extension $L/D(x)$ is finite.
Take its norm followed by numerator degree minus denominator degree
in $x$. This homomorphism takes $x$ to $[L:D(x)]$.

Rank less than $s$ gives a primitive integral relation with constant
product, so injectivity fails at every prime. Otherwise choose a
nonzero maximal minor. For primes not dividing it, the selected rows
already give injectivity modulo $p$. This leaves just the prime
divisors of the minor and the nonzero vectors in $(\Z/p\Z)^s$ for
each of them.

\smallskip\noindent\emph{An alternative using divisors.}
Take a transcendence basis of $L/C_0$ and use the
standard affine charts of a product of projective lines, with
coordinate either $z$ or $1/z$ for each basis element $z$.
Normalize the polynomial rings of these charts in $L$. Since
$L$ is finite separable over the rational function field, these
normalizations are finite and have fraction field $L$. Use one
row for every height-one prime in every chart. Repetition of a
divisor does not affect the test.

A function of order zero everywhere belongs to every one of these
rings by normality. Their intersection is $C_0$. Indeed, every
valuation ring in $L$ containing $C_0$ contains a whole chart ring
by the choice between $z$ and $1/z$, hence also its normalization.
If $x\in L$ is nonconstant it is transcendental over $C_0$.
A valuation ring of $L$ dominating $C_0[x^{-1}]_{(x^{-1})}$
exists by \cite[Tag 00IA]{Stacks} and excludes $x$.
Only finitely many rows are nonzero, since on each chart the primes
where a function or its inverse has a pole are among the minimal
primes of their respective denominators.

At a remaining prime $p$,
the product $t^u$ is a $p$-th power exactly when its divisor is divisible
by $p$ and the quotient divisor is principal. Indeed, dividing by the
$p$-th power of a function with that divisor leaves a constant.
\end{proof}

\subsection{Necessity and descent}\label{rph:NEC}
Suppose \eqref{eq:G} fails for $c,N$. Use any bounded rounding, take
$n$ divisible by $N$, and pass by Lemma~\ref{rph:SMALL} to an infinite
subsequence with $b_n=b$. All these points come from
$V=\G^s\times\A^l$ via $\Phi(t,Z)=\Psi_b([N]t,Z)$, with preimages
$((g_j^{n/N})_j,Z_n)$. If $\Phi$ is not dominant we have a proper
closed set. Otherwise $\overline\Q(V)$ contains an element of degree
at least two over $\overline\Q(Y)$. Choose a number field $K\supseteq\K$
defining its expression and the coefficients of its minimal polynomial.
The degree is unchanged over $K(Y)$ by irreducibility over
$\overline\Q(Y)$. Appendix~\ref{app:checks} gives a direct argument
that works over $\K$ itself.

Let $C$ be the finite normalization of $K[Y]$ in the resulting
intermediate field. Each element of $C$ lies in $K(V)$ and is integral
over $K[V]$ via $\Phi^*$. Since $K[V]$ is normal we have $C\subset K[V]$.
Thus the factorization
\[
 V\longrightarrow\Spec C\longrightarrow\A_K^k
\]
holds on \emph{all} of $V$.
No genericity assumption on the chosen subsequence is needed.

Intersection with $\Q^k$ preserves thinness for a finite extension
$K/\Q$. For clarity, the restriction of scalars argument of
\cite[Proposition 3.2.1]{Serre} works as follows. For a closed
exceptional locus one uses a product of conjugate equations.
On the resulting open $U$ over $\Q$, take the Weil restriction
of the finite \'etale cover and pull back along the diagonal from
$U$. Over a normal closure this is the fiber product of the conjugate
covers. Rational points of this pullback encode $K$-lifts. In particular,
a component of degree one would give a rational section of the original
cover by adjunction, impossible for a nontrivial function field extension.

Appendix~\ref{app:checks} gives a proof for the exact convention on
integral sources used here, by descent of polynomial tests on all
rational points. This proves necessity and works with any number
field in place of $\Q$.

\paragraph{Capturing an entire class.}
Fix the error bound $C$. If \eqref{eq:G} fails at $N$, the same
failure holds with the initial index $c$ replaced by $Mj+c$ for
any $j\ge0$. Indeed every $p_{v,u}$ is multiplied by the same
nonzero factor $g^{ju}$ at the new origin. The span $W$ is unchanged
and the new $P$ is $P(t_j\,\cdot)$, where $t_j=(g_i^j)_i$.
Over $\C$ multiply the torus variables by an $N$-th root of this point.
This change of variables identifies the two pullbacks by $[N]$.

Use the preceding normalization argument for each of the $N$ starting
indices $Mj+c$ with $0\le j<N$. For each start apply it to every
shift in Lemma~\ref{rph:SMALL}. These shifts form a finite set even
when all integer points of the window are considered at once. In fact
every such point differs from the floor vector by one of finitely
many integer vectors, so finitely many translated floor sequences
cover all the windows. The union of the resulting thin sets therefore
contains the whole window in this class. A final finite union over
the failed classes gives the asserted set in Theorem~\ref{rph:RATE}.

\section{Genericity from local changes of basis}\label{sec:generic}

Keep $c$ fixed and suppose $L_m(z)=o(m)$. We shall prove that
$(t_n,Z_n)$ eventually escapes every polynomial relation over a field
of small parameters. At the same time we will obtain a strictly
positive weight for every nonzero nonunit of the corresponding Laurent ring.
These two conclusions use the full span of the projected differences
$J(p_{v,u}-p_{w,u})$ in \eqref{eq:W}.

Choose a finite set $S$ of places of $\K$ containing the archimedean
places and every place where some $g_j$ is not a unit. We may enlarge
$S$ by a fixed finite set. Write
\[
 \lambda_v(u)=\log|g^u|_v,\qquad Q_v=JP_v,\qquad U_v=Z-Q_v(t).
\]
Thus $U_v(t_n,Z_n)$ has norm at most $e^{o(n)}$ at $v$.
For $l=0$ all multi-indices in these affine variables are empty.

\subsection{Small parameters}\label{rph:PARAM}
Take a fixed finite tuple of varying parameters $\gamma_n\in\K^b$
of height $h([1:\gamma_n])=o(n)$. Among the Zariski closures over
$\K$ of infinite subsequences choose a minimal one by Noetherianity.
It is integral with reduced structure, since some irreducible component
contains infinitely many terms. Pass to that subsequence and denote the
function field of the closure by $E$, taking $E=\K$ when there are no
parameters. We call a sequence \emph{generic} on a variety if it
eventually avoids every fixed proper closed subset. Our parameter
sequence is generic. Each fixed nonzero element of $E$ is therefore
defined and nonzero eventually, with value of height $o(n)$.
Each fixed finite list of elements of $E$ can be evaluated
simultaneously for all sufficiently large $n$. We never require
a common cutoff for all of $E$.

\begin{lemma}[Moving bases]\label{rph:MOVE}
Let $d\ge1$ and let $x_n\in\K^d$ have entries of height $O(n)$ and satisfy
\[
 \sum_{v\notin S}\log^+\norm{x_n}_v=o(n).
\]
Assume that every fixed nonzero row in $E^d$, evaluated at
$\gamma_n$, gives an eventually nonzero linear combination of $x_n$.
For any fixed $A_v\in\mathrm{GL}_d(E)$, $v\in S$,
\begin{equation}\label{eq:move}
 \liminf_n\frac1n
 \sum_{v\in S}\sum_{i=1}^d\log|(A_v(\gamma_n)x_n)_i|_v\ge0 .
\end{equation}
\end{lemma}

\begin{proof}
We derive the form needed here directly from fixed forms. For a
moving hyperplane formulation in terms of the height of the point,
see \cite[Theorem 2.8]{GW}. In dimension one the assertion follows
from the product formula, the outside bound and the small heights of
the multipliers. For $r\ge2$, the Subspace Theorem in the normalization
of \cite[\S1.1, (1.1)]{EF} puts all nonzero $X\in\K^r$ satisfying
\begin{equation}\label{eq:st}
 \sum_{v\in S,i}\log|L_{v,i}(X)|_v+
 r\sum_{v\notin S}\log\norm X_v\le -\delta h([X])
\end{equation}
in a finite union of proper linear subspaces. Here $\delta>0$ and
at each $v$ the $r$ independent forms over $\K$ are fixed.
The plus sign comes from moving $r h([X])$ to the left after
subtracting $r\log\norm X_v$ at each $v\in S$.

For $u\ge0$ let $V_u$ be the $\K$-span in $E$ of all monomials of
total degree at most $u$ in the matrix entries, including $1$, and put
$s_u=\dim V_u$. Polynomial growth and monotonicity give
$s_{u+1}/s_u\to1$ along a subsequence, since a uniform gap would
give exponential growth. For fixed $u$, form $X$ by multiplying each
entry of $x_n$ by every evaluated member of a basis of $V_{u+1}$.
No fixed hyperplane contains infinitely many of these $r=d s_{u+1}$
dimensional vectors, by basis independence and our assumption on $x_n$.

At $v$ multiply each transformed row by a basis of $V_u$. The resulting
$d s_u$ forms in $X$ have fixed coefficients in $\K$. They are independent
by $E$-independence of the rows and $\K$-independence of the multipliers.
Complete by coordinate forms. The outside positive logarithms still sum
to $o(n)$ for fixed $u$. If the sum in \eqref{eq:move} before division
were at most $-\epsilon n$ infinitely often, the limsup along those
indices of the left side of \eqref{eq:st} divided by $n$ would be at most
\[
 -\epsilon s_u+C(s_{u+1}-s_u).
\]
Indeed a fixed nonzero multiplier has absolute local log of size $o(n)$
by the height bounds on it and its inverse. Each extra coordinate has
only the original entry's $O(n)$ cost to leading order, so $C$ depends
on $d,S$ and the original height bound, independently of $u$.
Fix $u$ making this upper bound negative. Since $h([X])=O_u(n)$, a
sufficiently small fixed $\delta>0$ gives \eqref{eq:st} infinitely
often, a contradiction.
\end{proof}

\subsection{One row at a time}\label{rph:EXCH}
Set $R=E[t_1^{\pm1},\ldots,t_s^{\pm1},Z_1,\ldots,Z_l]$.
Choose an integer $L\ge1$ at least the largest absolute coordinate
of any exponent in any $Q_v$. For a multi-index $I\in\Z_{\ge0}^l$
let $|I|=\sum_i I_i$.

\begin{lemma}[Genericity]\label{rph:GEN}
Each nonzero element of $R$ is eventually nonzero at $(t_n,Z_n)$,
with its coefficients evaluated at $\gamma_n$.
\end{lemma}
\begin{proof}
If a relation holds infinitely often, choose a minimal closure of the
triples $(\gamma_n,t_n,Z_n)$ on that subsequence. It dominates the
original parameter closure by genericity, so $E$ embeds in its function
field. In that field take a nontrivial Laurent relation of least total
$Z$-degree $d$. Choose $B$ so large that the family
\begin{equation}\label{eq:box}
 t^u Z^I,\qquad |I|\le d,\qquad
 \pm u_j+L|I|\le B\quad(1\le j\le s)
\end{equation}
contains the whole support. Both substitutions between $Z$ and $U_v$
preserve the span before imposing relations. Each replacement of a
factor by a term of $Q_v$ lowers the affine degree by one and increases
each signed exponent by at most $L$.

\smallskip\noindent\emph{One index set for all places.}
Take a basis of the image over $E$ in increasing order of affine degree.
All rows of degree less than $d$ are independent by minimality. They
span a space $W_{<d}$ in which their translated rows are another basis,
by a unitriangular change. Each degree-$d$ row agrees with its translate
modulo $W_{<d}$. Thus one index set $\mathcal B$ gives a basis in the
original coordinates and in every translated system. This argument
requires no invariance of the ideal of relations under translation.

Apply Lemma~\ref{rph:MOVE} with $x_n$ the original basis evaluated on
the triples. Its entries have height $O(n)$ and are integral outside
$S$, and every fixed nonzero combination is eventually nonzero by the
minimal closure. At $v$ the translated row $t^u U_v^I$ has log absolute
value at most $n\lambda_v(u)+o(n)$ whenever nonzero. The total leading
coefficient for the common basis vanishes by the product formula.

\smallskip\noindent\emph{One exchange at a single place.}
There is an index $(u_0,I_0)$ outside $\mathcal B$, necessarily of
degree $d$. Expand its translated row at each place in the local basis.
If the coefficient of $(u,I)$ is nonzero at $v$ as an element of $E$,
we may replace the corresponding basis row there. The other
places keep their bases.
\[
 \begin{array}{@{}lll@{}}
 \toprule
  & \text{Exchange} & \text{Change in the leading bound}\\
 \midrule
 v & t^u U_v^I\longmapsto t^{u_0} U_v^{I_0}
   & n\bigl(\lambda_v(u_0)-\lambda_v(u)\bigr)\\
 w\ne v & \text{none} & 0\\
 \bottomrule
 \end{array}
\]
The new total cannot be negative by \eqref{eq:move}, so
\begin{equation}\label{eq:exchange}
 \lambda_v(u)\le\lambda_v(u_0).
\end{equation}

\smallskip\noindent\emph{Comparing places in degree $d$.}
For degree-$d$ rows the coefficients are independent of $v$ by
uniqueness in the quotient by $W_{<d}$. A nonzero one therefore
satisfies \eqref{eq:exchange} everywhere, with equality outside $S$.
The product formula forces equality everywhere. Hence $g^{u-u_0}$ is
a unit with all conjugates of modulus one and is a root of unity
by Kronecker's theorem. Indeed its powers have bounded integral
minimal polynomials of bounded degree. Freeness gives $u=u_0$.
For $d=0$ this would repeat the missing index in the basis, and the
expansion cannot be empty since $t^{u_0}$ is nonzero.

\smallskip\noindent\emph{Comparing places in degree $d-1$.}
Now $d>0$. Move the original basis expansion of the missing row to the
left, dividing by $t^{u_0}$ for notation. We obtain a relation
\[
 H_d(Z)+\sum_e t^e H_{e,d-1}(Z)+
 \text{terms of degree at most $d-2$}=0
\]
with homogeneous pieces as indicated, $H_d\ne0$ since the missing row
has coefficient one. Substitute $Z=U_v+Q_v(t)$ and restore the factor
$t^{u_0}$. All lower terms belong to \eqref{eq:box} and are basis rows,
so this is exactly the unique translated expansion. If $\lambda_v(e)>0$,
the degree-$(d-1)$ terms of exponent $u_0+e$ must vanish by
\eqref{eq:exchange} in the \emph{original} box. In particular
\begin{equation}\label{eq:derivative}
 H_{e,d-1}+\nabla H_d\cdot Jp_{v,e}=0,
\end{equation}
where absent coefficients are zero. Subtract at two places where the
same character grows. The differences in \eqref{eq:W} map onto a
spanning set under $J$, so $\nabla H_d=0$, impossible in characteristic
zero. When $l=0$ only the argument for $d=0$ is needed.
\end{proof}

\begin{lemma}[Positive weight]\label{rph:WEIGHT}
For $0\ne F\in R$, let $\theta_v(F)$ be the largest $\lambda_v(u)$
among terms $t^u U_v^I$ of $F(t,U_v+Q_v(t))$, and put
$w(F)=\sum_{v\in S}\theta_v(F)$. Then $w$ is additive on products,
nonnegative and satisfies
\[
 w(F)=0\quad\Longleftrightarrow\quad F\in E^\times t^{\Z^s}.
\]
\end{lemma}
\begin{proof}
Top weight parts multiply without vanishing in a domain. Any original
term $t^{u_0}Z^{I_0}$ of maximal affine degree survives at that degree
at every place, giving $\theta_v(F)\ge\lambda_v(u_0)$. Their sum is
therefore nonnegative. Equality forces equality at each place and
the same argument with every top term forces all their exponents to
be $u_0$. In positive affine degree divide by $t^{u_0}$ and expand as
above. The absence of terms of positive weight implies
\eqref{eq:derivative}, again impossible. In degree zero only one
monomial remains, and it has total weight zero.
\end{proof}
\begin{corollary}[Local growth]\label{rph:LOCALGROWTH}
If $s>0$, every $0\ne F\in R$ satisfies, for every $v\in S$,
\[
 \log|F_{\gamma_n}(t_n,Z_n)|_v = n\theta_v(F)+o(n).
\]
Here the subscript denotes evaluation of the parameters.
\end{corollary}
\begin{proof}
Take a box \eqref{eq:box} containing the support, with $d$ at least the
affine degree of $F$. Now every row belongs to the basis, by
Lemma~\ref{rph:GEN}. Expansion in the translated basis gives the
upper bound, since the evaluated coefficients have height $o(n)$.
For the lower bound change just one basis, at $v$. Replace a row
of weight $\theta_v(F)$ occurring in that expansion by $F$ itself.
The coefficient of the row is nonzero, so the new rows still form a
basis. The original weights sum to zero over all rows and places.
The unchanged rows thus contribute at most $-n\theta_v(F)+o(n)$.
Equation~\eqref{eq:move} gives the reverse bound on the remaining row.
\end{proof}

\section{A bound on poles above the approximating points}\label{sec:poles}

We now allow a finite extension $L'/E(t,Z)$. We regard $L'$ as
the function field of an integral $\K$-variety with the dominant
generically finite rational map given by the inclusion. Assume the
triples of Lemma~\ref{rph:GEN} lift infinitely often to $\K$-points
in the domain of this map, and keep such a subsequence. The goal of
this section and the next is to show that the normalization over
$\Spec R$ is \'etale. For the moment suppose it ramifies in codimension
one. We will bound the denominator of a function with a pole on just
one ramified divisor over $\Spec R$.

\subsection{A common projective model}\label{rph:MODEL}
Choose field generators $x_i$ of $E/\K$ and a transcendence basis
$u_1,\ldots,u_b$ among them. Take a smooth projective model $B_0$ of
$E$ resolving the closure of these coordinates in a product of
projective lines. For $E=\K$ use a point. The parameter points $b'_n$
are eventually defined on this model. Every fixed projective
embedding gives $h_{B_0}(b'_n)=o(n)$ by the bound for rational
expressions. The points
$(b'_n,t_n,Z_n)$ are generic on
\[
 X^\circ=B_0\times\G^s\times\A^l .
\]
Indeed a proper closed set either fails to dominate $B_0$, or gives
a nonzero Laurent equation over its generic point, to which
Lemma~\ref{rph:GEN} applies after clearing denominators. The lifts
are generic as well, since the image of any proper closed subset
upstairs intersected with the domain of definition has smaller dimension
than the base.

Equivalently, work on affine charts of the source and target.
Every nonzero element of the source ring divides a nonzero element
of the target ring, by clearing denominators in a minimal polynomial.
Its values are therefore eventually nonzero. Evaluation extends to
the whole function field as a map to germs. This also moves the lifts
to any fixed birational model with the same projection.

For each $v\in S$ embed $X^\circ$ into
$X_v=B_0\times(\PP^1)^s\times(\PP^1)^l$ by the coordinates $(t,U_v)$.
Add an index $0$ with $U_0=Z$. The boundary $D_v^0$ is the reduced
sum of the zero and infinity divisors of the $t_j$ and the infinity
divisors of the $(U_v)_i$. Take the closure of the simultaneous graph,
normalize it in $L'$, resolve and principalize the inverse boundary
ideal. We use projective resolution and principalization in
characteristic zero \cite[Theorems 2.4 and 2.5]{RES}, first for
projective closures of the integral varieties, then on a smooth model
for the boundary. We obtain a smooth projective integral $Y'$ with
morphisms $f_v:Y'\to X_v$ and common projection $\pi_B:Y'\to B_0$.
The reduced divisor
\[
 D=(f_v^*D_v^0)_{\mathrm{red}}
\]
is independent of $v$ and has geometric simple normal crossings.
Indeed over $X^\circ$ in any factor the graph is already closed by
separatedness of the other factors. The inverse images of these
interiors coincide, and taking inverse images further preserves
that equality. We include no interior ramification or interior
exceptional divisors in $D$. Write $y_n$ for the lifted points on
$Y'$.

\subsection{Logarithmic forms and local heights}\label{rph:LOG}
Take $\omega_0=\bigwedge_i\dd u_i$ on $B_0$ and
$A_0=2\sum_i\{u_i=\infty\}$, with pullback multiplicities.
The equation $\dd u_i=-u_i^2\dd(1/u_i)$ shows that $A_0$ clears the
poles of $\omega_0$. With pullbacks understood, set
\[
 \omega=\omega_0\wedge\bigwedge_j\frac{\dd t_j}{t_j}
               \wedge\bigwedge_i\dd Z_i
       =\omega_0\wedge\bigwedge_j\frac{\dd t_j}{t_j}
               \wedge\bigwedge_i\dd(U_v)_i,\qquad
 \vJ=\Div(\omega)+D+\pi_B^*A_0 .
\]
The extra differentials involve only the $t_j$ and disappear in the
wedge. The form is nonzero by generic separability. For each chart put
\begin{equation}\label{eq:effective}
 H_v=\sum_i f_v^*\{(U_v)_i=\infty\},\qquad
 \vE_v=\vJ+H_v\ \ge0 .
\end{equation}
Here $H_v$ retains all multiplicities. To verify effectivity, at
infinity use $w=1/(U_v)_i$. Then
$\dd(U_v)_i=-w^{-1}\dd w/w$, with one extra pole beyond a logarithmic
one. At finite coordinates the differential is regular. After clearing
these extra poles and those of $\omega_0$, the form on $X_v$ is
logarithmic. The pullback of a boundary equation is locally a unit
times powers of equations for components of $D$. Its logarithmic
differential is a regular form plus a sum of logarithmic differentials.
No repeated logarithmic differential survives in the wedge, so reduced
$D$ suffices for the logarithmic poles. This proves
\eqref{eq:effective} globally without requiring effectivity of $\vJ$.

\smallskip\noindent\emph{Local norms.}
For a Cartier divisor $T$ on a projective variety write $s_T$
for the canonical rational section of $\mathcal O(T)$. We use
\[
 \lambda_{T,v}(y)=-\log\norm{s_T(y)}_v .
\]
For a globally generated bundle
with chosen generators take their maximum norm in a local frame to
define the metric making that maximum one. The resulting global height
is the projective height of the values of the generators by the product
formula. Use the tensor product of the squared coordinate pairs
$[1:u_i]$ for $A_0$. In local frames the product of the first
coordinates squared has equation $\prod_i p_i^2$, up to a unit,
where $p_i$ is $1$ or $1/u_i$ according to the chart. In the same
frames the section for $\vJ$ is the coefficient of $\omega$ in
a regular top form times a reduced boundary equation times
$\prod_i p_i^2$. Thus these very sections occur in
\eqref{eq:effective}. Their norms multiply in tensor products.

For the logarithmic canonical bundle use a metric as in
\cite[\S1.1]{VJT}. On a projective variety a regular section has
bounded norm at each fixed place by continuity and compactness of
the local points.

Here is a direct verification for integral model
metrics and continuous archimedean metrics. If a sequence violates
the bound, pass to a nonprincipal ultraproduct. The elements bounded
in absolute value form a valuation ring. Properness gives a center,
so every function regular there has bounded value. At a finite
place take the center on the integral model and trivialize the bundle
there. Any fixed denominators cost a bounded factor. At infinity
the residue gives a complex point by taking limits of bounded
coordinates. In a frame near this point the metric is continuous
and positive. Both conclusions contradict unbounded growth. For
this argument with several bundles at a finite place one can take
the closure of the common generic fiber in a product of models.

\smallskip\noindent\emph{Fixing the finite set of places.}
Outside a single finite $S$ use integral model metrics.
For counting use a proper model carrying the coordinate maps.
To compare norms take the graph closure over the models of the two
bundles and the coordinate lines. On these models extend the relevant
Cartier data, sections and identities to $\mathcal O_{\K,S}$ by
spreading out their finite affine presentations and transition
functions. Invert the finitely many primes required for denominators
and covers.

Choose $\xi$ and the pole corrections of \eqref{eq:polediv}
below before fixing the final $S$. Include them and the support
equalities for the boundary in the data above. No power of $\xi$
enters the choice of $S$. For newly included finite places chart
$0$ suffices. Where the generators generate integrally
their maximum in an integral frame is one, so the construction agrees
with the model metrics there. Thus all comparison errors are supported
at finitely many places. In particular $h_T=\sum_v\lambda_{T,v}+O(1)$
off the support, in the height convention of \cite[\S1.1]{VJT}.

\smallskip\noindent\emph{The two local estimates.}
At $v\in S$, \eqref{eq:effective} gives
\begin{equation}\label{eq:inside}
 \lambda_{\vJ,v}(y_n)\ge-\lambda_{H_v,v}(y_n)-O_v(1)
 =-\sum_i\log^+|(U_v)_i(t_n,Z_n)|_v-O_v(1)\ge-o(n)-O_v(1).
\end{equation}
At $v\notin S$, properness extends the points over the local ring.
Under $f_0$ their reductions lie in the interior since $t_n$ has unit
coordinates and $Z_n$ is integral. Thus the reductions miss the
boundary upstairs and
\begin{equation}\label{eq:outside}
 \lambda_{D,v}(y_n)=\lambda_{H_0,v}(y_n)=0,\qquad
 \lambda_{\vJ,v}(y_n)=\lambda_{\vE_0,v}(y_n)\ge0 .
\end{equation}

\subsection{The fixed-field input}\label{rph:COUNT}
We invoke the truncated height inequality of
\cite[Theorem A, (1.1)]{VJT} in the following case. For every rational
$\epsilon>0$, outside a proper closed subset of $Y'$ containing $D$,
\begin{equation}\label{eq:vojta}
 h_{K_{Y'}+D}(y)\le N^{(1)}_S(D,y)+\epsilon h_A(y)+O_\epsilon(1),
 \qquad y\in Y'(\K).
\end{equation}
The field of definition is $\K$, the relative degree bound is one,
and $d(\K)$ is absorbed in the constant. The theorem applies to the
smooth proper integral variety and reduced normal crossings divisor
constructed above.

\smallskip\noindent\emph{Bigness and height of $A$.}
For $A$ take the pullback by $f_0$ of the product
of the coordinate bundles from $x_i,t_j,Z_i$. In the product
coordinates, let $s_0$ be the product of the denominators. Replacing
one denominator at a time by its numerator gives sections $s_i$
whose ratios $s_i/s_0$ include the transcendence basis
$u_i,t_j,Z_i$ of $L'/\K$. Retain these $r$ ratios. The sections
$s_0^{m-\sum a_i}\prod_i s_i^{a_i}$ of $A^m$ for $\sum a_i\le m$
are linearly independent, as division by $s_0^m$ shows. There are
$\binom{m+r}{r}$ of them, proving bigness.

To compute $h_A$ use all products of one section from each coordinate
pair. Their maximum norm at each place is the product of the maxima.
Thus $h_A(y_n)$ is the sum of the heights of the pairs $[1:w]$
for the individual entries $w$ of $x(b'_n),t_n,Z_n$. The first
group contributes $o(n)$ by smallness of the parameters. Each
other pair has height at most that of its tuple, so $h_A(y_n)=O(n)$
even when $s=0$. For a sharper estimate suppose $s>0$. Since $g_1$
has infinite order, $h([1:g_1])>0$ by Northcott's theorem, and
$h([1:t_n])\ge n h([1:g_1])$ eventually dominates the first group. Put
$H_t=h([1:t_n])$ and $H_Z=h([1:Z_n])$. Eventually
\[
 h_A(y_n)\le (1+s)H_t+lH_Z
      =O\bigl(1+h_{B_0}(b'_n)+H_t+H_Z\bigr)=O(n)
\]
for any fixed projective embedding of $B_0$.

\smallskip\noindent\emph{The counting term.}
In the chosen proper model the count adds
$\log\#\kappa(v)/[\K:\Q]$ once per prime $v\notin S$ where the reduction
meets the boundary. It vanishes by \eqref{eq:outside}.
Genericity avoids the exceptional set eventually for each fixed
$\epsilon$. Neither the parameter field $E$ nor a varying number
field is used as the ground field of \eqref{eq:vojta}.

Since $h_{\vJ}(y_n)=h_{K_{Y'}+D}(y_n)+h_{A_0}(b'_n)+O(1)$ and
$h_{A_0}(b'_n)=o(n)$, subtracting \eqref{eq:inside} gives
\[
 0\le\limsup_n\frac1n\sum_{v\notin S}\lambda_{\vJ,v}(y_n)
 \le\epsilon\limsup_n\frac{h_A(y_n)}n .
\]
The rightmost limsup is bounded independently of $\epsilon$.
Letting $\epsilon$ decrease to zero yields
\begin{equation}\label{eq:count}
 \sum_{v\notin S}\lambda_{\vE_0,v}(y_n)=o(n).
\end{equation}

\subsection{A pole on one ramified divisor}\label{rph:POLE}
Let $A'$ be the integral closure of $R$ in $L'$. It is finite over
$R$ by finiteness of normalization for algebras of finite type over
a field. Suppose a height-one
prime $\mathfrak q$ above an irreducible nonunit $F\in R$ has
ramification index $e>1$. There is $\xi\in L'$ with order $-1$ at
$\mathfrak q$ and nonnegative order at every other height-one prime
of $A'$. Start with the inverse of a uniformizer at $\mathfrak q$.
For each other pole multiply by a sufficient power of an element of
that prime outside $\mathfrak q$. There are only finitely many.

We claim that some nonnegative integers $C,C'$ and an effective
Cartier divisor $A_1$ on $B_0$, all fixed, give the following
inequality on $Y'$.
\begin{equation}\label{eq:polediv}
 (\xi)_\infty\le C\vE_0+\pi_B^*A_1+C'D .
\end{equation}
Each pole contributes to one of the rows below. The last column
records how we will bound the sum of the corresponding local heights
outside $S$.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Location of pole on $Y'$ & Term in \eqref{eq:polediv} & Outside sum\\
\midrule
On the boundary & $C'D$ & zero by \eqref{eq:outside}\\
Interior, image not dense in $B_0$ & $\pi_B^*A_1$ & $o(n)$ by parameter heights\\
Interior, dominating $B_0$ & $C\vE_0$ & $o(n)$ by \eqref{eq:count}\\
\bottomrule
\end{tabular}
\end{center}
There are only finitely many prime divisors carrying poles. On the
boundary it suffices to take $C'$ large enough. A remaining divisor
with nondense image in $B_0$ has nondense image in the projective
closure of the coordinates $x_i$. Take a hypersurface section of this
closure containing the image but not the generic point. Its pullback
has positive order there. Sum such pullbacks to $B_0$ with sufficient
multiplicities to obtain $A_1$, zero if $B_0$ is a point. The resulting
bundle has generators given by coordinate monomials and its height is
$o(n)$. Only finitely many sections are involved.

In the interior, $\vE_0=\vJ$ is the zero divisor of the Jacobian of
$f_0$ plus $\pi_B^*(\Div\omega_0+A_0)$. Consider a pole dominating
$B_0$. Over the generic point of $B_0$, the interior of $X_0$
has coordinate ring $R$ and its normalization in $L'$ is
$\Spec A'$. A proper birational map to a normal variety is an
isomorphism over the generic points of divisors, and the finite
normalization preserves dimensions. Thus if the image in $X_0$ has
codimension one, the pole is the strict transform of $\mathfrak q$.
A local parameter downstairs pulls back to a unit times an $e$-th
power of a parameter, so the Jacobian vanishes to order at least
$e-1$.

If the image has codimension at least two, the differential
along the divisor has rank at most the dimension of the image at a
general smooth point of both. Adding one normal direction still gives
deficient rank. Choose two members of a regular system of parameters
vanishing along the image at a general smooth point. Both pull back
to multiples of a uniformizer $\pi$. Their differentials
modulo $\pi$ are both multiples of $d\pi$, so the Jacobian again
vanishes. This proves
\eqref{eq:polediv}, including poles on contracted interior divisors.

\smallskip\noindent\emph{Evaluating the pole bound.}
The ideal of functions $a$ with $a\xi$ regular is the ideal of
$(\xi)_\infty$, as one sees by factoring a reduced denominator in
each regular local ring. On the good models outside $S$, take a
generator $p_\xi$ of this ideal at the reduction of $y_n$ and local
equations $e_0,b,\delta$ of $\vE_0,\pi_B^*A_1,D$ there. Both
$\xi p_\xi$ and $e_0^C b\delta^{C'}/p_\xi$ are regular, the latter
by \eqref{eq:polediv}. Evaluating these two functions gives
\[
 \log^+|\xi(y_n)|_v\le \lambda_{(\xi)_\infty,v}(y_n)
 \le C\lambda_{\vE_0,v}(y_n)+\lambda_{A_1,v}(b'_n)+C'\lambda_{D,v}(y_n).
\]
Here $p_\xi$ is integral and $\delta$ is a unit at the point, so
the last term vanishes. The outside sum for $A_1$ is bounded above by
$h_{A_1}(b'_n)+O(1)=o(n)$ by the inside lower bounds. Equation
\eqref{eq:count} now gives the required estimate
\begin{equation}\label{eq:denom}
 \sum_{v\notin S}\log^+|\xi(y_n)|_v=o(n).
\end{equation}
The choice of one pole on the covering variety avoids any need to
prescribe which point of a fiber occurs on reduction.
\section{Excluding ramification}\label{sec:etale}

\begin{theorem}\label{rph:ETALE}
Under the lift hypothesis of Section~\ref{sec:poles}, the normalization
of $\Spec R$ in $L'$ is finite \'etale over $\Spec R$.
\end{theorem}

We continue under the contrary hypothesis of a prime $\mathfrak q$
as above. The prime $F$ forces $s>0$ by Lemma~\ref{rph:WEIGHT},
since all weights vanish for $s=0$. We insert a high power of $\xi$
in an evaluation space. Its denominator along $F$ forces us to remove
many high-weight rows when choosing bases. Almost all rows involving
that power disappear, so its possibly large local size at $S$ is harmless.

\subsection{Powers and one denominator}\label{rph:POWER}
Let $D_0=[L':E(t,Z)]$. Choose a field basis $b_1,\ldots,b_{D_0}$
integral over $R$ by clearing suitable denominators in a field basis.
We need no freeness of $A'$ over $R$. Each $b_j(y_n)$ has outside
positive logarithms summing to $o(n)$. Indeed a root of a monic
polynomial, if the root has absolute value greater than one at a finite
place, is
bounded there by the maximum absolute value of the coefficients.
The monic equations over $R$ have small parameter coefficients and
$t_n,Z_n$ are units and integers, respectively, outside $S$.

More generally every fixed element of $L'$ evaluates to height $O(n)$.
Take a monic equation over $E(t,Z)$, evaluate its coefficients of
height $O(n)$ using genericity, and use the same bound at finite
places and twice the maximum including one at infinity. Indeed, for
$x^d=\sum_{i<d}a_i x^i$ put $M=\max(1,\max_i |a_i|)$ in the ordinary
modulus. If $|x|>2M$, then $M\sum_{i<d}|x|^i<|x|^d$, a contradiction.
Apply the local exponent only after this bound. Fix
\[
 C_*=\sum_{v\in S}\limsup_n\frac1n
       \max_j\log^+|b_j(y_n)|_v<\infty .
\]
Both $S$ and $C_*$ are now fixed.

For an arbitrary positive integer $N$, expand $\xi^N$ in the basis.
Since $R$ is factorial we can clear the parts of the reduced
denominators away from $F$ by a common multiple $g_N$ prime to $F$, obtaining
\begin{equation}\label{eq:zeta}
 \zeta_N=g_N\xi^N=F^{-a}\sum_{j=1}^{D_0} A_j b_j,
 \qquad g_N,A_j\in R,\qquad F\nmid g_N .
\end{equation}
Here $A_j$ denote new coefficients. Take the least nonnegative $a$
that works. Since $g_N$ is a unit at $\mathfrak q$,
$-N=\ord_{\mathfrak q}(\zeta_N)\ge-ae$, so $a\ge N/e>0$ and
$F\nmid A_j$ for at least one $j$. By \eqref{eq:denom} the outside
positive logarithms of $\zeta_N(y_n)$ sum to $o(n)$ for fixed $N$.
Those of $g_N$ cost $o(n)$ by the parameter heights, with no enlargement
of $S$.

\subsection{The exact kernel}\label{rph:BOX}
Remove the degree cutoff $d$ in \eqref{eq:box}, writing
$\ell_{j,\pm}(u,I)=\pm u_j+L|I|$ and $\cI_B$ for the indices
satisfying all $\ell_{j,\pm}\le B$. Write $V_B$ for their monomial
span over $E$ and $p=s+l$. For integer $B\ge0$,
\[
 d_B=\dim V_B=\sum_{L|I|\le B}(2(B-L|I|)+1)^s,\qquad
 d_B\asymp B^p\quad(B\to\infty).
\]
Since $s>0$, the two signs for $j=1$ give $L|I|\le B$. For the lower bound use $L|I|\le B/2$
and $|u_j|\le B/2$, and for the upper bound each coordinate is $O(B)$.
For fixed integer $q\ge0$ we have $d_B-d_{B-q}=O_q(B^{p-1})$.
Indeed some signed form must lie in $(B-q,B]$ and fixing the other
$p-1$ coordinates leaves at most $q$ choices for $u_j$. This includes
$l=0$ and $p=1$.

Consider the $E$-linear map
\begin{equation}\label{eq:map}
 V_B^{D_0}\oplus V_B\longrightarrow L',\qquad
 (f_1,\ldots,f_{D_0},s_0)\longmapsto\sum_j f_j b_j+s_0\zeta_N .
\end{equation}
We will omit rows only from the last block. Its remaining rows alone
incur the cost of $\zeta_N$, and their proportion in that block tends
to zero as $B$ grows with $N$ fixed.
The kernel consists exactly of the tuples
\[
 (-u A_1,\ldots,-u A_{D_0},F^a u)
\]
with $u\in R$ making all components lie in $V_B$. In fact
$F^a f_j=-s_0 A_j$ for every $j$ and one $A_j$ is prime to $F$.
For any form $\ell=\ell_{j,\pm}$ write $\deg_\ell$ for the largest
weight in the support, with $\deg_\ell(0)=-\infty$. Top parts multiply
without vanishing, even at ties. Hence the allowed $u$ form exactly
the monomial space $V'_B$ with indices
\[
 \cI'_B=\{\nu:\ell(\nu)\le B-c_\ell\ \text{for all }\ell\},
 \qquad
 c_\ell=\max\bigl(\deg_\ell F^a,\max_j\deg_\ell A_j\bigr).
\]
Both translations between $Z$ and $U_v$ are nonincreasing for each
$\deg_\ell$, hence preserve it. Thus these same indices work in
all charts.

Some $c_\ell$ can be negative, so we do not assume
$\cI'_B\subseteq\cI_B$. Instead $q_N=\max(0,\max_\ell c_\ell)$
gives $V_{B-q_N}\subseteq V'_B$ for $B\ge q_N$, and multiplication
by $F^a$ embeds $V'_B$ into $V_B$. Consequently
\begin{equation}\label{eq:width}
 d_{B-q_N}\le d'_B=\dim V'_B\le d_B,\qquad
 0\le d_B-d'_B=O_N(B^{p-1}).
\end{equation}

\subsection{Choosing the omitted rows}\label{rph:DELETE}
At $v$ let $\mu_v$ be the leading index of $F^a(t,U_v+Q_v)$
when maximizing $\lambda_v(u)$, breaking ties by lexicographic
order on the full index. This order is translation invariant and all
supports are finite, so leading indices add on products. We write
$\lambda_v(u,I)=\lambda_v(u)$.

In the translated coordinates keep every monomial in the first $D_0$
blocks of \eqref{eq:map}. From the last block omit precisely
$\cI'_B+\mu_v$. This translated set lies in $\cI_B$ since
$\ell(\mu_v)\le\deg_\ell F^a\le c_\ell$ for all $\ell$, and has
cardinality $d'_B$. For any nonzero kernel vector the leading index
of the last entry $F^a u$ belongs to the omitted set. Thus the
remaining rows are independent in the image. Their number is
$(D_0+1)d_B-d'_B$, the dimension of the image by the kernel
calculation. We have obtained bases of the same image space at all
places, though the omitted indices may differ.
Figure~\ref{fig:rows} illustrates why the shift by $\mu_v$ is needed.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,x=.38cm,y=.40cm]
\foreach \panel/\shiftu/\shifti/\title in
 {0/-2/0/{Kernel indices $\cI'_B$},
  1/0/1/{Omit $\cI'_B+(2,1)$},
  2/-1/0/{Omit $\cI'_B+(1,0)$}}{
 \begin{scope}[xshift=\panel*4.8cm]
 \node at (-.4,5.55) {\title};
 \draw[black!65] (-4,0) -- (0,4) -- (4,0) -- cycle;
 \foreach \j in {0,...,4}{
  \foreach \i in {-4,...,4}{
   \ifnum\numexpr\i+\j\relax<5\relax
    \ifnum\numexpr\j-\i\relax<5\relax
     \draw[fill=white] (\i,\j) circle (1.55pt);
    \fi
   \fi
  }
 }
 \begin{scope}[shift={(\shiftu,\shifti)}]
 \draw[ink,line width=.8pt,dashed] (-3,0) -- (0,3) -- (3,0) -- cycle;
 \foreach \j in {0,...,3}{
  \foreach \i in {-3,...,3}{
   \ifnum\numexpr\i+\j\relax<4\relax
    \ifnum\numexpr\j-\i\relax<4\relax
     \fill[ink] (\i,\j) circle (2pt);
    \fi
   \fi
  }
 }
 \end{scope}
 \foreach \i in {-4,0,4} \node[below=2pt] at (\i,0) {$\i$};
 \node[right=5pt] at (4,0) {$u$};
 \node[left=3pt] at (0,4) {$I$};
 \end{scope}
}
\end{tikzpicture}
\caption{Last block of \eqref{eq:map} in the linear algebra example
of Appendix~\ref{app:checks}, with $B=4$, $a=1$ and $F=t^2(Z+t+1)$.
The solid triangle is $\cI_B$. On the left, the filled points of
$\cI'_B$ extend past $u=-4$. In the other panels the filled points
are the indices to omit after translation by the leading index
$\mu_v$ for $(\lambda_v(u),Q_v)=(u,-t)$ and $(-u,t^{-1})$,
respectively. Open circles in those panels mark the rows to keep.}
\label{fig:rows}
\end{figure}

\begin{proof}[Conclusion of the proof of Theorem~\ref{rph:ETALE}]
Keep $S$ and the integral field basis fixed throughout. We first
let $n$ tend to infinity, then increase $B$ at fixed $N$.
Only at the end will we vary $N$.

Evaluate one basis chosen from the original blocks as $x_n$ in
Lemma~\ref{rph:MOVE}. Each entry has height $O_{N,B}(n)$ and the
outside positive logarithms sum to $o(n)$, with $N,B$ fixed.
Genericity of the lifted points gives eventual nonvanishing for every
fixed nontrivial combination. The local bases just constructed are
invertible changes over $E$.

Before omission the monomial weights sum to zero over $S$ by the
product formula. The omitted weight is
\[
 \sum_{v\in S}\sum_{\nu\in\cI'_B}\lambda_v(\nu+\mu_v)
 =\sum_{\nu\in\cI'_B}\sum_{v\in S}\lambda_v(\nu)
     +d'_B\sum_{v\in S}a\theta_v(F)=d'_B a w(F).
\]
The remaining monomials therefore contribute its negative to the
upper bound after division by $n$, since the $U_v$ factors contribute
at most $o(n)$ before division. Put
$C_N=\sum_{v\in S}\limsup_n n^{-1}\log^+|\zeta_N(y_n)|_v<\infty$.
Taking $n\to\infty$ in \eqref{eq:move} yields
\[
 0\le
 \underbrace{D_0d_B C_*}_{\text{first $D_0$ blocks}}
 -\underbrace{d'_B a w(F)}_{\text{omitted weight}}
 +\underbrace{(d_B-d'_B)C_N}_{\text{last block}} .
\]
Divide by $d_B$ and let $B\to\infty$ at fixed $N$.
By \eqref{eq:width} the ratio $d'_B/d_B$ tends to one. This removes
the last term without any uniform bound on $C_N$, leaving
\[
 \frac{N}{e}w(F)\le a w(F)\le D_0 C_* .
\]
Now let $N$ grow. This contradicts Lemma~\ref{rph:WEIGHT} since $F$
is a nonunit. Thus every height-one ramification index is one.
Residue extensions are separable in characteristic zero. The finite
normalization has normal source and regular target with equal local
dimensions at corresponding points by the dimension formula.
Purity of the branch locus \cite[Tag 0BMB]{Stacks} gives the theorem.
\end{proof}

\begin{corollary}\label{rph:SPLIT}
Over $\overline E$ the cover in Theorem~\ref{rph:ETALE} becomes
trivial after some map $(t,Z)\mapsto([N]t,Z)$.
\end{corollary}
\begin{proof}
Embed $\overline E$ into $\C$, possible since $E$ is finitely
generated over a number field. By Riemann existence
\cite[Exp.~XII, Corollary 2.6 and Theorem 5.1]{SGA}, analytification
preserves connected components and identifies the finite \'etale
covers with finite covering spaces. The complex exponential in
each torus coordinate and the identity on $\C^l$ give a simply
connected covering space. The group of deck translations is
$\Z^s$, in units of $2\pi i$. Lifting loops shows that the power
map multiplies each winding number by $N$, so its image on the
fundamental group is exactly $N\Z^s$. Take $N$ divisible by the
orders of all the permutations of the standard generators. The
pullback has trivial monodromy and is a union of degree-one covers.

This decomposition descends to $\overline E$, since components
over algebraically closed fields persist under algebraically closed
extensions and degrees are unchanged. Here is a direct descent.
Each projection maps an integral element to a Laurent polynomial
over $\C$ satisfying a fixed monic equation over $\overline E[t^{\pm1},Z]$.
Thus the polynomial has finite orbit under the automorphisms of
$\C$ fixing $\overline E$. Each coefficient does too. A transcendental
coefficient belongs to a transcendence basis, and translation by
any integer on that basis extends to an automorphism. Consequently
all coefficients lie in $\overline E$. The descended projections
give an isomorphism, as extension to $\C$ detects bijectivity.
The same product decomposition holds at the generic point.
Projection to any factor embeds the original extension field into
$\overline E(t,Z)$ over the indicated power substitution. In
particular any generating polynomial acquires a root.
\end{proof}
\section{Recovering uniform specialization}\label{sec:uniform}

Assume \eqref{eq:G} in every residue class. We will rule out rational roots first, then
roots over a moving field, and finally a drop in the permutation
group. Throughout, the degrees are bounded and the times in
\eqref{eq:small} strictly increase. In each contradiction we may pass to a subsequence with
$m=Mn+c$ for one $c$. All little-oh estimates are then equivalent
with denominator $n$ or $m$.

\subsection{Nonvanishing and rational roots}\label{rph:NONZERO}
A varying nonzero $A_m\in\Q[Y]$ of bounded degree and height $o(m)$
is eventually nonzero at $z$. Otherwise take an infinite vanishing
subsequence, normalize as in Section~\ref{sec:U} and include its
coefficients and $b_n$ of Lemma~\ref{rph:SMALL} among the small
parameters. The generic polynomial $A\in E[Y]$ is nonzero and
$\Psi_b$ of \eqref{eq:Psi} is dominant with $b$ the parameter vector
for $b_n$. Thus $A(\Psi_b(t,Z))$ is nonzero in $R$. Evaluating gives
a contradiction by Lemma~\ref{rph:GEN} since
$\Psi_{b_n}(t_n,Z_n)=z$.

More generally, for each fixed finite list
of small parameters containing $b_n$, pass to a subsequence with
minimal parameter closure $B$ as in Section~\ref{rph:PARAM}.
The same argument makes $(\gamma_n,z)$ generic on
$B\times\A^k$ along this subsequence. If the list is enlarged,
choose the subsequence anew.

\begin{lemma}\label{rph:ROOTQ}
Assume \eqref{eq:G} in every residue class and
$L_m(z_m)=o(m)$ along a strictly increasing sequence of times.
Let $F_m\in\Q[Y,H]$ be irreducible over $\Q(Y)$ of $H$-degree at
least two, bounded total degree and height $o(m)$. Then $F_m(z_m,H)$
eventually has no rational root.
\end{lemma}
\begin{proof}
Suppose rational roots $r_m$ occur infinitely often. Keep such indices,
fix the degree and normalize a common coefficient to one. Take the
coefficients and $b_n$ as parameters. For a minimal closure over
$\Q$ with function field $E_0$, the closure over $\K$ has function
field $E=\K E_0$. Indeed on rational parameter points the vanishing
of a polynomial over $\K$ is equivalent to the vanishing of its
components in a $\Q$-basis of $\K$. This argument on every subsequence
also gives genericity over $\K$.

\smallskip\noindent\emph{A cover carrying the rational roots.}
The polynomial $F\in E_0[Y,H]$ is irreducible in $E_0(Y)[H]$.
Any factorization with positive $H$-degrees would specialize on
a nonempty parameter open to one over $\Q(Y)$, by retaining one
nonzero coefficient for each denominator and leading coefficient.
Factor $F(\Psi_b(t,Z),H)$ over $E(t,Z)$. Genericity excludes zeros
of denominators, leading coefficients and discriminants eventually.
One irreducible factor vanishes at the given roots infinitely often.
Adjoining its root gives an integral model on a suitable affine open
of the base, since the factor can be made monic there and the quotient
is free over the base ring and a field generically. This model has
$\K$-lifts supplied by $r_m$.

\smallskip\noindent\emph{A root after the power substitution.}
By Theorem~\ref{rph:ETALE} and Corollary~\ref{rph:SPLIT},
$F(\Psi_b([N]t,Z),H)$ has a root in $\overline E(t,Z)$ for some
fixed $N$. Condition \eqref{eq:G} makes the embedded field
$\overline E(Y)$ relatively algebraically closed there. Thus the
root belongs to $\overline E(Y)$.

\smallskip\noindent
\emph{Descent of constants.}
The root gives the first embedding below. The second
comes from the power substitution.
\[
 L_0=E_0(Y)[H]/(F)
   \lhook\joinrel\longrightarrow \overline E(Y)
   \lhook\joinrel\longrightarrow \overline E(t,Z),
 \qquad Y=\Psi_b([N]t,Z).
\]
Here $\overline E$ is algebraic over $E_0$. Write the image of $H$ as
$A(Y)/C(Y)$ with $A,C\in\overline E[Y]$, minimizing the number
of terms of $C\ne0$, and scale one of its coefficients to one.
Inside an algebraic closure of $L_0$ any automorphism fixing $L_0$
preserves $\overline E$ and fixes $Y$ and this fraction. It fixes
$C$, for otherwise subtracting the two representations after
multiplication by their respective denominators would give the
same fraction with fewer denominator terms. It then fixes $A$.
By the fixed field theorem in characteristic zero all these
coefficients belong to $L_0$.

The original rational points $(\gamma_n,z,r_m)$ are generic on
the $L_0$ model obtained by inverting the leading coefficient of $F$
and adjoining its root. Indeed the monic quotient injects into the
generic field as above, and a proper closed subset cannot dominate
the base where $(\gamma_n,z)$ is generic. View all coefficients of
$A,C$ and the inverse of one nonzero coefficient of $C$ as rational
functions on this model. Eventually all are defined at these rational
points.

\smallskip\noindent\emph{Specializing only the coefficients.}
Introduce \emph{fresh} indeterminates $T$ and clear denominators
in $F(T,A(T)/C(T))=0$. Evaluate only the coefficients of this identity
in $L_0[T]$ at $(\gamma_n,z,r_m)$. This gives $C_m(T)\ne0$ and
\[
 F_m(T,A_m(T)/C_m(T))=0\qquad\text{in }\Q(T),
\]
contrary to the original irreducibility.
\end{proof}

\subsection{The field may vary}\label{rph:ROOTK}
For $[K_m:\Q]\le B$, a nonzero polynomial in $Y$ of bounded
degree and height $o(m)$ is eventually nonzero at $z$. Divide
by one nonzero scalar coefficient, multiply the resulting polynomials
over all embeddings of $K_m$ and apply the rational result. The
product is rational, and each coefficient has height $o(m)$ by
the bounded number of sums and products. This argument imposes
no bound on the discriminants of the fields.

Make the same normalization on the \emph{entire} polynomial $F_m$
in $Y,H$ before making it monic. Write $F_m/b=\sum_{i=0}^d f_i(Y)H^i$
with $b\in K_m^\times$ one nonzero scalar coefficient of $F_m$.
Every scalar coefficient of every $f_i$ has height at most $h(F_m)$,
since each local maximum for the normalized vector includes $1$.
This step removes any dependence on an arbitrary scalar multiple of
$F_m$. The leading coefficient $f_d$ and the discriminant of $F_m/b$
have bounded degree and scalar coefficient heights $o(m)$ by their
fixed polynomial expressions. When generically nonzero, both therefore
remain nonzero at $z$. Use the monic model
\[
 f_d^{d-1}(F_m/b)(Y,H/f_d)
   = H^d+\sum_{i<d} f_i(Y)f_d(Y)^{d-1-i}H^i .
\]
Its total degree is at most $dD$ if $\deg F_m\le D$, and again all
scalar coefficients have height $o(m)$. Multiplication of roots by
$f_d(Y)$ and by $f_d(z)$ gives equivariant bijections for the generic
and specialized actions, respectively. Their inverses transport any
comparison back to the original polynomial.

\begin{lemma}\label{lem:field}
Assume \eqref{eq:G} in every residue class and
$L_m(z_m)=o(m)$ along a strictly increasing sequence of times.
Suppose $[K_m:\Q]\le B$ and $d(K_m)=o(m)$. A monic separable
polynomial $F_m\in K_m[Y,H]$ of bounded total degree and height
$o(m)$ without a $K_m(Y)$-root eventually has no $K_m$-root at $z_m$.
\end{lemma}
\begin{proof}
Write $K=K_m$ and $r=[K:\Q]$. We will turn a specialized
$K$-root into a rational root of an auxiliary polynomial by taking
a trace. The multiplier in this trace must distinguish the possible
root tuples while keeping the height small.

\smallskip\noindent\emph{A small basis.}
We need a $\Q$-basis $c_1,\ldots,c_r$
of $K$ of algebraic integers with every conjugate bounded by $e^{o(m)}$.
This follows from Minkowski's successive minima theorem. We give
a direct volume argument with constants. In the real embedding space
record one embedding from each complex pair by its real and imaginary
parts. The lattice of integers has covolume
$\Delta=2^{-r_2}\sqrt{|\Disc K|}$, where $r_2$ counts the pairs.
This is the determinant of the embedding matrix of an integral basis
after changing each pair of rows to real and imaginary parts.
Use the maximum of absolute values at the real places and moduli at
the complex places. Distinct lattice points have distance at least
one by the nonzero integral norm of their difference.

A translate of a cube of side $T\ge1$ contains at least $T^r/\Delta$
lattice points, by averaging their count over a fundamental region.
After subtracting one such point, all differences have norm at most
$2T$. If they span a proper real subspace of dimension $d$, disjoint
open balls of radius $1/2$ around them in this subspace fit in the
ball of radius $2T+1/2$. There are at most $(4T+1)^d\le(5T)^{r-1}$
of them. For $T=5^B(1+\Delta)$ this is less than $T^r/\Delta$.
Choose $r$ linearly independent differences. They give a rational
basis of $K$ consisting of integers, with each conjugate bounded
by $2T$. Since $\log T=o(m)$, this gives the desired bound.

\smallskip\noindent\emph{Separating the tuples.}
For each embedding $\sigma:K\to\overline\Q$ choose one root
$y_\sigma$ of $\sigma F_m$ over the generic point. There is
$c=\sum_i n_i c_i$ with uniformly bounded integers $n_i$ such that
\begin{equation}\label{eq:trace}
 \sum_\sigma \sigma(c)y_\sigma
\end{equation}
distinguishes all tuples of choices. Each pair forbids one proper
hyperplane in the $n_i$ because the embedding matrix
$(\sigma(c_i))$ is invertible. Take $n_i=t^{i-1}$. Each forbidden
hyperplane excludes at most $r-1$ integers $t$, and the number of
pairs is bounded in terms of $B,D$.

\smallskip\noindent\emph{The trace polynomial.}
Form the monic polynomial with roots \eqref{eq:trace} over all tuples.
Separate symmetry in the roots of each conjugate polynomial and
invariance under permutation of the embeddings by Galois give
coefficients in $\Q[Y]$. The total degree is bounded and coefficient
heights are $o(m)$ since for each of finitely many degree patterns the
symmetric expressions are fixed polynomial combinations of the
coefficients and the $\sigma(c)$. A generic $\Q(Y)$-root would fix the
corresponding tuple under the absolute Galois group of $\Q(Y)$ by
uniqueness. The stabilizer of the identity embedding would fix its
component, giving a $K(Y)$-root. Yet a specialized $K$-root $y$ gives
the rational root $\Tr_{K/\Q}(cy)$.

\smallskip\noindent\emph{Heights of the factors.}
Each monic irreducible factor over $\Q(Y)$ has coefficients in
$\Q[Y]$ by integral closedness. Its height is still $o(m)$.
Indeed at finite places the coefficient maximum norm is multiplicative
by Gauss's lemma. At infinity in bounded degrees it is bounded below
on products by a positive constant times the product of the norms,
by compactness after normalization and absence of zero divisors.
Both monic factors have norm at least one at every place. Thus each
factor has height at most that of the product plus a bounded constant.
A factor giving the specialized rational root would contradict
Lemma~\ref{rph:ROOTQ} on any infinite subsequence.
\end{proof}

\subsection{Preserving the action on roots}\label{rph:UNIFORM}
We finish the proof of Theorem~\ref{rph:TUPLE}. Suppose we have a
counterexample sequence \eqref{eq:small}. By
Section~\ref{rph:ROOTK}, degree and separability persist, and we
use the monic model formed after scalar normalization.
For degree one we are done. For $d\ge2$ let $G$ be the generic
permutation group. Write $A=K_m[Y]$ and let $B$ be its integral
closure in an algebraic closure of $K_m(Y)$. Choose a homomorphism
$\rho:B\to\overline K_m$ extending evaluation at $z$. Indeed a prime
above the evaluation ideal exists by lying over, and its residue
field is algebraic over $K_m$. The roots of our monic model lie in
$B$. Applying $\rho$ to their factorization labels the special roots
bijectively by the generic ones since the special roots are distinct.
These labels respect every monic factor simultaneously. A root
outside such a factor belongs to its complementary factor, and the
two factors still have disjoint root sets after specialization.

\smallskip\noindent\emph{Subgroup inclusion.}
To see that the special group lies in $G$ in these labels, write
$\alpha_1,\ldots,\alpha_d$ for the generic roots. Choose a positive
integer $t$ for which the sums $\sum_i t^{i-1}\rho(\alpha_{\sigma(i)})$
distinguish the permutations $\sigma$. Each pair excludes only finitely
many choices. Put $w=\sum_i t^{i-1}\alpha_i$. Its monic minimal
polynomial over $K_m(Y)$ has coefficients in $A$, since $w$ is
integral and $A$ is integrally closed. For every
$\tau\in\Gal(\overline K_m/K_m)$ the element $\tau(\rho(w))$ is a
root of its specialization. Applying $\rho$ to the factorization of
this minimal polynomial over $B$ shows that this root equals
$\rho(\sigma w)$ for some $\sigma\in G$. The choice of $t$ forces
$\tau(\rho(\alpha_i))=\rho(\alpha_{\sigma(i)})$ for every $i$.

\begin{samepage}
\smallskip\noindent\emph{Detecting a drop in order.}
If the special group has order $j<|G|$, we detect this drop by a
polynomial of bounded complexity. Use
\[
 v_\sigma=\sum_{i=1}^d t^{i-1}\alpha_{\sigma(i)},\qquad
 u_A=\prod_{\sigma\in A}(s-v_\sigma),\qquad
 R_j(Y,H)=\prod_{\substack{A\subset S_d\\ |A|=j}}(H-u_A).
\]
\end{samepage}
Choose $t$ afresh, separating the orderings both generically and
after specialization. Then choose an integer $s$ separating the subsets
of size $j$ in both situations.
Each pair excludes the roots of a nonzero polynomial of bounded
degree and there are boundedly many pairs, so bounded integers suffice.
Each coefficient of $R_j$ in $H$ is symmetric in the roots.
It is thus an integral polynomial in the signed coefficients of the
monic model. Only finitely many such expressions arise for bounded
$d,t,s,j$. Expanding in $Y$ gives bounded total degree and scalar
coefficient heights $o(m)$, hence $R_j\in K_m[Y,H]$ has height
$o(m)$. These expressions specialize to the same construction on
the specialized roots. The discriminant is nonzero at $z$, hence
also generically.

A specialized orbit of orderings has size $j$ and yields a $K_m$-root.
Generically any invariant subset of orderings has cardinality a
multiple of $|G|$ by freeness. Distinctness of the $u_A$ therefore
precludes a generic root. This contradicts Lemma~\ref{lem:field}.
The subgroup thus equals $G$, proving $\U(\alpha)$.
Figure~\ref{fig:tests} shows how the two root tests fit together.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,>=Latex,line width=.6pt,
 test/.style={draw=ink,minimum width=5.3cm,minimum height=.61cm,
 rounded corners=2pt}]
\node at (0,.68) {\emph{Generic point}};
\node at (8.7,.68) {\emph{Specialization at $z$}};
\node[test] (g) at (0,0) {no invariant set of size $j$};
\node[test] (s) at (8.7,0) {an orbit of size $j$};
\node[test] (r) at (0,-1.20) {no $K_m(Y)$-root};
\node[test] (t) at (8.7,-1.20) {a $K_m$-root};
\node[test] (u) at (0,-2.40) {no $\Q(Y)$-root};
\node[test] (v) at (8.7,-2.40) {a $\Q$-root};
\draw[->] (g) -- (r);
\draw[->] (r) -- (u);
\draw[->] (s) -- (t);
\draw[->] (t) -- (v);
\node at (4.35,0) {orderings};
\node at (4.35,-1.20) {resolvent $R_j$};
\node at (4.35,-2.40) {trace polynomial};
\end{tikzpicture}
\caption{A hypothetical drop to order $j<|G|$ under \eqref{eq:small}.
Read down each column. The resolvent encodes subsets of root orderings.
Applying the trace construction of Lemma~\ref{lem:field} to it
reduces the discrepancy to a rational root test.}
\label{fig:tests}
\end{figure}

Proposition~\ref{rph:AVOID} gives avoidance over every fixed field
for every bounded rounding. Taking $K=\Q$ and using
Section~\ref{rph:NEC} closes all implications.\hfill$\square$

\paragraph{Equivalent root tests.}
The argument gives an alternative formulation of $\U(\alpha)$.
Keep the quantifiers and bounds in Definition~\ref{rph:DEF}, restrict
to polynomials monic in $H$ with no $K(Y)$-root, and require only that
$F(z,H)$ have no $K$-root. This follows from $\U(\alpha)$ since a rational
root is a fixed point.

Conversely, on a sequence as in \eqref{eq:small},
the restricted test already excludes zeros of every nonzero
$A_m(Y)$ of bounded degree $D$ and height $o(m)$ over $K_m$. Divide
by a nonzero coefficient to obtain $A'_m$. If $A_m(z)=0$ then
$A'_m$ is nonconstant. The separable polynomial $H^{D+1}-A'_m$
has no generic root, since such a root would be integral over
$K_m[Y]$, hence polynomial, contradicting the degree bound. Its
height is $h(A_m)$, and its specialization has the root zero.
This gives the required nonvanishing for the leading coefficient and
discriminant. Applying the restricted test once more, to the monic
resolvent $R_j$, excludes every drop of the permutation group as above.

It suffices to impose this test for $K=\Q$ alone. The trace
polynomial in Lemma~\ref{lem:field} is monic and separable, has no
generic rational root and satisfies the same sublinear height bound.
One can also test just the $F\in\Q[Y,H]$ irreducible over $\Q(Y)$
of $H$-degree at least two, with no monicity requirement. Indeed
$\U(\alpha)$ implies this test by transitivity. Conversely, a specialized
rational root of the trace polynomial would give one on a monic
irreducible factor of degree at least two, with height still $o(m)$
by the factor estimate in that lemma. In each rational test the
positive error constant and the cutoff may depend on the centers and the
total degree bound, as in the sequence criterion \eqref{eq:small}.

\section{Computing the threshold}\label{sec:class}

\begin{proposition}\label{rph:FULL}
Property $\U(a)$ holds if the $a_i$ are distinct and none is an
algebraic integer. It also holds for $a_i=X^{D_i}$ with distinct
positive integers $D_i$ when no positive power of $X$ is Pisot or Salem.
\end{proposition}

\begin{proof}
At the identity embedding the exponent for $a_i^M$ has coefficient
$a_i^c e_i$ with $e_i$ the $i$-th coordinate vector. Nonintegrality
gives a finite place where this character grows but the coefficient
is zero. Thus $W=\K^k$ and Theorem~\ref{rph:TUPLE} applies.

For the second assertion, if $X$ is nonintegral so is every positive
power by transitivity of integrality. For integral $X$, conjugates
arising from different $D_i$ cannot yield the same character. Indeed
if $\sigma(X^a)=X^b$ and $\sigma$ has order $t$, iteration gives
$X^{a^t}=X^{b^t}$ and hence $a=b$.
If a conjugate $X'$ of modulus greater than one has $X'/X$ of infinite
order, the place sending $X$ to $X'$ sees growth of $X^{M D_i}$ but
no matching term since equality would require $(X'/X)^{M D_i}=1$.
Again every coordinate vector belongs to $W$. Otherwise a common
power makes all conjugates of modulus greater than one coincide,
producing a Pisot or Salem number.
\end{proof}

\subsection{The surviving coordinates}\label{rph:CLASS}
We now have $a_j=X^j$ for $1\le j\le k$ and a finite threshold.
Then $X$ is integral and all conjugates of modulus greater than one
have the form $\zeta X$ for roots of unity $\zeta$. Their orders
have least common multiple exactly $h$ in \eqref{eq:rank}, since
precisely multiples of this exponent collapse them to one conjugate.

If $\beta=X^h$ has a unit-circle conjugate then its inverse, being
its complex conjugate, is also a root of the minimal polynomial.
The reciprocal polynomial therefore has the same roots. Only
$\beta^{-1}$ lies inside the circle and the other roots occur in
reciprocal pairs on it, none equal to $\pm1$. Thus $d$ is even and
at least four in the Salem case. Two distinct conjugates of $\beta$
cannot have quotient a root of unity, since moving one to $\beta$ would
give another conjugate of modulus greater than one. In particular
positive powers keep the degree, the conjugate type and the unit
status of $\beta$.

Take $M$ also divisible by $2h$. The character corresponding to
$X^{jM}$ grows precisely at places with $\sigma X=\zeta X$.
There $\sigma^{-1}(X^{jM})=X^{jM}$, and the coefficient
$\sigma^{-1}(X^{jc})$ agrees with the identity coefficient exactly
when $\zeta^{jc}=1$. Galois translates give the same test on the
whole orbit. There is no growth at finite places, and different
$j$ have disjoint sets of exponents by the same iteration. Thus
\[
 W=\operatorname{span}_{\K}\{e_j:h\nmid jc\},\qquad
 u=\frac h{\gcd(h,c)},\qquad p=\fl{k/u}.
\]
Choose $\pi$ to retain coordinates $u,2u,\ldots,pu$. For $c=0$
we have $u=1$. When $p=0$ the criterion is automatic in this class.

Let $\beta_1=\beta,\ldots,\beta_d$ be the conjugates. For $p>0$ set
$g^{w_i}=\beta_i^{uM/h}$, possible by the presence of the $u$-th
coordinate and all its conjugates. Then
\begin{equation}\label{eq:powers}
 x_i(t)=\beta_i^{uc/h}t^{w_i},\qquad
 P(t)=\left(\sum_{i=1}^d x_i(t)^j\right)_{1\le j\le p}.
\end{equation}
Indeed coordinate $uj$ has precisely the $d$ conjugate terms of
$\beta^{juc/h}t^{jw_1}$, all distinct by the quotient observation,
and each is counted only once in forming $P$. In particular
$x_i(t_n)=\beta_i^{um/h}$.

\subsection{Ranks and monomial coordinates}\label{rph:RANK}
\smallskip\noindent\emph{Pisot conjugates.}
For Pisot $\beta$ suppose $\prod_i\beta_i^{a_i}$ is a root of unity
with integral exponents. Send a chosen conjugate to $\beta$ and take
logarithmic moduli. The coefficient of its exponent is $\log\beta$,
all others are negative and their absolute values sum to
$\log\beta-\log|\mathrm N_{\Q(\beta)/\Q}\beta|$. For a nonunit, choosing
a maximal absolute exponent forces every exponent to vanish. For a
unit choose a maximal exponent. It equals a positive weighted average
of all the others, so they all agree. Conversely the product of the
conjugates is then $\pm1$. The respective ranks are $d$ and $d-1$.
In the unit case $\prod_i x_i(t)=C$ is constant, equal to
$(\mathrm N_{\Q(\beta)/\Q}\beta)^{uc/h}$, since $uM/h$ is even.

\smallskip\noindent\emph{Salem conjugates.}
For Salem $\beta$ take one representative from each reciprocal pair.
Send each pair in turn to $\{\beta,\beta^{-1}\}$. All other
representatives have modulus one there, so a relation modulo torsion
has zero exponent on the selected representative. The rank is $d/2$
and the sums in \eqref{eq:powers} take the form
$\sum_i(x_i^j+x_i^{-j})$ on these representatives.

\smallskip\noindent\emph{A basis of characters.}
Write $w_i=u v_i$ in \eqref{eq:powers}, where
$g^{v_i}=\beta_i^{M/h}$. The $v_i$ generate the character lattice
by construction, with precisely the relations modulo torsion just
computed. A basis consists of all of them, all but the last, or one
per pair, respectively. In the second case the sum relation recovers
the omitted vector, and in the third each omitted vector is the
negative of its partner. Thus the selected $r$ vectors span $\Z^r$
and their monomials give an automorphism of the torus.

After $[N]$ the selected coordinates are $\beta_i^e(t^{v_i})^{uN}$
with $e=uc/h$. The reduction works for any $e\ge0$ here. Choose
$\lambda_i^{uN}=\beta_i^e$. In coordinates $y_i=\lambda_i t^{v_i}$
the only isogeny needed is $[uN]$. The omitted coordinates are
the inverses in the Salem case. In the unit case the product
is $C=(\mathrm N_{\Q(\beta)/\Q}\beta)^e$.

\subsection{Power sums after all common powers}\label{rph:NEWTON}
\begin{samepage}\begin{lemma}\label{lem:sums}
Over any field of characteristic zero, the following maps with
coordinates indexed by $1\le j\le p$ are dominant for $p\le r$
and have integral geometric generic fiber for $p<r$, even after
every common $N$-th power substitution.
\[
\begin{array}{@{}lll@{}}
\toprule
\text{Variables} & \text{Coordinate }j & r\\
\midrule
 x_1,\ldots,x_d\in\G & \sum_i x_i^j & d\\
 x_1,\ldots,x_d\in\G,\ \prod_i x_i=C\ne0 & \sum_i x_i^j & d-1\\
 x_1,\ldots,x_b\in\G & \sum_i(x_i^j+x_i^{-j}) & b\\
\bottomrule
\end{array}
\]
In the second row put $x_i=y_i^N$ for $i<d$ and recover $x_d$
from the product. Equivalently, after adjoining any one $\rho$
with $\rho^N=C$, take $x_i=y_i^N$ for all $i$ and
$\prod_i y_i=\rho$.
\end{lemma}\end{samepage}

\begin{proof}
The case $p=0$ is immediate. For $p>0$ we first prove dominance
including the endpoint $p=r$. For $p<r$ we then prove geometric
integrality by specialization. A second proof below uses monodromy
and also computes the group in the fixed-product case.

\smallskip\noindent\emph{From power sums to coefficients.}
Write $e_j$ for the elementary
symmetric functions and $s_j$ for the power sums, with $e_0=1$.
Newton's identities
\[
   j e_j = \sum_{a=1}^j(-1)^{a-1}e_{j-a}s_a
\]
give an invertible triangular change between the two lists through
index $p$, since the characteristic is zero. These $e_j$, with
alternating signs, are exactly the first $p$ coefficients below
the leading term of the monic polynomial with roots $x_i$.
In the third case put $w_i=x_i+x_i^{-1}$. Then $x_i^j+x_i^{-j}$
is monic of degree $j$ in $w_i$ by the recurrence
$T_{j+1}=wT_j-T_{j-1}$ with $T_0=2,T_1=w$. Summing over $i$
adds only a linear combination of lower power sums and a constant
to the $j$-th power sum of the $w_i$. Thus in all three cases the
two lists generate the same algebra and the same function field,
and algebraic independence of one list is equivalent to that of
the other.

\smallskip\noindent\emph{Dominance up to the endpoint.}
The map to \emph{all} free coefficients is finite and surjective,
restricting to nonzero constant term in the first case. The roots
and their inverses are integral in the first two cases since the
constant term is a unit, and taking $N$-th roots preserves integrality
of both. In the third case use $y^{2N}-w y^N+1=0$.
Every polynomial can be split and the roots lifted, adjusting one
lift in the second case to give the required product. Indeed
$y_d=\rho/\prod_{i<d}y_i$ gives $x_d=C/\prod_{i<d}x_i$, the
same map in the first $d-1$ variables for every choice of $\rho$.
In particular the $r$ independent variables $y_i$ are algebraic over
the field generated by the $r$ free coefficients. By transcendence
degree those coefficients are algebraically independent, as is
each prefix. This proves dominance even for $p=r$. The assertion
on geometric generic fibers only concerns $p<r$.

It suffices to work over $\C$ for either assertion. The formulas
are defined over $\Q$ or $\Q(C)$, which embeds in $\C$.
Dominance descends, as does geometric integrality of the generic
fiber, and both persist under extension of constants by the
argument of Section~\ref{rph:GEOM}. Assume from now on that $0<p<r$.
We use the field criterion of Section~\ref{rph:GEOM}. We must show
that every rational function of the independent lifts algebraic
over the first $p$ coefficients already belongs to their field.
The key is to specialize the lifts while keeping these coefficients
independent.

\smallskip\noindent\phantomsection\label{rph:FREE}
\textit{Free variables.}
Let $B$ be the polynomial algebra in the first $p$ elementary
symmetric functions of the $y_i^N$. An element of the rational function field algebraic
over $\operatorname{Frac} B$ becomes integral over $B$ upon
multiplication by a nonzero element of $B$. Hence it becomes a
polynomial $P$ in the $y_i$, by integral closedness.

Let $u$ be a $B$-endomorphism of
the polynomial ring, and let $\psi$ be a specialization injective
on $B$. We will use the implication
\[
 \psi\circ u=\psi \quad\Longrightarrow\quad uP=P .
\]
Indeed the difference $uP-P$ is
algebraic over $\operatorname{Frac} B$. If nonzero, it satisfies an
equation over $B$ with nonzero constant term, a contradiction on
applying $\psi$.

First set $y_i=0$ in the polynomial ring. The first $d-1$
coefficients remain independent,
since the remaining $d-1$ variables are algebraic over their field.
Thus multiplying $y_i$ by any $N$-th root of unity fixes $P$.
Every exponent is a multiple of $N$, so $P$ is a polynomial in
the $x_i=y_i^N$.

Next identify $x_i=x_j$ for $i\ne j$.
The common root annihilates the derivative of the monic polynomial
with these roots, so is algebraic over the first $d-1$ coefficients.
The root equation now recovers the constant term. Thus all remaining
variables are algebraic over the first $d-1$ coefficients, which
are again independent. The observation gives invariance under every
transposition.

By the fundamental theorem of symmetric polynomials,
$P$ is a polynomial in all $d$ elementary symmetric functions.
Setting the last $d-p$ of them to zero is an idempotent
$B$-endomorphism of this polynomial algebra. Using it for both
$\psi$ and $u$ shows that $P$ belongs to $B$, as required.

\smallskip\noindent\phantomsection\label{rph:PRODUCT}
\textit{Fixed product.}
Take the Laurent ring of the torus
$\prod_i y_i=\rho$, which has $d-1$ independent coordinates.
Let $B$ again be the algebra of the first $p$ elementary symmetric
functions of the $x_i$. As before we may multiply by a nonzero
element of $B$ to obtain a Laurent polynomial $P$ integral over
$B$. We claim that $P$ is fixed by every interchange
\[
   (y_i,y_j)\longmapsto (\zeta y_j,\zeta^{-1}y_i),
   \qquad \zeta^N=1.
\]
Indeed, impose $y_i=\zeta y_j$, keeping $d-2$ independent coordinates
and using a third index to adjust the product. Such an index exists
since $1\le p\le d-2$. Write the monic polynomial with roots $x_i$
as $G(X)+aX$, where $G$ has zero linear coefficient. The repeated
root $t=x_i=x_j$ satisfies $tG'(t)-G(t)=0$. This equation is
nontrivial because $G(0)\ne0$, and $a=-G'(t)$. Thus all the $y_i$
are algebraic over the field of the first $d-2$ coefficients. These
coefficients remain independent, so the specialization is injective
on $B$. The observation above proves the claim.

Taking $\zeta=1$ gives ordinary permutations. Composing an interchange
with its ordinary version multiplies one coordinate by $\zeta$ and
another by $\zeta^{-1}$. Using the last coordinate for compensation
gives every change of lifts with the prescribed product.

Consequently every embedding of the rational function field over the field $T$ of
all $d-1$ free coefficients gives the same image of $P$. Indeed the
images of the $x_i$ differ only by a permutation, and the images of
the $y_i$ are lifts with product $\rho$. The extension is finite
separable, so $P\in T$. This same $P$ is integral over $B$ and hence
over the polynomial ring in all $d-1$ free coefficients. Integral
closedness puts $P$ in that ring. Setting the last $d-1-p$
coefficients to zero as before gives $P\in B$.

\smallskip\noindent\phantomsection\label{rph:PAIR}
\textit{Reciprocal pairs.}
Use the same Laurent ring argument, now with $b$ independent
coordinates and with the coefficients formed from $w_i=y_i^N+y_i^{-N}$.
The interchange of $y_i$ and $y_j$ fixes $P$ by the repeated-root
argument for the first row, since each $y_i$ is algebraic over $w_i$.

For $\zeta^N=1$ consider also $y_i\mapsto\zeta/y_i$. Specialize
$y_i$ to a square root of $\zeta$. Now $w_i$ is a known constant
equal to $2$ or $-2$. The root equation determines the constant
coefficient from the first $b-1$ coefficients. The other $b-1$
variables are algebraic over these, so the specialization is again
injective on $B$. Hence each of these inversions fixes $P$.
Their products give all multiplications by $N$-th roots of unity.
These operations and inversion account for all lifts of each $w_i$,
by the quadratic equation for $y_i^N$. As in the second row,
invariance under all orderings and choices gives membership in
the field of all coefficients, and projection gives membership in $B$.

\end{proof}

\begin{proof}[Second proof of geometric integrality in Lemma~\ref{lem:sums}]
Keep $0<p<r$ and use the same change to coefficients.
In all three cases we seek a loop transporting one entire ordered
list of lifts to another. We use these permutations in two ways,
first to prove connectedness of the ordered cover and then to
compare embeddings of function fields. After giving both deductions
we compute the permutations for each family.

\smallskip\noindent\emph{The ordered cover.}
Fix the first $p$ coefficients at their geometric generic point.
In the remaining coefficient space remove collisions and roots at
the forbidden values, $0$ in the first two cases and $\pm2$ in
the third. Explicitly, invert the product of the resultant of the
monic polynomial and its derivative with the polynomial's value at
$0$ or its values at $2$ and $-2$, as appropriate.

Let $m$ be the number of roots, $d$ in the first two cases and $b$
in the third. Adjoin one root at a time and divide by its monic
linear factor. This gives a finite \'etale cover of degree $m!$ for
the orderings of $m$ distinct roots. Equivalently, the Jacobian
determinant for the elementary symmetric functions in the roots
$z_i$ is $\prod_{i<j}(z_i-z_j)$, a unit on this open. In the second
case take the base change to the prescribed constant term. The lift maps are \'etale
away from the indicated values, by differentiation. The resulting
fiber consists of all orderings and one lift per root, subject in
the second case to the prescribed product. This last condition
selects a union of components since the product ranges over the
distinct $N$-th roots of $C$.

These equations identify the open
of the original geometric generic fiber with the indicated cover,
even on points over rings. Indeed, the lifts recover the ordered
roots by the defining power or reciprocal formulas, and in the
fixed-product case the product determines the last lift.
Figure~\ref{fig:ordered} shows the three levels of this construction.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,>=Latex,line width=.6pt]
\node (y) at (0,0) {$(y_1,\ldots,y_m)$};
\node (yp) at (9,0) {$(y'_1,\ldots,y'_m)$};
\node (z) at (0,-1.05) {$(z_1,\ldots,z_m)$};
\node (zp) at (9,-1.05) {$(z'_1,\ldots,z'_m)$};
\node (c) at (0,-2.1) {$\mathbf c$};
\node (cp) at (9,-2.1) {$\mathbf c$};
\draw[->] (y) -- (z);
\draw[->] (yp) -- (zp);
\draw[->] (z) -- (c);
\draw[->] (zp) -- (cp);
\draw[->,ink] (y) -- (yp) node[midway,above] {continue all lifts together};
\draw[->,ink] (z) -- (zp) node[midway,above] {continue the ordered roots};
\draw[->,ink] (c) -- (cp) node[midway,above] {one loop in coefficient space};
\end{tikzpicture}
\caption{A loop based at $\mathbf c$ need only close on the bottom
row. The vertical arrows first recover each root $z_i=y_i^N$
(or $y_i^N+y_i^{-N}$ for reciprocal pairs), then recover the
coefficients. In the fixed-product case both lists of lifts have
product $\rho$. We need to join any two permitted top lists over
$\mathbf c$ by lifting the \emph{same} loop in every coordinate.}
\label{fig:ordered}
\end{figure}

\smallskip\noindent\emph{Why connectedness suffices.}
Before extending
the target function field to its algebraic closure the generic fiber
is integral by localization of a domain. Multiplication by the
nonzero product defining the open is injective there, and remains so
by flatness after scalar extension. Thus the full geometric coordinate
ring injects into its localization. The latter is a domain if the
cover is connected, being finite \'etale over a smooth integral base.

Indeed, let $A$ be the base ring, $K$ its fraction field and
$B$ the coordinate ring of the cover. The generic algebra
$B\otimes_A K$ is a product of fields. Each idempotent $e$ there
is integral over $B$, since $e^2-e=0$. As $A$ is normal and $B$
is \'etale over $A$, smooth base change for integral closure identifies
the integral closure of $B$ in $B\otimes_A K$ with $B$. Thus $e$
extends to the cover. Connectedness leaves just one generic factor,
and flatness embeds $B$ in that field.

\smallskip\noindent\emph{From transitivity to connectedness.}
We can compute over $\C$ by descending the data including the
generic top coefficients to a finitely generated field and embedding
its algebraic closure in $\C$. Geometric integrality is unchanged by
extension of algebraically closed fields. By \cite[Exp.~XII, Corollary 2.6
and Theorem 5.1]{SGA} it suffices to show transitivity of the action on these
choices.

This implication can also be seen directly. Identify the
algebraic closure of the field of the $r$ variables with $\C$
as abstract fields, moving the original complex constants as well.
Indeed both are algebraically closed of characteristic zero and
have the same uncountable cardinality, hence the same transcendence
degree over $\Q$.

Restrict this isomorphism to obtain an injective ring map from the
localized coefficient ring to $\C$. We keep its restriction to
the original constants fixed along every path. Every nonzero idempotent
of the cover takes the value one somewhere in that fiber, since
flatness keeps it nonzero over the fraction field. Its value is
constant along each lifted path by continuity. Transitivity thus
precludes a nontrivial idempotent, by applying the same argument
to its complement.

\smallskip\noindent\emph{Varying one coefficient.}
We use a line in the remaining coefficient space. The
noncollision requirements below are open polynomial conditions,
nonempty by the examples given. Thus the remaining fixed coefficients
can be chosen with these properties over the geometric generic top
coefficients. A nonzero polynomial in all the coefficients stays
nonzero in the remaining ones. A transitive action on the punctured
line suffices for the whole open.

Choose paths to small positive
circles about the punctures so that the resulting based loops
generate the fundamental group. One way is to split the plane
recursively into pairs of convex open regions meeting in a
puncture-free strip. Take a base point in the overlap, apply
van Kampen and transport the loops to the desired base point.
In a region with one puncture use radial retraction onto a small
circle.

The loop at infinity is the inverse product of the
finite loops in a compatible boundary order. To arrange this order,
choose a real linear projection separating the punctures and
cut in the two opposite transverse directions. In the resulting
two slit planes one may deform the upper and lower arcs of the
small circles. Between successive cuts the connecting paths cancel,
leaving a large positive circle. In the coordinate $1/z$ its inverse
is positive about infinity.

\smallskip\noindent\emph{An alternative comparison on function fields.}
We can also use transitivity directly in the field criterion.
Write $T$ for the field of all free coefficients. For an element
of the source function field algebraic over the first $p$
coefficients, clear a denominator from those coefficients to make
the element integral. It is then a Laurent polynomial in the lifted
coordinates, since their Laurent ring is integrally closed.

Compare two embeddings of the source field over $T$ into
$\overline T$. Identify $\overline T$ abstractly with $\C$.
Both algebraically closed fields have characteristic zero and
transcendence degree the cardinality of the continuum. This
identification may move the constants. The free coefficients remain
independent over the image of the constant field, so the line
through this point satisfies the open conditions below and its
starting value is an ordinary one.

The embeddings give two orderings with lifts in the same fiber.
Transitivity gives a loop taking one list to the other. Continue
all entries along this loop. The first $p$ coefficients stay fixed
by the factorization of the moving polynomial. In the second case
the product of the lifts is continuous and its $N$-th power is
constant, so the product stays fixed. The Laurent polynomial takes
values in the finite root set of its integral equation throughout
the path and hence has equal values at the two ends.

Separability now puts the original element in $T$. As $T$ is purely transcendental
over the first $p$ coefficients, the element already belongs to
their field.

\smallskip\noindent\emph{Free variables.}
Vary the constant term, writing the equation as $f(x)=t$.
The critical points are simple with distinct critical values,
and $f(0)$ is a regular value, as for $x^d-x$. The finite
critical loops give transpositions generating $S_d$, since the punctured
source line is connected. After $x=y^N$ the loop around $f(0)$ cycles
the $N$ lifts in just one block and fixes all other lifts. Conjugating
gives independent cycles in each block. Together with the surjection
onto $S_d$ this gives transitivity on orderings and choices. For related
wreath products with freely varying sparse coefficients see
\cite[Theorem 1.5]{EL}.

\smallskip\noindent\emph{Fixed product.}
The constant term is prescribed, so vary the linear coefficient by taking
\[
 t=-\frac{x^d+c_1x^{d-1}+\cdots+c_{d-2}x^2+C'}{x},
 \qquad C'=(-1)^d C.
\]
The derivative has numerator of degree $d$ with nonzero constant.
For all intermediate coefficients zero its $d$ zeros satisfy
$x^d=C'/(d-1)$, with distinct critical values $-d x^{d-1}$.
Thus generically there are $d$ simple finite branch values.
Both $0$ and $\infty$ map to infinity. A based meridian about each
finite branch value exchanges two blocks of lifts under $x=y^N$ by
opposite shifts and fixes every other lift. Indeed the local
inertia squares to the identity
and commutes with cyclic multiplication by $\zeta_N$, a fixed
primitive $N$-th root of unity.

The degree-$d$ rational function has connected punctured source,
so the transpositions give a connected multigraph on $d$ vertices
with $d$ edges. Choose a spanning tree and label each block as
$r_i\zeta_N^a$ for $a\in\Z/N\Z$. Starting at the root of the tree,
choose the $r_i$ so that along each tree edge the interchange
preserves the labels. The group contains the pure block permutations
$S_d$. Just one edge remains, with shifts $h,-h$.
Figure~\ref{fig:shifts} tracks this last interchange on two labels.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,>=Latex,
 block/.style={circle,draw=ink,inner sep=1pt,minimum size=16pt},
 line width=.65pt]
\node[block] (i) at (0,0) {$i$};
\node[block] (j) at (3.6,0) {$j$};
\node[block] (k) at (.9,-1.25) {$k$};
\node[block] (l) at (2.7,-1.25) {$l$};
\draw (i) -- (k) -- (l) -- (j);
\draw[ink,dashed,line width=.9pt] (i) -- (j)
    node[midway,above] {extra edge};
\node at (1.8,-1.92) {tree edges preserve labels};
\draw[black!35] (4.55,.55) -- (4.55,-2.12);
\node at (7.55,.38) {shifted swap};
\node at (10.85,.38) {pure swap};
\foreach \id/\x/\s/\t in {a/5.9/a/b,b/9.2/{b-h}/{a+h},c/12.5/{a+h}/{b-h}}{
 \node (top\id) at (\x,-.46) {$\s$};
 \node (low\id) at (\x,-1.63) {$\t$};
}
\node at (5.14,-.46) {$i$};
\node at (5.14,-1.63) {$j$};
\draw[->,ink] (topa.east) -- (lowb.west);
\draw[->,ink,preaction={draw=white,line width=3pt}] (lowa.east) -- (topb.west);
\draw[->] (topb.east) -- (lowc.west);
\draw[->,preaction={draw=white,line width=3pt}] (lowb.east) -- (topc.west);
\end{tikzpicture}
\caption{Fixed product, illustrated with four blocks. The dashed edge
exchanges blocks $i,j$ with opposite shifts. Read the labels in
$\Z/N\Z$ from left to right. A pure swap from the tree returns each
lift to its original block. The changes sum to zero,
even if the product condition prescribes a nonzero sum of labels.}
\label{fig:shifts}
\end{figure}

The degree-$Nd$ composite in $y$ also has connected punctured source,
so it acts transitively on its sheets. Every generator preserves
the label modulo $\langle h\rangle$, forcing $h$ to generate
$\Z/N\Z$. Multiplying the last interchange by its pure version
gives a translation by $h(e_i-e_j)$ up to sign. Conjugating and
taking powers gives every difference $e_i-e_j$. Every generator
has shift sum zero, so the full group on sheets is
\begin{equation}\label{eq:product}
 \ker\bigl((\Z/N\Z)^d\xrightarrow{\ \sum\ }\Z/N\Z\bigr)\rtimes S_d .
\end{equation}
This includes $N=1$ with trivial translation group.

\smallskip\noindent\emph{From single sheets to simultaneous choices.}
With $R_*=\prod_i r_i$, write $\rho/R_*=\zeta_N^{b_0}$.
Distinguish the condition on a choice $a$ from the condition on
the difference of two choices with matching orderings.
\[
 \prod_i r_i\zeta_N^{a_i}=\rho
 \ \Longleftrightarrow\ \sum_i a_i=b_0,
 \qquad
 \sum_i(a'_i-a_i)=0
 \quad\text{for two permitted choices }a,a'.
\]
The sum $b_0$ need not vanish. Match the orderings by a pure
permutation, then use the zero-sum translation in \eqref{eq:product}
to match all labels at once.

\smallskip\noindent\emph{Reciprocal pairs.}
Vary the constant term in $f(w)=t$ of degree $b$. The $b-1$ simple
critical values and $f(2),f(-2)$ are all distinct. For example use
$f(w)=w^b-\lambda w$ for generic small nonzero $\lambda$. The
critical values are distinct and tend to zero, while $f(2)$ and
$f(-2)$ stay away from zero and differ.
The map $w=y^N+y^{-N}$ has degree $2N$ with finite branch values
$\pm2$. Multiplication by $\zeta_N$ and inversion generate its
$2N$ deck transformations, acting regularly on an ordinary fiber,
also for $N=1$.

The transpositions at the critical values of $f$ give a tree on
$b$ vertices with $b-1$ edges. Each lifted interchange is a bijection
between two blocks and its inverse, fixing the others. Transport
labels along the tree to obtain pure block permutations.

Each of the two loops at $f(2)$ and $f(-2)$ acts in a single block.
Move these actions by pure permutations into the \emph{same} block
and let $H$ be the group they generate there. If $H$ were intransitive,
copying one proper orbit into every block would give a nonempty
proper set invariant under all finite loops. This contradicts
connectedness of the punctured source of the composite rational
function. Thus $H$ is transitive. Its independent copies in the
blocks and the pure permutations give transitivity on the orderings
and all choices.
\end{proof}

\subsection{The two sides of the boundary}
\begin{proof}[Proof of Theorem~\ref{rph:THRESH} for $D_i=i$]
\phantomsection\label{rph:BELOW}
For $r(X)=\infty$ use Proposition~\ref{rph:FULL}. For $k<r(X)<\infty$
one has $p\le k<r(X)$ in every residue class.
Lemma~\ref{lem:sums} applied to \eqref{eq:powers}, with the coordinates
of Section~\ref{rph:RANK}, gives \eqref{eq:G} for every $c$.
Apply Theorem~\ref{rph:TUPLE}.

\phantomsection\label{rph:ABOVE}
\emph{At and above the threshold.}
Conversely suppose $k\ge r=r(X)$ is finite. At $c=0$ all the first
$r$ coordinates survive. We exhibit a thin set directly. Take $m=2hn$ with $n$
even and put $x_i=\beta_i^n$. The product in the unit case is now
one. Each trace is a rational algebraic integer, and every conjugate
other than $\beta$ has modulus at most one. Thus
\[
 \sum_i x_i^{2j}\in\Z,\qquad
 \left|X^{jm}-\sum_i x_i^{2j}\right|\le d
 \qquad (1\le j\le r).
\]
For any bounded rounding the difference between the first $r$
rounded coordinates and these traces therefore takes only finitely
many integral values. We may restrict $n$ to multiples of $M/h$
and fix the whole difference vector on an infinite subsequence.
Let $K$ be the splitting field of the minimal polynomial of $X$. The first $r$ coordinates
then lie in one translate $S$ of the image of \emph{all} $K$-points
of the torus in Lemma~\ref{lem:sums}, with the squaring map
precomposed.

Here $m\equiv0\bmod M$, so all $r$ of these coordinates survive. The monomial change to the
standard coordinates is invertible, and the subsequent translation
preserves algebraic independence. Thus the translated map is
dominant, and the extension of function fields is finite.

Extending constants to $\C$ leaves its degree unchanged. Otherwise,
after clearing denominators, take a nonzero relation of smaller
degree in a primitive element with the fewest terms. Normalize one
coefficient to one. As in the image argument in Appendix~\ref{app:checks},
subtract a conjugate over $K$. This preserves the degree bound and
removes the chosen term, so all coefficients lie in $K$, a contradiction.
The same element still generates after extension.

The tower through
the squared coordinates shows that $2^r$ divides the degree, so $S$
is thin over $K$. The cylinder $S\times K^{k-r}$ is thin by projection
onto the first $r$ coordinates. Its intersection with $\Q^k$ is thin by
Section~\ref{rph:NEC} and contains the rounded tuples at the very same
times, proving failure.
The rank assertion was proved in Section~\ref{rph:RANK}.
\end{proof}
\subsection{Power sums with gaps and with vector coefficients}\label{rph:SPARSE}

Lemma~\ref{lem:sparse} allows the gaps between exponents in
Theorem~\ref{rph:THRESH}. Lemma~\ref{lem:mixed} allows several
powers in each output and gives the geometric input for
Section~\ref{rph:COEFFICIENTS}.
In both cases we verify the field criterion of Section~\ref{rph:GEOM}
over $\C$. For a map $F$ with source a torus and Laurent ring $R$,
it suffices to prove algebraic independence of the outputs and
\begin{equation}\label{eq:laurent-closure}
 H\in R,\quad H\text{ algebraic over }\C(F)
       \quad\Longrightarrow\quad H\in\C[F].
\end{equation}
Indeed, a rational function algebraic over $\C(F)$ becomes integral
over $\C[F]$ after multiplication by a nonzero element of $\C[F]$.
The multiple lies in $R$ by normality. Applying
\eqref{eq:laurent-closure} and dividing gives the result.

\subsubsection{One exponent in each row}
\begin{lemma}\label{lem:sparse}
Let $0\le p<s$ and let $E_1,\ldots,E_p$ be distinct positive
integers. Take $A_{ji},C_j\in\C^\times$ and $B_{ji}\in\C$.
Each of the following maps $\G^s\to\A^p$ is dominant with integral
geometric generic fiber.
\[
 \begin{aligned}
 F_j(y)&=\sum_{i=1}^s(A_{ji}y_i^{E_j}+B_{ji}y_i^{-E_j}),\\
 G_j(y)&=\sum_{i=1}^s A_{ji}y_i^{E_j}
                   +C_j(y_1\cdots y_s)^{-E_j}.
 \end{aligned}
\]
This holds also with $E_j$ replaced throughout by $NE_j$ for any
integer $N\ge1$.
\end{lemma}

\begin{proof}
The new exponents are again distinct and positive. The case $p=0$
is immediate. We treat $F$ first, allowing an extra output
$z=\prod_i y_i$ if the total number of outputs is still less than $s$.
In this auxiliary case we show that every $H\in R$ algebraic over
$\C(F,z)$ lies in $\C[F,z,z^{-1}]$.

\smallskip\noindent\emph{Omit a column to solve for the coefficients.}
Write $D_i=y_i\partial/\partial y_i$. Let $M$ have rows
$\dd F_j$ in the basis $\dd y_i/y_i$, with the extra row
$\dd z/z$ indexed by $E_0=0$ when present. Thus
\[
 M_{ji}=E_j(A_{ji}y_i^{E_j}-B_{ji}y_i^{-E_j}),\qquad
 M_{0i}=1\quad\text{for the extra row}.
\]
Every maximal minor is nonzero. Assign its columns bijectively to the
rows and take the positive power in each ordinary row. The resulting
monomial records the assignment, since the exponents are distinct
and the extra row alone contributes exponent zero. Its coefficient
is nonzero. Full row rank gives algebraic independence in
characteristic zero.

For a Laurent polynomial $H$ algebraic over the field of the outputs,
differentiating a minimal equation gives a rational row $q$ with
\begin{equation}\label{eq:row-system}
             D_i H=\sum_j q_j M_{ji} \qquad\text{for all }i .
\end{equation}
The sum includes the extra row when present. The coefficient of
$\dd H$ before division is nonzero by separability.

Fix $a$. We can solve \eqref{eq:row-system} using a maximal minor
that omits column $a$. Its determinant and cofactors are independent
of $y_a$. Thus in the factorial ring $R$ a reduced denominator of
$q_j$ divides this determinant. Its width in $y_a$ (largest exponent
minus smallest) must be zero, since widths add under multiplication.
Varying $a$ shows that the denominator is a scalar times a monomial,
hence a unit. This works for \emph{any} Laurent left side in the
row span over $\operatorname{Frac}R$.

\smallskip\noindent\emph{Differentiate once more.}
We now consider all Laurent solutions $(H,q)$ of
\eqref{eq:row-system}. The rows are closed, so commuting $D_i,D_k$
gives
\begin{equation}\label{eq:closed-system}
           \sum_j (D_i q_j) M_{jk}=\sum_j (D_k q_j) M_{ji}.
\end{equation}
To isolate row $m$, solve $M u=e_m$ over the fraction field.
Multiply by $u_k$ and sum over $k$ to get
\[
    D_i q_m=\sum_j r_j M_{ji},\qquad r_j=\sum_k u_k D_k q_j.
\]
The denominator argument gives $r_j\in R$. Moreover, $q_j=0$ implies
$r_j=0$. Thus no new rows enter the system for $q_m$.

\smallskip\noindent\emph{Return to the omitted column.}
Fix a positive exponent $E_m$ and assume $q_j=0$ whenever $E_j>E_m$.
Suppose the $y_a$-exponents of $H$ lie in $[L,U]$.
Solving without column $a$ preserves both bounds for every $q_j$,
since $D_i$ preserves exponent bounds and the inverse matrix is
independent of $y_a$. Now use the equation for column $a$ itself,
as in Figure~\ref{fig:minor}.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,>=Latex]
 \begin{scope}[x=.63cm,y=.53cm]
  \fill[ink!14] (0,0) rectangle (2,3) (3,0) rectangle (4,3);
  \draw[step=1,black!55] (0,0) grid (5,3);
  \draw[ink,thick] (0,0) rectangle (2,3) (3,0) rectangle (4,3);
  \draw[thick,dashed] (2.5,-.1) -- (2.5,3.1);
  \node at (2.5,3.6) {$a$};
  \node at (2.5,-.73) {solve without $a$};
 \end{scope}
 \draw[->,thick] (3.55,.8) -- (4.58,.8);
 \begin{scope}[shift={(5,0)},x=.68cm,y=.53cm]
  \node[anchor=east] at (.5,2.75) {$H$};
  \node[anchor=east] at (.5,1.38) {$q_j$};
  \node[anchor=east] at (.5,0) {$q_m$};
  \foreach \y in {2.75,1.38} {
    \filldraw[fill=ink!12,draw=ink] (.75,\y-.24) rectangle (6.75,\y+.24);
  }
  \filldraw[fill=ink!28,draw=ink,thick] (.75,-.24) rectangle (5.75,.24);
  \draw[dashed] (.75,-.4)--(.75,3.17) (6.75,-.4)--(6.75,3.17);
  \node at (.75,3.66) {$L$};
  \node at (6.75,3.66) {$U$};
  \node at (5.75,-.8) {$U-1$};
  \draw[<-] (7.02,1.38)--(7.82,1.38) node[right] {all rows};
  \draw[<-] (5.95,0)--(7.82,0) node[right] {use column $a$};
 \end{scope}
\end{tikzpicture}
\caption{Column $a$ in \eqref{eq:row-system} (schematic).
On the left the shaded columns form a maximal minor.
On the right the bars bound the $y_a$-exponents. The equation omitted
in the first step shortens the interval for the coefficient of the
highest remaining positive exponent $E_m$.}
\label{fig:minor}
\end{figure}

Only $E_m A_{ma}y_a^{E_m}q_m$ can contribute at exponent $U+E_m$.
The left side stops at $U$, so the coefficient of $y_a^U$ in $q_m$
vanishes. This works even for $E_m=1$ with the extra row present.

\smallskip\noindent\emph{Integrate and remove a row.}
We claim that $H$ is a polynomial in $F_m$ whose coefficients satisfy
systems using only lower rows, including the extra row if present.
Induct on the number of integers in $[L,U]$, with the empty interval
giving $H=0$. The system for $q_m$ still uses only exponents at
most $E_m$, and its bounds are $[L,U-1]$. Hence we obtain the first
expansion below by induction. Integrate it term by term.
\[
          q_m=\sum_d h_d F_m^d,\qquad
          P=\sum_d h_d\,\frac{F_m^{d+1}}{d+1}.
\]
Each $\dd h_d$ uses only lower rows. Thus the coefficient of $\dd F_m$
in $\dd P$ is $q_m$, and $\dd(H-P)$ uses only lower rows as well.
This proves the claim.

Induct on the largest allowed positive exponent. When no positive
rows remain, $H$ is constant if there is no extra row. If that row
is present, all $D_i H$ are equal, so every monomial has equal
exponents in all variables and $H\in\C[z,z^{-1}]$.

\smallskip\noindent\emph{Recover the product-one torus.}
For $G$, write $n=s+1$ and $y_n=(\prod_{i=1}^s y_i)^{-1}$,
so $G_j=\sum_{i=1}^n A_{ji}y_i^{E_j}$ with $A_{jn}=C_j$.
Take $n$ independent variables $x_i$. Put
\[
 z=\prod_i x_i,\qquad \phi(y_i)=x_i^n/z,\qquad
 T_j=\sum_{i=1}^n A_{ji}x_i^{nE_j}=z^{E_j}\phi(G_j).
\]
The substitution $\phi$ respects the product relation. The preceding
calculation applies to $T_1,\ldots,T_p,z$ since $p+1<n$.
Their independence gives independence of the $T_j/z^{E_j}$, hence
of the $G_j$. If $H$ is Laurent and algebraic over $\C(G)$, then
$\phi(H)$ is algebraic over $\C(T_1,\ldots,T_p,z)$ and hence lies
in $\C[z,z^{-1},T_1,\ldots,T_p]$.

Now substitute $x_i=y_i$ for all $i$, taking $z$ to $1$. The
composite substitution on the product-one torus is $y_i\mapsto y_i^n$.
It is injective on the Laurent ring since it multiplies every
exponent in the $s$ independent variables by $n$. Thus the polynomial
identity for the image of $H$ in the images of the $G_j$ already
holds before substitution. This proves \eqref{eq:laurent-closure}
for $G$.
\end{proof}

\subsubsection{Several powers in each output}

For vector coefficients, the row to integrate may be a linear
combination of outputs. We will choose it using a leading
coefficient in one variable. First we need a rank condition to
control denominators.

\begin{lemma}\label{lem:mixed}
Let $I=\{1,\ldots,n\}$ and $A_{ji},B_{ji}\in\C^p$ for $i\in I$ and
$1\le j\le J$. Set
\[
 V_i=\operatorname{span}_{\C}\{A_{ji},B_{ji}:1\le j\le J\},
 \qquad \rho(S)=\dim\sum_{i\in S}V_i .
\]
Suppose
\begin{equation}\label{eq:coeff-rank}
 \rho(I)=p,\qquad |S|+p<n+\rho(S)\qquad(S\subsetneq I).
\end{equation}
For each integer $N\ge1$, the map
\[
 F(y)=\sum_{i\in I}\sum_{j=1}^J
       (A_{ji}y_i^{Nj}+B_{ji}y_i^{-Nj})
\]
to $\A^p$ is dominant with integral geometric generic fiber in each
of the following settings.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item The $y_i$ are independent torus coordinates and $p<n$.
 \item The product $\prod_{i\in I}y_i$ is one, $B_{ji}=0$ for all
       $j,i$, and $p<n-1$. Here $y_1,\ldots,y_{n-1}$ are independent.
\end{enumerate}
\end{lemma}

\begin{proof}
The case $p=0$ is immediate. For $p>0$, write the logarithmic
derivative of the $i$th summand as a column
\[
 C_i=\sum_{j=1}^J Nj\,(A_{ji}y_i^{Nj}-B_{ji}y_i^{-Nj}).
\]
In case (i) the logarithmic Jacobian $M$ has columns $C_i$.
In case (ii) it has columns $C_i-C_n$ for $i<n$, since
$y_n=(y_1\cdots y_{n-1})^{-1}$.

\smallskip\noindent\emph{How many parameters can a rank drop leave?}
At a point over any extension field of $\C$, a row dependence
gives a covector $\lambda$, normalized to have one entry equal to
one, with
\[
 \lambda C_i=\mu\quad(i\in I),\qquad
 \mu=0\ \text{in (i)},\qquad \mu=\lambda C_n\ \text{in (ii)}.
\]
Put $D=\C(\lambda)$ and $S=\{i:\lambda V_i=0\}$. Since the $V_i$
span $\C^p$, $S$ is proper. The entries of $\lambda$ span a
$\C$-space of dimension at most $p-\rho(S)$, by applying $\lambda$
to $\C^p$. This space contains $1$, so $D$ has transcendence degree
at most $p-\rho(S)-1$.

In (ii), $\mu$ is algebraic over $D$. Otherwise take a valuation
ring of the ambient field containing $D$ but missing $\mu$.
Such a ring exists by the valuation criterion for integral closure.
Each expression $\lambda C_i$ is a polynomial in $y_i$ over $D$,
so every $y_i$ lies outside the valuation ring. All their inverses
belong to it. This contradicts $y_i=\prod_{k\ne i} y_k^{-1}$.

For $i\notin S$ the equation $\lambda C_i=\mu$ now makes $y_i$
algebraic over $D$ in either case. Indeed, the distinct nonzero
powers have at least one nonzero coefficient after applying
$\lambda$. In (ii) with $S\ne\varnothing$ the product determines
one further coordinate. Thus \eqref{eq:coeff-rank} gives the bounds
\[
\begin{array}{@{}lll@{}}
\toprule
 &\operatorname{trdeg}_D D(y_i:i\in I)
 &\operatorname{trdeg}_{\C}\C(y_i:i\in I)\\
\midrule
 \text{(i)} & \le |S| & \le p-\rho(S)-1+|S|\le n-2\\
 \text{(ii)},\ S\ne\varnothing & \le |S|-1 & \le p-\rho(S)-2+|S|\le n-3\\
 \text{(ii)},\ S=\varnothing & 0 & \le p-1\le n-3\\
\bottomrule
\end{array}
\]

\smallskip\noindent\emph{Removing denominators.}
The bounds give full row rank at the generic point and modulo every
irreducible element of $R$. Indeed, among $s$ independent coordinates
($s=n$ or $n-1$), at least $s-1$ stay independent in the fraction
field of such a quotient. Choose a variable in which the irreducible
element has positive width. It cannot divide a nonzero relation
in the other variables, by additivity of width.

As before, full generic rank gives algebraic independence. For any
Laurent left side of \eqref{eq:row-system}, a rational solution $q$
has Laurent entries. Clear a common denominator. Modulo any prime
factor of that denominator, the numerators give a row dependence
and hence all vanish. Cancel the factor and repeat.

\smallskip\noindent\emph{Choosing a direction.}
Consider the Laurent solutions of \eqref{eq:row-system}, starting
with one obtained by differentiating a minimal equation for $H$.
For a constant vector $v\in\C^p$, solve $M u=v$ over the fraction
field. Applying \eqref{eq:closed-system} as before gives
\[
 \dd(qv)=r\,\dd F,\qquad r_j=\sum_k u_k D_k q_j,\qquad r_j\in R .
\]
In particular $qw=0$ implies $rw=0$ for every constant vector $w$.

Fix a subspace $W\subseteq\C^p$ and consider all solutions $(H,q)$
with $qW=0$. If $W=\C^p$ then $q=0$ and $H$ is constant. Otherwise
choose $a$ with $V_a\not\subseteq W$. Choose the largest $j$ with
$A_{ja}\notin W$ and put $v=A_{ja}$. If no such $j$ exists,
we are in (i) and use the largest $j$ with $B_{ja}\notin W$,
putting $v=B_{ja}$. For this choice, we seek a weight $\omega$
on monomials such that for all these solutions and integers $L,U$,
\begin{equation}\label{eq:shorter}
   \omega(\operatorname{supp}H)\subseteq[L,U]
   \quad\Longrightarrow\quad
   \omega(\operatorname{supp}(qv))\subseteq[L,U-1].
\end{equation}

\smallskip\noindent\emph{Columns available after omission.}
At the generic point, for any $a$, the $C_i$ with $i\ne a$ span
the target over the fraction field. Indeed the $n-1$ remaining
$y_i$ are independent in both cases. A relation $\lambda C_i=0$
on these columns would give the first bound in the table, with
$S$ taken among the remaining indices. That bound is still $n-2$
since \eqref{eq:coeff-rank} applies to this $S$.

In (i) give $y_a$ weight $1$ if $v=A_{ja}$ and $-1$ if we chose
$B_{ja}$. Give all other variables weight zero. Solving without
column $a$ preserves both bounds on every entry of $q$, as in
Figure~\ref{fig:minor}. Also $q C_a=D_a H$ has upper bound $U$.

\smallskip\noindent\emph{Two omitted columns on the product-one torus.}
In (ii) choose $p$ independent columns among the $C_i$ with
$i\ne a$. Since $p<n-1$, some $b\ne a$ lies outside this choice.
Give $y_a$ weight $1$, $y_b$ weight $-1$ and
all other coordinates weight zero. Thus $\omega(y^\nu)=\nu_a-\nu_b$
is well defined under the product relation. Set $D_n=0$ on the
Laurent ring in the first $n-1$ variables. For all $i$ we have
\[
 (D_i-D_b)H=q(C_i-C_b).
\]
The correction $C_b$ has only negative weights. Figure~\ref{fig:compensate}
shows the effect of this shift.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,>=Latex,x=1cm,y=.68cm]
 \node[anchor=east] at (-.15,3.6) {$q C_i$};
 \node[anchor=east] at (-.15,2.4) {$q C_b$};
 \node[anchor=east] at (-.15,1.2) {$(D_i-D_b)H$};
 \fill[ink!12] (0,3.36) rectangle (6,3.84);
 \fill[ink!42] (5.22,3.36) rectangle (6,3.84);
 \fill[ink!12] (0,2.16) rectangle (5.22,2.64);
 \fill[ink!12] (0,.96) rectangle (3.66,1.44);
 \foreach \y/\x in {3.6/6,2.4/5.22,1.2/3.66}{
    \draw[ink,thick] (0,\y-.24)--(\x,\y-.24)--(\x,\y+.24)--(0,\y+.24);
 }
 \draw[->] (-.2,.32)--(7,.32) node[right] {weight};
 \foreach \x/\k/\y in {3.66/U/.96,5.22/{t-1}/2.16,6/t/3.36}{
   \draw[dashed] (\x,.32)--(\x,\y);
   \node[below] at (\x,.32) {$\k$};
 }
 \draw[->,ink] (7.48,3.6) -- (6.09,3.6);
 \node[anchor=west] at (7.55,3.6) {$q^{[t]}C_i$};
 \node[anchor=west] at (7.55,2.4) {$C_b$ lowers weight};
 \node[anchor=west] at (7.55,1.2) {bound from $H$};
\end{tikzpicture}
\caption{Upper bounds on the product-one torus for $i\ne a,b$ (schematic).
Suppose the highest weight $t$ in $q$ exceeds $U$, the upper bound
for $H$. Only the top bar can reach $t$. Since the bottom expression
is the difference of the first two, the highlighted component
$q^{[t]}C_i$ must vanish for every retained column $C_i$.}
\label{fig:compensate}
\end{figure}

Suppose the largest weight $t$ among the entries of $q$ exceeds $U$.
For $i\ne a,b$ the left side has no part of weight $t$.
The column $C_i$ has weight zero. Thus the weight-$t$ part $q^{[t]}$
annihilates all the retained columns, contradicting their rank $p$. Interchanging $a,b$
gives the lower bound $L$. Finally $q C_a$ has upper bound $U$,
by adding $q C_b$ back to $(D_a-D_b)H$.

\smallskip\noindent\emph{Shortening the interval.}
In both cases the term of $C_a$ chosen above has weight $Nj>0$
and coefficient $\pm Nj\,v$. Every higher coefficient lies in $W$.
Every lower term paired with $q$ has weight at most $U+Nj-1$.
Since $q C_a$ has upper bound $U$, the weight-$U$ part of $qv$
must vanish. Its lower bound is $L$, proving \eqref{eq:shorter}.

\smallskip\noindent\emph{Enlarging the annihilated space.}
Choose a linear form $\ell$ vanishing on $W$ with $\ell(v)=1$.
Put $f=\ell(F)$ and $W'=W+\C v$. We claim that $H$ is a polynomial
in $f$ with coefficients $h$ satisfying $\dd h=r\,\dd F$ for some
Laurent row $r$ annihilating $W'$.

Induct on the number of integers in $[L,U]$, the empty interval
giving zero. The differential of $qv$ has a row annihilating $W$,
so \eqref{eq:shorter} gives the induction hypothesis for $qv$.
As before, write
\[
   qv=\sum_d h_d f^d,\qquad P=\sum_d h_d\,\frac{f^{d+1}}{d+1}.
\]
The row for $\dd P$ annihilates $W$ and takes the value $qv$ on
$v$, since the rows for the $h_d$ annihilate $W'$.
Thus the row for $\dd(H-P)$ annihilates $W'$. Taking $H-P$ as the
constant coefficient proves the claim.

Since $W'$ has smaller codimension than $W$ and $f\in\C[F]$,
induction on codimension now gives $H\in\C[F]$. Taking $W=0$
proves~\eqref{eq:laurent-closure}.
\end{proof}

\subsection{Arbitrary lists of exponents}\label{rph:SPARSETHRESH}
\begin{proof}[Proof of Theorem~\ref{rph:THRESH} for all lists]
By Proposition~\ref{rph:FULL} we may suppose $r=r(X)$ finite.
Take $\K$ to contain $X$, and choose $M$ divisible by $2h$ as in
Section~\ref{rph:CLASS}. The computation of $W$ there uses only that
the degrees are positive and distinct. It gives the following rule.
\[
   J_c=\{i:h\mid cD_i\},\qquad p_c=\#J_c,\qquad
   W=\operatorname{span}_{\K}\{e_i:i\notin J_c\}.
\]
Use the projection retaining precisely the coordinates in $J_c$.

\paragraph{Choosing a basis for this list.}
Put $\delta=\gcd(D_1,\ldots,D_k)$ and $q=M/h$.
The group generated by the $M$-th powers of the conjugates
of the $X^{D_i}$ has generators $\beta_j^{q\delta}$, $1\le j\le d$.
Indeed for each conjugate all the $\beta_j^{qD_i}$ occur, so
B\'ezout's identity gives the indicated generator, and the converse
follows by divisibility. Thus the argument of Section~\ref{rph:RANK}
gives $s=r$. Write $g^{v_j}=\beta_j^{q\delta}$. For every $N\ge1$,
\begin{equation}\label{eq:sparse}
  P_i([N]t)=\sum_{j=1}^d
    \beta_j^{cD_i/h}\,(t^{v_j})^{ND_i/\delta}\qquad(i\in J_c).
\end{equation}
The same character is counted just once even when it occurs at
several places. The divisibility defining $J_c$ ensures that its
coefficient agrees at those places.

\paragraph{Exactly which classes pass.}
Suppose $p_c<r$. Write $y_j=t^{v_j}$ in \eqref{eq:sparse}.
By Section~\ref{rph:RANK} these $y_j$ are independent coordinates
for a Pisot nonunit. For a Pisot unit their product is one and
any $d-1$ of them are independent. For a Salem number choose one
$y_j$ per reciprocal pair. All coefficients in the original sum
are nonzero and the $ND_i/\delta$ are distinct positive integers.
Lemma~\ref{lem:sparse} gives \eqref{eq:G} in all three cases.
If $p_c>r$, the target has larger dimension than the torus.
If $p_c=r$, either dominance already fails or the dominant map at
$N=1$ is generically finite. Precomposition with the squaring map
then gives degree at least $2^r$ and violates \eqref{eq:G}.
Thus the test is exactly $p_c<r$. Since $p_0=k$, applying
Theorem~\ref{rph:TUPLE} proves the assertion.
\end{proof}

\begin{corollary}\label{rph:SPARSERATE}
At finite threshold the largest upper density in
Theorem~\ref{rph:RATE} is
\[
 \frac{\#\{0\le c<h:\#\{i:h\mid cD_i\}\ge r(X)\}}{h}.
\]
For consecutive exponents the inner count is
$\fl{k\gcd(h,c)/h}$.
\end{corollary}
\begin{proof}
The test depends only on $c\bmod h$, with each such class repeated
$M/h$ times. In the consecutive case count the multiples of
$h/\gcd(h,c)$ among $1,\ldots,k$.
\end{proof}

\subsection{Polynomial centers with algebraic coefficients}\label{rph:COEFFICIENTS}

The same rational row must now work in every degree. Let
$A_1,\ldots,A_J$ be columns in $(\R\cap\overline{\Q})^k$, and take
\[
 \alpha_m=\sum_{j=1}^J A_j X^{jm}+O(1).
\]
This includes vectors of polynomial values at $X^m$. Discard the
constant terms, which have no effect on the class of bounded roundings.
Consider the condition
\begin{equation}\label{eq:independent}
 \lambda\in\Q^k,\quad \lambda^{\mathsf t}A_j=0\quad(1\le j\le J)
      \quad\Longrightarrow\quad \lambda=0.
\end{equation}
For finite $r=r(X)$, put $F=\Q(\beta)$ and define
\begin{equation}\label{eq:rows}
 L_c=\{\lambda\in\Q^k:
       (\lambda^{\mathsf t}A_j)X^{jc}\in F \quad(1\le j\le J)\},
 \qquad p_c=\dim_{\Q} L_c.
\end{equation}
Only $c\bmod h$ matters in this formula, since increasing $c$ by
$h$ multiplies each expression by $\beta^j$.

\begin{mainthm}[Coefficient criterion]\label{rph:COEFF}
Let $X>1$ be real algebraic. For any bounded rounding $z_m$ of
these centers the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Condition \eqref{eq:independent} holds and, when $r$ is finite,
$p_c<r$ for every $0\le c<h$.
\item $\UH_{\Q}(z_\bullet)$ holds.
\item $\UH_K(z_\bullet)$ holds for every number field $K$.
\item $\U(\alpha)$ holds.
\end{enumerate}
For each fixed error bound, one thin set over $\Q$ contains the
whole window at the times in the last column below. On the remaining
times we have uniform specialization.
\[
\begin{array}{@{}lll@{}}
 \toprule
 \text{independence} & \text{threshold} & \text{captured times}\\
 \midrule
 \text{fails}& \text{any} & \text{all}\\
 \text{holds}&\infty & \text{none}\\
 \text{holds}&r<\infty & m\bmod h=c\text{ with }p_c\ge r\\
 \bottomrule
\end{array}
\]
The density of the indicated times is the largest upper density
of visits to a fixed thin set over $\Q$.
\end{mainthm}

\begin{proof}
Choose a common Galois field $\K$ containing $X$ and the entries of
the $A_j$. Use the character group generated by the $M$-th powers
of all conjugates of $X$, even if $A_1=0$. Choose $M$ as in
Section~\ref{rph:TOR}, also divisible by $2h$ when $r$ is finite.
At the identity embedding the coefficient of the character
$X^{jM}$ is $A_j X^{jc}$. Here and below we name a character by
its value at $g$. Characters for different positive degrees belong
to disjoint Galois orbits, by the iteration in
Proposition~\ref{rph:FULL}.

\paragraph{Detecting a lost direction.}
A nonzero rational row annihilating every $A_j$ kills all the local
coefficients and therefore $W$. It factors through $\pi$ by a
nonzero row, which annihilates the projected map. Dominance already
fails at $N=1$ in every class. Henceforth assume \eqref{eq:independent}.

\paragraph{Computing the remaining dimension.}
If $r=\infty$, for each $X^{jM}$ we again find a place of growth
with zero coefficient, as in Proposition~\ref{rph:FULL}. A rational
row annihilating $W$ must then annihilate every $A_j$. Thus $W=\K^k$
and every class passes.

Suppose $r<\infty$. The places of growth for $X^{jM}$ are precisely
the infinite places represented by automorphisms fixing $\beta$.
At such a place the coefficient is $\sigma^{-1}(A_jX^{jc})$.
Consequently a rational row kills all differences for these
characters if and only if it belongs to $L_c$. This also kills
the differences for every conjugate character by equivariance.
No other characters contribute to $W$. Thus $L_c$ is exactly the
rational annihilator of $W$. Since $W$ has a rational basis, we may
take a basis of $L_c$ as the rows of $\pi$. Its target dimension
is $p_c$.

For $p_c\ge r$, use the same dimension and squaring obstruction
as in Section~\ref{rph:SPARSETHRESH}. We may therefore suppose
$0<p=p_c<r$, the case $p=0$ being automatic.

\paragraph{Grouping the coefficients by conjugate.}
Write $b_j=\pi(A_jX^{jc})\in F^p$. Choose $\tau_i\in\Gal(\K/\Q)$
with $\tau_i\beta=\beta_i$, and put $g^{v_i}=\beta_i^{M/h}$.
The projected Laurent map is
\[
    P([N]t)=\sum_{i=1}^d\sum_{j=1}^J
       \tau_i(b_j)(t^{v_i})^{Nj}.
\]
The choice of lift of each embedding of $F$ is immaterial.

The conjugate columns $\tau_i(b_j)$ span $\C^p$. Indeed if their
$\K$-span were proper, Galois stability would give a nonzero rational
annihilator by row reduction. Composing with $\pi$ would contradict
\eqref{eq:independent}. Scalar extension preserves the rank.

\paragraph{A rank estimate by averaging.}\label{rph:RANKAVG}
For a Pisot number use $n=d$ blocks, one for each conjugate.
For a Salem number use $n=d/2$ blocks by joining reciprocal pairs.
Let $V_i$ be the span of the columns in block $i$ and write
$\rho(S)=\dim\sum_{i\in S}V_i$. In either case a transitive group
permutes the $n$ blocks preserving all ranks. For the pairs this
uses $\tau(\beta_i^{-1})=(\tau\beta_i)^{-1}$.

Order the blocks and let $w_i$ be the rank gained on inserting
block $i$ after all its predecessors. Then
\[
 \sum_i w_i=p,\qquad
 \sum_{i\in S}w_i\le\rho(S).
\]
Indeed fewer predecessors can only increase each gain, by the
dimension formula for a sum of subspaces. Average the second inequality
over translates of $S$ to obtain
\[
       \rho(S)\ge p|S|/n,\qquad
       p-\rho(S)< n-|S|\quad(S\subsetneq\{1,\ldots,n\}).
\]
The strict inequality uses $p<n$.
In the coordinates of Section~\ref{rph:RANK}, apply
Lemma~\ref{lem:mixed} with independent variables for the nonunit,
product one for the unit, and both signs of the exponents for
the Salem case. We obtain \eqref{eq:G} for every required class.
Theorems~\ref{rph:TUPLE} and~\ref{rph:RATE}, with the period shortened
from $M$ to $h$ as before, give all the assertions.
\end{proof}

\section{Applications and boundary examples}

\subsection{Simultaneous symmetric groups}\label{rph:GROUP}
Let $2\le k<r(X)$ and put $q=X^m$. For each $2\le d\le k$ let
\[
 f_{m,d}(x)=\prod_{i=1}^d(x-iq)
   =x^d+\sum_{j=1}^d c_{d,j}q^j x^{d-j},\qquad
 c_{d,j}=(-1)^j e_j(1,\ldots,d),
\]
where $e_j$ denotes the elementary symmetric polynomial.
Floor each coefficient separately, writing
$\widetilde f_{m,d}(x)=x^d+\sum_{j=1}^d\fl{c_{d,j}q^j}x^{d-j}$.

\begin{corollary}\label{cor:groups}
For all sufficiently large $m$ the product of these rounded polynomials
has distinct real roots and
\begin{equation}\label{eq:direct}
 \Gal\left(\prod_{d=2}^k\widetilde f_{m,d}\Big/\Q\right)
 =\prod_{d=2}^k S_d
\end{equation}
in the action on the respective root sets. In particular the splitting
fields at that time are jointly linearly disjoint.
\end{corollary}

\smallskip\noindent\emph{Several copies of a given degree.}
Fix arbitrary nonzero integers $c_{d,j}$ and a nonempty finite family
of copies of degrees between $2$ and $k$. Some degrees may be absent.
For each degree $d$ use a single list of integer approximations
$A_{d,j}$ to $c_{d,j}q^j$. The copies of that degree are
\[
 x^d+\sum_{j=1}^d A_{d,j}x^{d-j}+s,\qquad
 s\ \text{running through distinct integer shifts}.
\]
The unshifted copy, if present, has $s=0$. For some $\epsilon>0$
the product is separable and its group is the full direct product,
with one $S_d$ factor per copy, for all sufficiently large $m$
uniformly for
\[
 \abs{A_{d,j}-c_{d,j}q^j}\le e^{\epsilon m},
 \qquad \abs{s}\le e^{\epsilon m}.
\]
For reality of all roots it suffices that each limiting polynomial
$x^d+\sum_j c_{d,j}x^{d-j}$ have $d$ distinct real roots.

\begin{proof}
We need transpositions supported on a \emph{single} copy. We
give two ways to obtain them for the generic family. The final
specialization and real-root arguments are common to both.

Use $Y_j=\fl{q^j}$ at specialization and express the chosen coefficients
as $c_{d,j}Y_j+b_{d,j}$, where the integers $b_{d,j}$ have size at most
$e^{\epsilon m}+O(1)$. Even for floors we must keep this correction
since $\fl{c_{d,j}q^j}$ can differ from $c_{d,j}\fl{q^j}$.
First take the $Y_j$ independent, keeping the corrections and shifts
fixed.

\smallskip\noindent\emph{First proof of the generic product, by a diagonal.}
Fix one copy of degree $d$ and introduce independent variables
$R_1,\ldots,R_d$. Set its coefficients equal to those of
$\prod_i(x+R_i)$ by solving for $Y_1,\ldots,Y_d$, leaving
$Y_{d+1},\ldots,Y_k$ free. This substitution is injective on the
parameter ring by independence of the elementary symmetric functions
and the assumption $c_{d,j}\ne0$.

To exchange $R_i$ and $R_j$ we use the diagonal $R_i=R_j$.
We need one rational point there where every other copy has distinct
roots within that copy. Consider the discriminants on the diagonal.
\begin{center}
\small
\begin{tabular}{@{}lp{.70\linewidth}@{}}
\toprule
Other copy & Why its discriminant does not vanish identically\\
\midrule
Lower degree & The first $d-1$ elementary symmetric functions remain
independent by the repeated-root argument of Lemma~\ref{lem:sums}.\\
\addlinespace
Same degree & At $R_1=\cdots=R_d=0$ the shift difference is nonzero
and all intermediate coefficients vanish.\\
\addlinespace
Higher degree & The constant term is still free, so we need only
avoid finitely many critical values.\\
\bottomrule
\end{tabular}
\end{center}
Thus each discriminant restricts to a nonzero polynomial. Their
product is nonzero and $\Q$ is infinite, giving one point for all
copies.

\smallskip\noindent\emph{Correcting the lift.}
Extend evaluation at this point to a homomorphism $\phi$ from the
integral closure of the new polynomial ring in an algebraic closure
of its fraction field $D$ to $\overline\Q$. Such an extension exists
by lying over. Lift the transposition to an automorphism
$\widetilde\tau$ of this algebraic closure. The two evaluations
$\phi$ and $\psi=\phi\circ\widetilde\tau$ agree on the new polynomial ring.

For a tuple $b$ listing the other roots, the values of $\psi(b)$
and of all $\phi(\sigma b)$ with $\sigma$ fixing $D$ form a finite
set of tuples. Choose a rational linear form separating that set.
Its value on $b$ is integral, and its minimal polynomial over $D$
has coefficients in the polynomial ring by normality. Factoring this
polynomial and applying $\phi$ shows that the value under $\psi$
coincides with one under $\phi\sigma$. Thus
\[
 \phi(\widetilde\tau b)=\psi(b)=\phi(\sigma b).
\]
Both automorphisms permute roots within each other copy. Since
$\phi$ separates the roots there, $\widetilde\tau b=\sigma b$.
Thus $\sigma^{-1}\widetilde\tau$ fixes $b$ and still exchanges
$R_i,R_j$ since $\sigma$ fixes $D$.
Figure~\ref{fig:single} shows which part of the lift must be undone.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,>=Latex,line width=.7pt]
\node at (1.1,.4) {lift $\widetilde\tau$};
\node at (5.3,.4) {correction $\sigma^{-1}$};
\node[anchor=east] at (-2,-.375) {selected pair};
\node[anchor=east] at (-2,-1.60) {other roots};
\foreach \id/\x/\tuple in {a/-1/b,b/3.2/{\sigma b},c/7.4/b}{
 \node (top\id) at (\x,0) {$-R_i$};
 \node (low\id) at (\x,-.75) {$-R_j$};
 \node[draw,rounded corners=2pt,minimum width=1.45cm] (all\id)
    at (\x,-1.60) {$\tuple$};
}
\draw[->,ink] (topa.east) -- (lowb.west);
\draw[->,ink,preaction={draw=white,line width=3pt}] (lowa.east) -- (topb.west);
\draw[->,ink] (topb.east) -- (topc.west);
\draw[->,ink] (lowb.east) -- (lowc.west);
\draw[->] (alla.east) -- (allb.west);
\draw[->] (allb.east) -- (allc.west);
\node[anchor=west] at (8.3,-.375) {exchanged};
\node[anchor=west] at (8.3,-1.60) {fixed};
\end{tikzpicture}
\caption{Isolating a transposition in the generic splitting field.
Follow each arrow from a root to its image. The tuple $b$ lists the
roots of all other copies. Since $\widetilde\tau b=\sigma b$ with $\sigma$
fixing $D$, the inverse $\sigma^{-1}$ restores every entry of $b$
and fixes the selected pair pointwise.}
\label{fig:single}
\end{figure}

The tail parameters are unchanged, and the remaining generators
of $D$ are the negatives of the roots of the selected factor.
Thus $D$ is finite over the original parameter field.
Restricting the resulting automorphisms to the splitting field
therefore gives individual transpositions in the original action.
A shared root of two factors is impossible, since a transposition
moving it in one would fix it in the other. These transpositions
generate the full product.

\smallskip\noindent\emph{Second proof of the generic product, by branch points.}
Proceed by increasing $d$. Over an algebraic closure of
$\Q(Y_1,\ldots,Y_{d-1})$ vary $Y_d$, which enters the new polynomials
only through the constant term and is absent from every earlier
degree. The polynomial with its constant term removed has independent
lower coefficients. Generically its critical points are simple and its
critical values distinct, and no difference between two critical values
is a prescribed nonzero difference of shifts. Indeed $x^d-\lambda x$
has these properties for generic $\lambda\ne0$, since its critical
values scale by $\lambda^{d/(d-1)}$ after choosing a $(d-1)$-st root.
Thus different copies have disjoint finite branch sets. Their
polynomials are pairwise coprime and share no root with earlier degrees,
since $Y_d$ is transcendental over the earlier splitting field.

A small loop around each finite branch value gives a transposition
in a single copy. As in Lemma~\ref{lem:sums} these generate $S_d$
there.

\smallskip\noindent\emph{Comparing the loop action with the generic group.}
Embed the algebraic
closure of the earlier coefficient field in $\C$. Label the
roots above a base point by specialization from the integral
closure of $\C[Y_d]$ in an algebraic closure of $\C(Y_d)$.
Along a loop consider all permutations within the copies that
make the continued lists specializations of the original labels.
They form a coset of the generic group, by conjugacy of the
specializations.

For each permutation this condition is closed.
It is tested by the specialized minimal polynomials of integer
linear combinations of the roots as in Section~\ref{rph:UNIFORM}.
The finitely many cosets thus give disjoint closed sets covering
the path. The initial coset contains the identity, hence so does the
last one. In particular the simultaneous permutation of the loop
comes from the generic group.

The resulting geometric group is the full product at this degree,
so the full new product is still present over the earlier splitting
field with $Y_d$ adjoined. Restriction onto the earlier group is
surjective, and adjoining the indeterminate leaves that group
unchanged. This proves the direct product by induction.

\smallskip\noindent\emph{Specializing the whole product.}
The total degree of the product is bounded in terms of the fixed
family. Its coefficient height is at most $C\epsilon m+O(1)$ for
fixed $C$, by expanding a fixed number of products. Apply Theorem
\ref{rph:THRESH} and Definition~\ref{rph:DEF} with $B=1$ and this
degree bound, taking $\epsilon$ small enough for the height budget.
The product stays separable. Its group injects into the product of
symmetric groups on the actual specialized factors and has the full
order, proving \eqref{eq:direct} and its extension.

Equality of the degree of the compositum with the product of the degrees gives the
claimed disjointness. In fact the other factors generate a field
of degree at most the product of their degrees as splitting fields.
Equality for the whole family forces multiplicativity of degrees
between any one splitting field and the compositum of the others.
This concerns a fixed finite family at a single time $m$.

\smallskip\noindent\emph{Reality of the roots.}
Take $\epsilon<\log X$. Substituting $x=qy$ and dividing by
$q^d$ gives coefficientwise convergence to the indicated limiting
polynomial. Around each simple real root take a small interval with
opposite signs at its endpoints, disjoint from the other such intervals
for that polynomial. All sign changes persist, and separability of
the entire product ensures distinctness across factors.
\end{proof}

\paragraph{Two quintics.}
For $X=3/2$ and $c_{d,j}=1$ the unrounded roots are $q$ times the
nonidentity $(d+1)$-st roots of unity, with splitting field
$\Q(\zeta_{d+1})$. The rounded quintic from the introduction therefore
passes from group $C_2$ to $S_5$ for all sufficiently large $m$.
Equivalently the generic monic quintic has group $S_5$ by the
fixed field of symmetric functions in five independent roots, and
Theorem~\ref{rph:THRESH} specializes it. In this example
$W=\K^5$ by Proposition~\ref{rph:FULL}. Since $S_5$ is
nonsolvable, no root of this irreducible quintic belongs to a
radical extension of $\Q$. Indeed, containing one root in such an
extension would put the splitting field in a solvable normal
extension.

For the split family the quintic before rounding is
\[
 x^5-15qx^4+85q^2x^3-225q^3x^2+274q^4x-120q^5 .
\]
For $q=(3/2)^m$ all its roots are rational. The rounded quintic has
five real roots and group $S_5$ for large $m$. Again none of the
roots is expressible by radicals. At the initial index, the
coefficient list at $m=1$ is $(1,-23,191,-760,1387,-912)$, illustrating
rounding toward $-\infty$ also for negative entries.

\paragraph{A repeated limiting root.}
Simplicity of the limiting roots is sufficient but unnecessary.
For $q=(3/2)^m$, flooring the two coefficients of $(x-q)^2$ gives
$x^2-\lceil2q\rceil x+\fl{q^2}$, with discriminant at least
$4(q^2-\fl{q^2})>0$ since $q^2$ is nonintegral. On the other hand
$x^2-2\fl q x+\fl{q^2}$ also has bounded coefficient errors and has
nonpositive discriminant because $\fl{q}^2\le\fl{q^2}$.

\subsection{Perfect powers with a varying exponent}\label{rph:POWERGAP}
Suppose $2<r(X)$ and put $D_m=a_{2m}-a_m^2$. For
$q=X^m=a_m+\theta$, $0\le\theta<1$, we have
\[
 D_m=\fl{2a_m\theta+\theta^2},\qquad 0\le D_m<2q .
\]
\begin{corollary}\label{cor:gap}
For all sufficiently large $m$,
\[
 D_m\ne y^n\qquad(y\in\Z,\ n\in\Z,\ n\ge2).
\]
Only finitely many indices $m$ give Fibonacci numbers $D_m$. For any fixed
$g\in\Q[H]$ of degree at least two, only finitely many indices
satisfy $D_m\in g(\Q)$.
\end{corollary}
\begin{proof}
Write $V=Y_2-Y_1^2$, a coordinate after a polynomial change of
variables. A fixed double cover $H^2=V$ suffices to exclude squares
eventually. The closed sets $V=0,1$ are also avoided eventually.

\smallskip\noindent\emph{Bounding the exponent.}
For $D_m>1$ write $D_m=s_m b_m^2$ with $s_m$ positive squarefree.
The moving polynomial
\[
 H^2-s_m V
\]
is irreducible generically by Eisenstein at $V$, yet it has the
specialized rational root $s_m b_m$. Its height is $\log s_m$ and
the input floors have $L_m=0$. By $\U(X,X^2)$ with fixed degree
bound there exists $c>0$ such that $\log s_m>cm$ for all late $m$.
If $D_m=y^n$, every prime of $s_m$ divides $y$. Thus $s_m\le |y|$
and
\[
 n\le\frac{m\log X+\log 2}{cm}.
\]
\noindent\emph{Excluding the remaining exponents.}
Only finitely many exponents remain, and each is excluded eventually
by $H^n-V$, Eisenstein at $V$. This order of argument gives a
single cutoff for all exponents. Alternatively, for odd $n$ one can
bound $y$ directly by specializing $H^2-yV$ at the root
$y^{(n+1)/2}$, since even exponents are already excluded by the
square case.

\smallskip\noindent\emph{Other fixed covers.}
For the Fibonacci and Lucas numbers $F_j,L_j$, the identity
$L_j^2-5F_j^2=4(-1)^j$ follows by taking the sum and scaled difference
of the $j$-th powers of the two roots of $x^2-x-1$. Thus $D_m=F_j$
would make one of $5D_m^2\pm4$ a square. Both $5V^2\pm4$ have simple
roots as polynomials in $V$ and hence give nontrivial double covers.
Finally $g(H)-V$ is irreducible over $\Q(Y)$ by linearity in the
independent variable $V$ and Gauss's lemma. This excludes all the
indicated polynomial values, including triangular and pentagonal
numbers.
\end{proof}

\subsection{Explicit failures at equality}\label{rph:EDGE}
For $X=1+\sqrt3$ let $X'=1-\sqrt3$. If $m$ is even then
$0<(X')^m<1$, so the integral trace gives $a_m+1=X^m+(X')^m$.
Using this also for $2m$ yields
\[
 \frac{(a_m+1)^2-(a_{2m}+1)}{2}=(XX')^m=2^m .
\]
The left side in independent variables is linear in the second
variable, hence nonsquare. All positive even times lie in the
resulting thin set, while one coordinate succeeds.

For $\varphi=(1+\sqrt5)/2$ the conjugate is $-\varphi^{-1}$.
The same trace argument gives
\[
 \fl{\varphi^{4n}}+3=(\varphi^{2n}+\varphi^{-2n})^2
 \qquad(n\ge1),
\]
with integral square root. This exhibits the obstruction in one
coordinate.

\subsection{Linear combinations and rational functions}\label{rph:LINEAR}
Let $a_1,\ldots,a_k>1$ be distinct real algebraic numbers, none an
algebraic integer, and $A$ a rational matrix with $k$ columns. Any
integer rounding of $A(a_i^m)_i$ with bounded coordinate errors has
the universal Hilbert property precisely when $A$ has full row rank.
Indeed its difference from $A z_m^0$ is bounded with bounded
denominators and takes finitely many values. For full row rank, the
inverse image of a thin set under each translated linear projection
is thin, since after linear changes the projection is a product
projection and the function field extension is purely transcendental.
Apply Proposition~\ref{rph:FULL}. Otherwise a nonzero rational left
null vector gives a linear combination taking finitely many values,
hence a finite union of proper hyperplanes.

In particular for real algebraic $X>1$ which is not an algebraic
integer and $R_i\in\Q(T)$ with polynomial parts $P_i$ at infinity,
\[
 \UH_\Q\bigl((\fl{R_i(X^m)})_i\bigr)
 \quad\Longleftrightarrow\quad
 1,P_1,\ldots,P_l\ \text{are linearly independent over }\Q .
\]
Discard any initial poles. Positive powers of $X$ remain nonintegral
and distinct, and the constant and proper fraction parts are bounded
since the latter tend to zero. The rank test on positive-degree
coefficients gives the assertion, also when they all vanish. For
example $T$ and $T+1/T$ are independent together with $1$, yet their
polynomial parts agree and their floors at $X^m$ differ by zero or one.

\subsection{Polynomial parts and shifted times}\label{rph:SHIFTS}

\paragraph{Rational functions at any base.}
Take a real algebraic $X>1$, and allow real algebraic
coefficients in $R_i(T)$. In Theorem~\ref{rph:COEFF} use the
positive-degree coefficients of the polynomial part $P_i(T)$
at infinity. Indeed, the proper fraction tends to zero at $X^m$,
and constants contribute a bounded error. One may assign arbitrary
values at the finitely many poles.

If the coefficients are rational, the test for $k$ functions is
particularly short:
\[
     1,P_1,\ldots,P_k\text{ linearly independent over }\Q,
     \qquad k<r(X).
\]
The first condition is exactly \eqref{eq:independent}. At finite
threshold $L_0=\Q^k$, so the second condition is necessary and
sufficient for all the dimension bounds.

\paragraph{The degree of the original base.}
For $r<\infty$, write $F=\Q(X^h)$ as before. We will use
\begin{equation}\label{eq:extension}
  X^a\in F\ \Longleftrightarrow\ h\mid a\quad(a\ge0),
  \qquad [\Q(X):F]=h,\qquad [\Q(X):\Q]=hd.
\end{equation}
If $X^a\in F$, every automorphism fixing $X^h$ fixes $X^a$.
Section~\ref{rph:CLASS} shows that this forces $h\mid a$.
The converse is immediate. Write $u=[\Q(X):F]\le h$.
The norm of $X$ down to $F$ has $h$-th power $\beta^u$.
Its real absolute value is $X^u$, so $h\mid u$. This proves
\eqref{eq:extension}. In particular, for rational coefficient
columns one can count the failed classes directly:
\[
 p_c=k-\dim_{\Q}\operatorname{span}\{A_j:h\nmid jc\}.
\]
Indeed $L_c$ is the simultaneous annihilator of these columns.

\paragraph{Affine times.}
Consider the $k$ entries $X^{d_i m+B_i}$, with $d_i$ positive
integers and $B_i\in\Z$. Group the entries by slope.
For each slope $j$, the numbers $X^{B_i}$ with $d_i=j$ must be
linearly independent over $\Q$. These separate tests give exactly
\eqref{eq:independent}. When they hold and $r<\infty$,
\[
 p_c=\sum_j\dim_{\Q}
 \left(F\cap\operatorname{span}_{\Q}
          \{X^{B_i+jc}:d_i=j\}\right).
\]
Indeed, on each block the row-to-value map is an isomorphism onto
the indicated span. In \eqref{eq:rows} we take its inverse image of
$F$ independently on each block.

\begin{corollary}[Adjacent times]\label{rph:ADJACENT}
For the centers $X^m,X^{m+1},\ldots,X^{m+k-1}$ the equivalent
properties of Theorem~\ref{rph:COEFF} hold exactly in the following
ranges:
\[
 \begin{array}{@{}ll@{}}
 \toprule
  r=\infty& k\le [\Q(X):\Q]\\
  r<\infty& k\le h(r-1).\\
 \bottomrule
 \end{array}
\]
\end{corollary}
\begin{proof}
There is one block, so independence amounts to the degree bound
in the first row. Now suppose $r<\infty$ and $k\le[\Q(X):\Q]$.
Multiplication by $X^c$ preserves the $\Q$-independence of
$1,X,\ldots,X^{k-1}$. Expand in the $F$-basis $1,X,\ldots,X^{h-1}$
and project onto its first component.
This projection preserves $X^{c+i}$ if $h\mid c+i$ and kills it
otherwise. Since the $k$ consecutive powers are independent over
$\Q$, we get
\[
 p_c=\#\{0\le i<k:h\mid c+i\}.
\]
All counts are at most $r-1$ exactly when $k\le h(r-1)$. This
last bound implies the degree bound by \eqref{eq:extension} and $r\le d$.
\end{proof}

\paragraph{Two comparisons.}
At $X=3/2$, arbitrary distinct positive slopes work without shifts.
Already two adjacent times fail. Indeed the integer
$2\fl{X^{m+1}}-3\fl{X^m}$ has absolute value less than $3$ by
the two rounding errors.

For $X=\sqrt{1+\sqrt3}$ the square is a Pisot nonunit of degree two.
Its norm is $-2$, so it cannot be a square in $\Q(\sqrt3)$.
Thus $X$ has degree four and $-X$ is a conjugate. Its modulus
excludes both Pisot and Salem at exponent one, so $h=r=2$.
Two adjacent times pass. For three, the test reads
\[
  \begin{array}{@{}cccc@{}}
   \toprule
   m\bmod2 & i\text{ counted} & p_c &\text{conclusion}\\
   \midrule
   0&0,2&2&\text{one thin set captures the whole window}\\
   1&1&1&\text{uniform specialization}\\
   \bottomrule
  \end{array}
\]
In particular the largest upper density of visits is $1/2$.

\subsection{Leading digits}\label{rph:DIGITS}
Take an integer $b\ge2$ and real algebraic $\alpha_1,\ldots,\alpha_k$.
For the centers $\alpha_i b^m$ the test reduces to
\[
           1,\alpha_1,\ldots,\alpha_k
               \text{ linearly independent over }\Q.
\]
Indeed $h=r=1$ and $F=\Q$. For a single column the absence of any
nonzero rational row with rational value gives both requirements of
Theorem~\ref{rph:COEFF}. For $0<\alpha_i<1$ choose the base-$b$
expansion without a tail of digits $b-1$. Padded on the left with
zeros to length $m$, the floor records the first $m$ digits after
the radix point.

\paragraph{One expansion.}
If $\alpha>0$ is algebraic and irrational, let $D_m=\fl{\alpha b^m}$.
There exists $c>0$ such that for all sufficiently large $m$,
\[
    D_m=s t^2,\quad s,t\in\Z,\quad s\ne0
             \quad\Longrightarrow\quad \log|s|>cm.
\]
Indeed the moving square cover $Y^2=sZ$ gives this bound whenever
$sD_m$ is a square, by the uniform root test. Here
$sD_m=(st)^2$. Moreover $D_m$ is eventually never a perfect power.
Each fixed exponent $n\ge2$ is excluded by $Y^n=Z$. For a large
odd exponent in $D_m=y^n$ one has $yD_m$ square and
$\log|y|\le (m\log b+\log(\alpha+1))/n$, contradicting the same
bound. Even exponents are covered by $n=2$.

\paragraph{Two expansions.}
For all sufficiently large $m$, the polynomial
\[
 x^5+\fl{(\sqrt2-1)10^m}x+\fl{(\sqrt3-1)10^m}
\]
has Galois group $S_5$. The required independence follows from
irrationality of $\sqrt2,\sqrt3,\sqrt6$, by squaring a putative
relation after isolating its rational term. To see the generic
group of $x^5+Ux+V$, specialize first to $x^5+5x+1$.
The squarefree reductions modulo $3$ and $2$ have factor
degrees $(5)$ and $(2,3)$ respectively. The resulting five-cycle
and the cube of the second permutation generate $S_5$.
Specialization embeds this action in the generic one. The
leading-digit criterion now preserves that action at the
displayed coefficients.

\section{Primes occurring with multiplicity one}\label{rph:SIMPLE}

\subsection{A reduced hypersurface in a moving family}\label{rph:REDUCED}
For $a\in\Z\setminus\{0\}$ write $e_p=\operatorname{ord}_p(a)$.
We distinguish three products. Each empty product equals~$1$.
\[
\begin{array}{@{}rcll@{}}
 R_1(a)&=&\prod_{e_p=1}p&\text{primes occurring exactly once},\\
 \operatorname{sf}(a)&=&\prod_{e_p\ \mathrm{odd}}p&\text{squarefree part modulo squares},\\
 \operatorname{rad}(a)&=&\prod_{e_p>0}p&\text{all prime divisors}.
\end{array}
\]
Thus $R_1(a)\mid\operatorname{sf}(a)\mid\operatorname{rad}(a)$.
For a finite set $T$ of rational primes put
$L_T(a)=\sum_{p\notin T}e_p\log p$.

\begin{mainthm}[Simple prime divisors]\label{rph:S1}
Take the centers of Section~\ref{rph:COEFFICIENTS} under
\eqref{eq:independent}. Call a time $m$ good if $p_c<r(X)$ for
$c=m\bmod h$ at finite threshold. At infinite threshold all times
are good. At the good times take $z_m\in\Z^k$ with $L_m(z_m)=o(m)$
and nonzero $G_m\in\Z[Y_1,\ldots,Y_k]$ squarefree over
$\overline{\Q}$, of bounded total degree and with coefficient
absolute values at most $e^{o(m)}$.

Use the lattice of Section~\ref{rph:COEFFICIENTS}. Include in $T$
every rational prime below a place at which some $g_j$ is a nonunit.
In this theorem and its proof put $a_m=G_m(z_m)$. Along the good
times these values are eventually nonzero and satisfy
\begin{equation}\label{eq:simple}
 \log B(a_m)=L_T(a_m)+o(m)
 \qquad(B=R_1,\operatorname{sf},\operatorname{rad}).
\end{equation}
On any class where $W=\K^k$, including every class at infinite
threshold, one may replace $L_T(a_m)$ by $\log|a_m|$.
\end{mainthm}

The main term counts all multiplicities outside $T$, even though
$R_1$ discards every repeated prime. In particular the total
contribution from $p\notin T$ with $e_p\ge2$ is $o(m)$.
High powers of the finitely many primes in $T$ require separate
attention.

\paragraph{Why reducedness matters.}
A double component would cost twice its local order in a height
calculation and count only once upon reduction. We first verify
that no double component is introduced by the change of variables
$Y=\Psi_b(t,Z)$ of \eqref{eq:Psi}. This is the point where we
use the specific coefficient model.

Fix a good class $m=Mn+c$ for the centers of Theorem~\ref{rph:S1}.
In the coordinates $(\pi,J)$ this substitution reads $(P(t)+b,Z)$.
For any translated parameter $b$, its Jacobian, using logarithmic
derivatives in $t$, has full row rank both generically and modulo
each Laurent prime. Indeed, when $W=\K^k$ only the identity block
occurs. Otherwise the rank argument of Lemma~\ref{lem:mixed}, with
\eqref{eq:coeff-rank} supplied by the averaging argument of Section~\ref{rph:COEFFICIENTS}, applies to
$P$. To see that it applies in the lattice itself, the conjugate
characters generate the lattice, so the original variables are
integer power products of their values. Thus passing to the
characters preserves transcendence degree. A logarithmic relation
on the independent characters has all coefficients zero. In the
product-one case the only relations are constant across the blocks.
These are precisely the two tests in the proof of that lemma.
The rank persists on adjoining $Z$. A prime of positive $Z$-degree
cannot divide a nonzero minor in the torus variables, and for a
torus prime the test works coefficient by coefficient.

\begin{lemma}\label{lem:reduced}
For such a good class, let $\theta$ substitute $\Psi_b$ over the
parameter field $E$ of Lemma~\ref{rph:GEN}. If $G\in E[Y]$ is
nonzero and squarefree, so is $\theta G$ in $E[t^{\pm1},Z]$.
\end{lemma}
\begin{proof}
Embed $E$ in $\C$ as before. It suffices to prove the assertion
in the larger Laurent ring, since extension of the coefficient
field preserves nonunits. Generic row independence and the chain
rule give injectivity by differentiating a relation of least degree.

Suppose a Laurent prime $q$ satisfies $q^2\mid\theta G$, and put
$I=\theta^{-1}((q))$. For any $H\in E[Y]$, the chain rule modulo
$q$ gives
\[
     q^2\mid \theta H \quad\Longrightarrow\quad
             \partial_i H\in I\quad\text{for every }i .
\]
Choose $F\in I$ of least degree among nonzero members and
$j$ with $\partial_jF\notin I$. Write $\theta F=qf$ and, for
$U\in I$, write $\theta U=qu$. Subtracting $f\,d(\theta U)$ from
$u\,d(\theta F)$ and using the same row independence gives
\[
 u\,\theta(\partial_j F)-f\,\theta(\partial_j U)\equiv0\pmod q.
\]
If $I$ had a nonzero member with $\partial_j U=0$, take one of
least degree. Then $q\mid u$, so every partial derivative of $U$
belongs to $I$, still with zero $j$th derivative. In characteristic
zero this contradicts minimality, since $I$ contains no nonzero
constant.

Thus $I$ meets the ring in the other variables trivially.
Localizing there gives a prime in a polynomial ring in one variable
over a field. Hence $I$ has height one and is generated by a single
prime $P_0$. Since $P_0\mid F$, also $\partial_jP_0\notin I$.
Write $G=P_0H$. Now $\partial_jG\in I$ forces $H\in I$, contrary to
squarefreeness.
\end{proof}

\subsection{One more boundary divisor}\label{rph:TWIN}

How can we bound a sum with multiplicities by a count that includes
each prime just once? Reduction to infinity in the coordinate $1/G$
will force divisibility. Squarefreeness will make one copy of the
enlarged boundary suffice in the local estimate.

\begin{proposition}\label{prop:twin}
Use the local approximations and a splitting $(\pi,J)$ of
Section~\ref{rph:TOR}. Fix $0\le c<M$ and let $n$ run through a strictly
increasing subsequence, with $m=Mn+c$, $z_m\in\Z^k$ and
$L_m(z_m)=o(m)$. Embed a finitely generated extension $E/\K$ into
the ring of $\K$-valued sequences modulo eventual equality (germs),
fixing $\K$. Require each fixed element to have height $o(n)$ on
evaluation, as in Section~\ref{rph:PARAM}. Let
\[
 0\ne G\in R=E[t_1^{\pm1},\ldots,t_s^{\pm1},Z_1,\ldots,Z_l]
 \quad\text{be squarefree}.
\]
In this subsection let $(b_n)$ be an integer sequence eventually equal to
$G(t_n,Z_n)$, evaluating the coefficients and taking $Z_n=Jz_m$.
Then $b_n\ne0$ eventually. Given any finite set $S_0$ of places of
$\K$, there is a fixed finite $S\supseteq S_0$ containing all infinite
places and all places where any $g_j$ fails to be a unit, such that
\begin{equation}\label{eq:twin}
 \sum_{v\notin S}-\log|b_n|_v
 \ \le\ \log\operatorname{rad}(b_n)+o(n).
\end{equation}
\end{proposition}

\begin{proof}
\emph{Two boundaries on one model.}
Use generators of $E/\K$ as parameters. Their values eventually
satisfy the defining relations of the affine model they generate,
since the ideal of relations is finitely generated. They are generic
there since every nonzero element of $E$ has an inverse in the germs.
Lemma~\ref{rph:GEN} gives eventual nonvanishing of
$b_n$ and extends evaluation to $E(t,Z)$. In
Section~\ref{rph:MODEL} take $L'=E(t,Z)$ and include
$\xi=1/G$ as a map to $\PP^1$ in the simultaneous graph. On the
smooth projective model $Y'$ use the two reduced divisors
\[
 D=(f_0^*D_0^0)_{\rm red},\qquad D^+=\bigl(D+(\xi)_\infty\bigr)_{\rm red}.
\]
Resolve so that $D^+$ has geometric simple normal crossings.
Up to a unit, a local equation of $D$ is a subproduct of the parameters
cutting out $D^+$, so $D$ has the same property.
Every pole of $\xi$, including any exceptional or vertical pole,
belongs to $D^+$. The generic lifts $y_n\in Y'(\K)$ satisfy
$\xi(y_n)=1/b_n$ eventually.

\smallskip\noindent\emph{Where one copy suffices.}
Write $\delta,\delta^+,e$ for local equations of $D,D^+,\vE_0$
respectively, using \eqref{eq:effective}. We claim that a fixed
integer $C\ge0$ and an effective divisor $A_1$ on $B_0$ with
$h_{A_1}(b'_n)=o(n)$ give
\begin{equation}\label{eq:onepole}
 \xi\,\delta^+ e^C a_1\delta^C\quad\text{regular},
 \qquad a_1\text{ a local equation of }\pi_B^*A_1 .
\end{equation}
Consider first a pole off $D$ dominating $B_0$. Its center on
$\Spec R$ contains $G$, and $\delta^+$ vanishes at the pole.
\begin{itemize}
\item In codimension one the center is $(q)$ for a prime element $q$
of the Laurent polynomial ring. Write $\delta^+=a/b$ in lowest terms
over $R$, possible since the model is birational. As $a=b\delta^+$
vanishes at the pole, $q\mid a$ and hence $q\nmid b$. Squarefreeness
gives $q\nmid G/q$. Thus $\delta^+/G=(a/q)/(b(G/q))$ is regular there.
\item In higher codimension the Jacobian vanishes by the
two-parameter argument of Section~\ref{rph:POLE}. Thus $e$ has
positive order, and $e^C$ absorbs any remaining pole.
\end{itemize}
On $D$ use $\delta^C$. For poles with nondense image in $B_0$ use the
hypersurface sections of Section~\ref{rph:POLE} with sufficient
multiplicities to form $A_1$. There are only finitely many poles, and
normality gives \eqref{eq:onepole} from these codimension-one checks.

\smallskip\noindent\emph{From the local equation to multiplicities.}
Use the same $\omega$ and $A_0$ for both boundaries. Put
\[
 \vJ^+=\Div(\omega)+D^++\pi_B^*A_0
       =\vJ+(D^+-D).
\]
In local frames the coefficients $j,j^+$ of the two rational sections
satisfy $j^+\delta=u j\delta^+$ for a unit $u$, by writing $\omega$
in the same regular frame. In particular $\vJ^++H_v$ is effective
and \eqref{eq:inside} holds for both sections.

As in Section~\ref{rph:LOG}, spread out these data and
\eqref{eq:onepole} together. Use a common model for the two metrics
and the base corrections, and include the coordinate maps in the
counting model. Enlarge $S_0$ to $S$ once for all these choices.
At $v\notin S$ the reduction misses $D$ by \eqref{eq:outside}.
Thus $\delta$ is a unit, $j$ is divisible by $e$ since $H_0$ is
absent, and $j^+$ is divisible by $\delta^+$. In integral frames at
this reduction, \eqref{eq:onepole} gives
\[
 \left|b_n^{-1}j^+j^C a_1\right|_v\le1
 \quad\Longrightarrow\quad
 -\log|b_n|_v\le
 \lambda_{\vJ^+,v}(y_n)+C\lambda_{\vJ,v}(y_n)+\lambda_{A_1,v}(b'_n).
\]
The last term contributes $o(n)$ outside $S$ by
Section~\ref{rph:POLE}. Read Figure~\ref{fig:twin} from the common
point $y_n$ to see how the two counts bound the remaining terms.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small,
  pathline/.style={->,draw=ink,semithick},
  tag/.style={font=\footnotesize,align=center}]
\node (y) at (0,0) {$y_n$};
\node (d) at (1.5,.78) {$D$};
\node (p) at (1.5,-.78) {$D^+$};
\node (zero) at (5.65,.78) {$N_S^{(1)}=0$};
\node (rad) at (5.65,-.78) {$N_S^{(1)}\le\log\operatorname{rad}(b_n)$};
\node (old) at (11.1,.78) {$C\sum_{v\notin S}\lambda_{\vJ,v}=o(n)$};
\node (new) at (11.1,-.78)
  {$\sum_{v\notin S}\lambda_{\vJ^+,v}\le\log\operatorname{rad}(b_n)+o(n)$};
\draw[pathline] (y) -- (d);
\draw[pathline] (y) -- (p);
\draw[pathline] (d) -- node[tag,above] {no contact} (zero);
\draw[pathline] (p) -- node[tag,above] {only over\\$p\mid b_n$} (rad);
\draw[pathline] (zero) -- node[tag,above] {\eqref{eq:vojta}} (old);
\draw[pathline] (rad) -- node[tag,above] {\eqref{eq:vojta}} (new);
\end{tikzpicture}
\caption{The two applications of \eqref{eq:vojta} at $y_n$.
For each boundary the arrows give the truncated count outside $S$
and then a bound on the corresponding sum of local heights.
The factor $C$ multiplies only the old term, whose count is zero.}
\label{fig:twin}
\end{figure}

\begin{samepage}
\smallskip\noindent\emph{Two truncated counts.}
For $D$ the count is zero. For $D^+$ a contact outside $S$ forces
$\xi$ to reduce to infinity, since the old coordinates are integral
there, including $t_j^{-1}$. Hence the corresponding prime ideal
contains $b_n$ and therefore $\operatorname{rad}(b_n)$. These distinct
prime ideals are pairwise comaximal, so their product contains
$(\operatorname{rad}(b_n))$. Taking norms gives, also for ramified primes,
\[
 N^{(1)}_S(D^+,y_n)
 =\frac{1}{[\K:\Q]}\sum_{\text{contacts }v\notin S}\log\#\kappa(v)
 \le\log\operatorname{rad}(b_n).
\]
\end{samepage}

Apply \eqref{eq:vojta} twice over $\K$ in degree one, with the same
big bundle $A$ of Section~\ref{rph:COUNT}. For each fixed $\epsilon>0$
genericity eventually avoids both exceptional sets. Add
$h_{A_0}(b'_n)=o(n)$ and subtract the inside sum using
\eqref{eq:inside}. For $(B,F)=(D,\vJ)$ and $(D^+,\vJ^+)$ this gives
\[
 \sum_{v\notin S}\lambda_{F,v}(y_n)
 \le N_S^{(1)}(B,y_n)+\epsilon h_A(y_n)+o(n)+O_\epsilon(1).
\]
Subtract the count, divide by $n$ and take the upper limit.
Since $h_A(y_n)=O(n)$, letting $\epsilon$ decrease to zero gives
\eqref{eq:count} for $D$ and an upper bound
$\log\operatorname{rad}(b_n)+o(n)$ for the outside sum of
$\lambda_{\vJ^+,v}$. The local inequality summed outside $S$
now gives~\eqref{eq:twin}.
\end{proof}

\subsection{Recovering the untruncated sum}\label{rph:PRIMECLASS}

\begin{proof}[Proof of Theorem~\ref{rph:S1}]
Write $\alpha_m^0=\sum_j A_j X^{jm}$. The bounded difference
between $\alpha_m$ and $\alpha_m^0$ changes $L_m(z_m)$ by at most
a constant on the good classes. Thus we can work with $\alpha_m^0$.
On the other classes extend $z_m$ by $\lfloor\alpha_m^0\rfloor$ and
$G_m$ by the constant $1$. This preserves the bounds and squarefreeness.
Fix a good class $m=Mn+c$ of the lattice period. Start on any
infinite subsequence of that class. Apply Section~\ref{rph:PARAM}
to two sets of parameters together.
\[
\begin{array}{@{}ll@{}}
 \toprule
 \text{parameters} & \text{reason for small height}\\
 \midrule
 b_n=\pi z_m-P(t_n) & \text{Lemma~\ref{rph:SMALL}}\\
 \text{coefficients of }G_m & \text{integer size bound and fixed degree bound}\\
 \bottomrule
\end{array}
\]
The shift and polynomial are now represented by $b$ and $F\in E[Y]$
over one finitely generated parameter field $E$. In particular $F$
is nonzero and squarefree. A nonconstant squared factor over $E$
would specialize to one at every sufficiently late time of this
subsequence, since each nonzero coefficient in $E$ stays nonzero.
By Lemma~\ref{lem:reduced} the same properties hold for
\[
             G=F(\Psi_b(t,Z))\in E[t^{\pm1},Z].
\]
Its value is eventually $a_m$. Thus the integer sequence in
Proposition~\ref{prop:twin} is now $a_{Mn+c}$. Start with $S_0$
consisting of the infinite places and those above $T$.

\paragraph{The places added to $S_0$.}
At each of the finitely many $v\in S\setminus S_0$, all $g_i$
are units, so every term in the local expansion of $G$ has weight
zero. Corollary~\ref{rph:LOCALGROWTH} gives $\log|a_m|_v=o(n)$.
Here $s>0$ because the lattice contains $X^M$.
Returning those terms to the left of \eqref{eq:twin} and grouping
the normalized absolute values over each rational prime gives
\[
 L_T(a_m)\le\log\operatorname{rad}(a_m)+o(m).
\]
If $W=\K^k$, take $J$ to be the identity. Then $G$ depends only on $Z$,
and $Q_v=0$ at every finite place. All finite weights vanish, so we can restore every
finite place in $S$, even where some $g_i$ is a nonunit. This gives $\log|a_m|$ in place of $L_T(a_m)$.

\paragraph{From distinct to simple primes.}
Write $C_T=\sum_{p\in T}\log p$. For $a=a_m\ne0$ the entire cost
of repeated factors outside $T$ is bounded by
\[
 0\le \sum_{\substack{p\notin T\\e_p\ge2}} e_p\log p
   \le 2\bigl(L_T(a)-\log\operatorname{rad}(a)+C_T\bigr),
\]
since $e\le2(e-1)$ for $e\ge2$.
Thus $\log R_1(a)\ge L_T(a)-o(m)$, and
$\log\operatorname{rad}(a)\le L_T(a)+C_T$ gives the other bound.
These estimates hold on a further subsequence of every initial
subsequence. Any violation would persist with a fixed positive
margin after division by $m$ on some subsequence, or give infinitely
many zero values. Both alternatives are impossible. There are only
finitely many classes to join. Applying the displayed bound to the
resulting estimate for the radical gives the $o(m)$ bound on repeated
prime factors outside $T$ over all good times.
\end{proof}

\begin{example}[A prime that must be excluded]\label{rph:NONUNIT}
For $X=2+\sqrt2$ take $k=1$, $z_m=\fl{X^m}$ and $G(Y)=Y+1$.
The polynomial $x^2-4x+2$ gives a Pisot nonunit of degree two
and hence rank two. Write $\gamma=2-\sqrt2$. Since
$0<\gamma<1$, the positive integer $a_m=z_m+1$ is $X^m+\gamma^m$
for $m\ge1$. This trace sequence starts at $2,4$ for $m=0,1$
and satisfies $a_{m+2}=4a_{m+1}-2a_m$.
Induction gives $2^{\fl{m/2}}\mid a_m$. Thus for $m\ge2$,
\[
 \log a_m-\log\operatorname{rad}(a_m)
   \ge(\fl{m/2}-1)\log 2.
\]
Even with just one good coordinate we cannot replace $L_T(a_m)$
by $\log|a_m|$ in general.
\end{example}

\subsection{The gap between two rounded powers}\label{rph:GAPPRIME}

Let $X>1$ be real algebraic with $2<r(X)$. Write $a_m=\fl{X^m}$, $D_m=a_{2m}-a_m^2$.
We sharpen Corollary~\ref{cor:gap}. For each of
$B=R_1,\operatorname{sf},\operatorname{rad}$ we have
\begin{equation}\label{eq:gapmain}
                  \log B(D_m)=m\log X+o(m)
\end{equation}
in the following three situations.
\begin{itemize}[nosep]
 \item $r(X)=\infty$, in particular $X=3/2$.
 \item The first exceptional power $\beta=X^h$ is Salem.
 \item The threshold is finite and $h\nmid m$.
\end{itemize}

\paragraph{The Pisot correction.}
For finite threshold and $m=hn$, write $F=\Q(\beta)$ and
$\beta=\beta_1,\ldots,\beta_d$ for its distinct conjugates.
Put $\rho=\max_{i>1}|\beta_i|$ and
\[
 b_j=a_{jm}-\operatorname{Tr}_{F/\Q}(\beta^{jn})
 \quad(j=1,2),\qquad
 \Delta=\sum_{v\ \mathrm{finite}}
       \min_{i<j}\bigl\{-\log|\beta_i\beta_j|_v\bigr\}.
\]
We use a finite Galois number field containing $\beta$, with the
normalization of Section~\ref{rph:TOR}. Only finitely many places
contribute. Now suppose that $\beta$ is Pisot. Eventually
$b_j\in\{0,-1\}$ since the other conjugates have modulus less than
one. At each multiple $m=hn$ the observed offsets determine the
main term, regardless of how often each case occurs. We have
$\log B(D_m)=n\,s(b_1,b_2)+o(m)$, where
\begin{equation}\label{eq:delta}
 s(b_1,b_2)=
 \begin{cases}
  \log\beta & b_1=-1,\\
  \log(\beta\rho) & b_1=0,\quad b_2=-1,\\
  \log(\beta\rho)-\Delta & b_1=b_2=0.
 \end{cases}
\end{equation}
All displayed slopes are strictly positive. Thus $D_m$ eventually
has a prime divisor of multiplicity one in every case.

\begin{proof}
\emph{When the first row is free.}
This holds at infinite threshold and when $h\nmid m$ by
Section~\ref{rph:CLASS}. Apply the simple prime argument to
$Y_2-Y_1^2$, which is squarefree since its $Y_2$ derivative is one.
If both coordinates are free there is no finite correction. If
only the second coordinate survives, the substituted polynomial is
\[
                     P(t)+b-Z_1^2 .
\]
All characters in $P$ have nonpositive weight at finite places by
the integrality in Lemma~\ref{rph:SMALL}. The term $-Z_1^2$ has
weight zero and persists. The maximum at each finite place is again zero,
so the proof of \eqref{eq:simple} yields
$\log B(D_m)=\log|D_m|+o(m)$.
Take $Z_1=Y_1$ among the free coordinates.
At the infinite place induced by $\K\subset\C$, apply
Corollary~\ref{rph:LOCALGROWTH} to $Z_1-Q_{v,1}(t)$.
Its translated form $U_{v,1}$ has weight zero. This gives
$\log(X^m-a_m)=o(m)$, with $X^m-a_m>0$ eventually.
Since $D_m\ge0$ and is eventually nonzero,
\[
 X^m(X^m-a_m)\le D_m+1\le 2D_m,\qquad D_m\le 2X^m.
\]
This proves \eqref{eq:gapmain} in these classes.

\paragraph{When $m=hn$.}
Work now with base $\beta$ and exponents $1,2$, taking the lattice
period for this base. The two offsets $b_1,b_2$ range over a finite
set, also for Salem numbers since the nonprincipal conjugates
have modulus at most one. Fix their values and a class of $n$
for this lattice. Write $u_i$ for the Laurent monomial, including
the residue factor, with value $\beta_i^n$. The two trace coordinates
leave no free row. The gap is the value of
\begin{equation}\label{eq:gappoly}
 H=\sum_i u_i^2+b_2-\left(\sum_i u_i+b_1\right)^2
   =-2\sum_{i<j}u_i u_j-2b_1\sum_i u_i+b_2-b_1^2 .
\end{equation}
The two trace rows are exactly the surviving power sums. Since
$2<r(X)$ the rank test of Section~\ref{rph:REDUCED} applies.
Lemma~\ref{lem:reduced} therefore gives squarefreeness of $H$.

For the weight calculation a term in \eqref{eq:gappoly} must
survive collection of equal characters. Here are the relevant
collision checks.
\begin{itemize}[leftmargin=*,itemsep=2pt]
\item The single characters are distinct, even after common
powering, by the unique dominant conjugate.
\item Consider a pair $(i,j)$, excluding an inverse pair for Salem.
Send $\beta_i$ to $\beta$ by a Galois automorphism. The other factor
then has modulus $1$ for Salem. For Pisot its product with $\beta$
has modulus greater than $1$, since the other $d-2$ factors have
modulus less than $1$ and the norm is a nonzero integer.
A matching term must therefore contain $i$. Cancel this character.
Distinctness of the remaining single characters gives the same pair,
and none is constant since each conjugate can be sent to $\beta$.
\item Inverse pairs contribute only to the constant. In the Salem
case we will need only surviving noninverse pairs and, if $b_1\ne0$,
the single terms.
\end{itemize}

\paragraph{Summing the local weights.}
Take a finite set $T$ of rational primes containing those below
the nonunit places of the generators. Let $S$ consist of all infinite
places and all places above $T$. Apply Proposition~\ref{prop:twin}
and remove its extra places as in Section~\ref{rph:PRIMECLASS}.
This equates the prime
logarithms, up to $o(n)$, with the sum of the outside logarithms.
By the product formula this sum is $\sum_{v\in S}\log|D_m|_v$.
Write $n=M_\beta k+c$ with lattice period $M_\beta$.
Corollary~\ref{rph:LOCALGROWTH} gives the rate per unit $k$
at each place of $S$. Divide by $M_\beta$ and sum to get the
rate per unit $n$. The fixed residue factors do not affect it.

For Salem numbers a pair consisting of the large conjugate and a
conjugate on the unit circle realizes the infinite maximum.
Every conjugate is a unit at the finite places. This gives
$\log\beta$ in total. For Pisot numbers the calculation is as follows.
\[
\begin{array}{@{}llll@{}}
\toprule
(b_1,b_2) & \text{leading term at infinity}
            &\text{infinite sum}&\text{finite sum}\\
\midrule
(-1,*) & u_i           &\log\beta&0\\
(0,-1) & u_i u_j       &\log(\beta\rho)&0\\
(0,0)  & u_i u_j       &\log(\beta\rho)&-\Delta\\
\bottomrule
\end{array}
\]
In the first row, if $b_2=0$ or $-1$, the constant $b_2-b_1^2$
is nonzero. All finite weights are nonpositive, so any nonzero
constant gives maximum zero. When both offsets vanish only the
pair terms remain. This proves \eqref{eq:delta}.

For positivity use the bound on the minimum of pair sums by their
average. By the product formula,
\[
 \Delta\le \frac2d\log|\operatorname{N}_{F/\Q}\beta|
   \le\frac2d\bigl(\log\beta+(d-1)\log\rho\bigr).
\]
Hence $\log(\beta\rho)-\Delta\ge
\frac{d-2}d\log(\beta/\rho)>0$.
The finitely many linear rates all have a common positive lower
bound, proving the assertion about simple prime divisors.
\end{proof}

For Pisot $\beta$ the correction is intrinsic. To see this directly, take two Galois
fields of definition and a common multiple of the two lattice
periods. At multiples $n$ of this common period evaluate
\[
        \operatorname{Tr}_{F/\Q}(\beta^{2n})+b_2
        -\operatorname{Tr}_{F/\Q}(\beta^n)^2,\qquad b_2=-1,\ 0 .
\]
No floor condition is imposed here. Use all places above one common
finite set of rational primes containing the exceptional primes for
both lattices. By the local growth formula and the product formula
the untruncated sum outside that set, divided by $n$, tends to
the rate in the corresponding row of the table. Comparing first
$b_2=-1$ and then $b_2=0$ gives the same $\rho$ and $\Delta$ in both
fields.

We can also group the correction by rational prime. Choose one
place above $p$ and put $\nu_p(y)=\log|y|_v/\log|p|_v$.
The Galois group acts transitively on the places above $p$ and
permutes the roots, so the minimum below is independent of this
choice. Summing the local degrees above $p$ gives
\[
 \Delta=\sum_p\min_{i<j}
   \{\nu_p(\beta_i)+\nu_p(\beta_j)\}\log p .
\]

\subsection{Discriminants of root fields}\label{rph:DISC}

The same estimate measures the size of a number field even when its
defining polynomial has been rounded independently at each time.

\begin{corollary}\label{cor:disc}
Suppose $r(X)=\infty$. Let $d\ge2$ and
\[
 f(x)=x^d+\sum_{j=1}^d c_jx^{d-j}\in\Z[x],
 \qquad \Disc f\ne0,\qquad c_j\ne0\quad(1\le j\le d).
\]
Choose integers $v_{m,j}=c_jX^{jm}+O(1)$ and form
$f_m(x)=x^d+\sum_{j=1}^d v_{m,j}x^{d-j}$.
Eventually $f_m$ is irreducible with group $S_d$. For any root
$\alpha_m$ put $K_m=\Q(\alpha_m)$ and
$I_m=[\mathcal O_{K_m}:\Z[\alpha_m]]$. Then
\[
\begin{aligned}
 \log|\Disc K_m|
   &=\log R_1(\Disc f_m)+o(m)=d(d-1)m\log X+o(m),\\
 \log I_m&=o(m).
\end{aligned}
\]
For each of the two rounded quintics in Section~\ref{rph:GROUP},
the logarithm of the absolute discriminant of the degree-five
root field has main term $20m\log(3/2)$.
\end{corollary}

\begin{proof}
The group assertion follows from Section~\ref{rph:GROUP}.
The universal monic discriminant $\mathcal D(Y_1,\ldots,Y_d)$
has integer coefficients by the fundamental theorem on symmetric
polynomials applied to the squared Vandermonde product.

\paragraph{The branch polynomial.}
In characteristic zero substitute
$Y_j=(-1)^j e_j(x_1,\ldots,x_d)$. This identifies the coefficient
ring with the symmetric subring. If $\mathcal D$ were a product
of two nonunits, each image would be divisible by one difference
$x_i-x_j$ and hence, by symmetry, by every difference. After
division by $x_i-x_j$, the quotient changes sign under the
transposition $(i\,j)$, so it too vanishes on $x_i=x_j$.
Thus both factors would contain $(x_i-x_j)^2$, although
$x_i-x_j$ has multiplicity exactly two in the squared Vandermonde.
This proves geometric irreducibility, also for $d=2$.

\paragraph{Two bounds for the field discriminant.}
Write $v_{m,j}=c_j\fl{X^{jm}}+b_{m,j}$. The integer shifts belong
to a finite set. Each substitution $Y_j\mapsto c_jY_j+b_{m,j}$
is invertible in characteristic zero. Apply Theorem~\ref{rph:S1}
in the full-space case to these finitely many polynomials. With
$D_m'=\Disc f_m$ we obtain
\[
 \log R_1(D_m')=\log|D_m'|+o(m),\qquad
 X^{-d(d-1)m}D_m'\longrightarrow \Disc f\ne0 .
\]
The limit follows by scaling every root by $X^{-m}$ in the
Vandermonde product and using continuity in the coefficients.

The discriminant of the power basis is $D_m'$. The absolute
change-of-basis determinant from an integral basis to this lattice
is its index $I_m$, so
\[
 D_m'=I_m^2\Disc K_m.
\]
Thus $R_1(D_m')$ divides $|\Disc K_m|$, which in turn divides
$|D_m'|$. The logarithms of the two outer terms differ by $o(m)$.
This proves both assertions. For the quintics the initial polynomials have distinct
roots and nonzero coefficients, and $r(3/2)=\infty$.
\end{proof}

\appendix
\section{Finite checks and scope of verification}\label{app:checks}

\paragraph{The geometric-series quintic.}
For $1\le m\le10000$ we tested the rounded geometric-series
quintic from the introduction, computing $\fl{3^{jm}/2^{jm}}$
by exact integer division.
At each index there is a prime giving irreducible reduction and
another giving squarefree factor degrees $2+3$. At $m=1$ the
polynomial is $x^5+x^4+2x^3+3x^2+5x+7$ and the two primes are
$2$ and $5$. Taking the first prime of each kind, the largest one used was
$271$ at $m=3841$.
To compare the two reductions, fix the splitting field over $\Q$.
At a prime of this field above either witness, distinct roots
remain distinct because the polynomial is monic and its reduction
is squarefree. A Frobenius element acts on their residues by
$x\mapsto x^p$. Both permutations are fixed-point free, and their
fifth and sixth powers, respectively, are trivial. The only possible
cycle types are therefore $(5)$ and $(2,3)$. Cubing the latter gives
a transposition. Its conjugates by the $5$-cycle give a connected
graph since $5$ is prime, so the group is $S_5$ throughout this range.
Thus none of its complex roots is expressible by radicals over
$\Q$ at any of these indices.

For reproducibility, scan primes $p<300$ in increasing order.
For each reduction $f$, first exclude a linear factor by checking
$\gcd(f,x^p-x)=1$, or by evaluating $f$ on all residues in the
independent calculation. Only two factorization types remain.
\[
 \begin{array}{@{}lcc@{}}
 \toprule
 \text{Factor degrees}
 &\deg\gcd(f,x^{p^2}-x)&\text{Independent check modulo } f\\
 \midrule
 5 & 0 & x^{p^5}=x\\
 2+3 & 2 & x^{p^6}=x\\
 \bottomrule
 \end{array}
\]
These tests work since $x^{p^j}-x$ is the
squarefree product of monic irreducibles of degrees dividing $j$.
The two calculations agreed on every first witness and on the
following complete list of squares in the same range, using integer
square roots to test the differences.
\[
\begin{array}{@{}rrrr@{}}
\toprule
 m&a_m&a_{2m}&D_m\\
\midrule
 1&1&2&1^2\\
 2&2&5&1^2\\
 4&5&25&0^2\\
 23&11222&125949925&129^2\\
\bottomrule
\end{array}
\]
This calculation concerns only $X=3/2$ and the geometric-series
quintic. It supplies no test of the split quintic or simultaneous
groups, and no upper bound for a last exception beyond the tested
range.

\paragraph{Two finite models.}
For \eqref{eq:map} take $s=l=L=D_0=1$, $b_1=1$,
$F=t^2(Z+t+1)$ and $A_1=t^{2a}$. Use the three pairs
$(\lambda(u),Q)=(u,-t),(-u,t^{-1}),(0,0)$ as a linear algebra test.
Here $c_+=3a$, $c_-=-a$, and $\cI'_B$ is $\cI_{B-a}$ shifted by
$(-2a,0)$, empty for $B<a$. The total weight of $F$ is $2-1+0=1$.
The calculation of the $108$ matrices for $1\le B\le9$ and $1\le a\le4$
also follows from a formula valid for all $B,a\ge0$.
After clearing $F^a$, the columns are translates of the coefficients
of $F^a$ and $t^{2a}$ over the field with $101$ elements.
The kernel and deletion argument of Section~\ref{sec:etale}
gives the same column space before and after deletion, of dimension
$2(B+1)^2-\max(0,B-a+1)^2$. The combined deleted weight is
$a\max(0,B-a+1)^2$.

For \eqref{eq:product}, pure adjacent block
interchanges and a shift-one interchange of the end blocks gave
group order $d!N^{d-1}$ for $2\le d\le7$, $1\le N\le9$ in all $54$
cases. These checks test the finite operations only. The proofs
above supply the general rank estimates and the actual inertia
actions.

\paragraph{Descent on all rational points.}
Let $K/B$ be finite separable. In $B^k$ take the tests given by
a nonzero equation or by a $B$-root of $F(Y,H)$ irreducible over
$B(Y)$ with $H$-degree at least two. They characterize thin sets by
the affine argument in Proposition~\ref{rph:AVOID}. Suppose the
intersection of a thin set over $K$ with $B^k$ is not thin over $B$.
Some single basic test over $K$ already has this property. Write
$T$ for its intersection with $B^k$. There is an ultrafilter on $B^k$
containing $T$ and avoiding all the tests over $B$, since no finite
union of those tests covers $T$.

Work in the field of germs of $\overline B$-valued functions modulo
this ultrafilter. The germs $Y$ of the coordinate functions are
algebraically independent over $B$ by avoidance of equations, hence
also over $\overline B$. This rules out the first test. Every
$B$-valued germ algebraic over $B(Y)$ belongs to $B(Y)$. Indeed if
its minimal polynomial had degree at least two, clearing denominators
would give a forbidden root test on a set in the ultrafilter.

For the second test, choose a root $y(z)\in K$ at each $z\in T$,
extending arbitrarily elsewhere. For each $B$-embedding $\sigma$
of $K$ into $\overline B$, the germ of $\sigma y$ satisfies the
nonzero equation $\sigma F$ over $\sigma(K)(Y)$ and hence is algebraic
over $B(Y)$. For $b\in K$ the sum of the conjugates of $by$ is
therefore algebraic over $B(Y)$. This trace is $B$-valued, so it
belongs to $B(Y)$. For a basis $b_i$ of $K/B$ with trace-dual
basis $b_i^*$, take traces pointwise to recover the $B$-coordinates of $y$,
\[
  y=\sum_i b_i\Tr_{K/B}(b_i^*y)\in K(Y),
\]
contradicting irreducibility. This proves the descent, including its restriction
to integer inputs for $B=\Q$.

\paragraph{Keeping the original field in the image argument.}
Here is the direct argument promised in Section~\ref{rph:NEC}.
Write $K=\K$ and $U=P([N]t)$. In the nondominant case take a nonzero
complex equation on $U$. Substituting $\pi Y-b$ preserves its
nonvanishing as a polynomial because the affine projection has a
section. Applying a $\Q$-linear functional on $\C$ nonzero on one
coefficient gives a proper rational equation on the integer points.

In the dominant case suppose that $\C(t)$ contains an element
algebraic over $\C(U)$ but outside that field. Multiplying it by a
nonzero element of $\C[U]$ makes it integral over $\C[U]$, by clearing
denominators in the minimal polynomial and scaling by the resulting
leading coefficient. Now
\[
  \C[U]\subseteq (K[t]\setminus\{0\})^{-1}\C[t].
\]
This localization is integrally closed. Thus for some nonzero
$q\in K[t]$ we can take the element to be $p/q$ with $p\in\C[t]$.

Fix $q$. Among all such numerators giving an algebraic element
outside $\C(U)$, take one with the fewest nonzero terms. Normalize
one coefficient to $1$. For $\sigma\in\operatorname{Aut}(\C/K)$,
the difference $r=p-\sigma p$ has smaller support and $r/q$ is
algebraic over $\C(U)$. Hence $r/q\in\C(U)$. If $r\ne0$, subtract a
complex multiple of $r$ from $p$ to cancel a term on its support.
This again gives an algebraic element outside $\C(U)$ with fewer
terms. Thus $p$ is fixed.

The fixed field here is $K$. Indeed a
scalar outside $K$ can be mapped to a distinct conjugate if algebraic
and to its translate by $1$ if transcendental. This defines an
embedding of the field generated by the scalar over $K$ into $\C$.
It extends to an automorphism by matching transcendence bases and
then passing to algebraic closures. Both bases have cardinality
$\abs{\C}$ because their ground fields are countable.

Consequently $p/q\in K(t)$. Choose a nonzero polynomial in $U,H$
annihilating $p/q$ with the fewest terms and again normalize one
coefficient to $1$. Its difference from any conjugate is a relation
with fewer terms and hence zero. This gives a relation over $K$.
The coordinates of $U$ are algebraically independent, so this proves
algebraicity over $K(U)$. Membership in $K(U)$ would imply membership
in $\C(U)$.

Clear the denominators of the minimal polynomial over $K(U)$. Its
degree is at least two. Substituting $\pi Y-b$ preserves irreducibility
over $K(Y)$ since the remaining coordinates are freely adjoined.
The product of the root by the leading coefficient is integral over
the Laurent polynomial ring, so it lies in that ring and can be
evaluated at every torus point. Where the leading coefficient stays
nonzero we can divide back to get a root over $K$. The remaining
points lie on the proper hypersurface defined by that coefficient.
This proves thinness of the whole image with the polynomial tests.

\paragraph{From sequences to covers.}
We relate the two intermediate statements about covers to the
proof. The field of parameters and the
simple extension generated by a root are mapped to sequences in
$\K$ modulo eventual equality. For the latter map one may first
pass to a further subsequence. On $E(t,Z)$ the map is evaluation
at the parameters and the observed coordinates. A nonzero element
of a field maps to a unit, hence is eventually nonzero. This is
a separate assertion for each element.

In \texttt{RPH.Series.LiftEtale}, $E/\K$ is finitely generated,
its elements have height $o(n)$ on evaluation and $E$ is algebraic
over its subfield of rational-valued germs. The last restriction
is specific to the reduction of Section~\ref{rph:NONZERO}, where
the parameters before extending constants are rational. All these
properties hold for the chosen field by \texttt{RPH.Series.sample\_field}.
Theorem~\ref{rph:ETALE} does not require this rationality restriction.

To recover its lift hypothesis, take finite generators and equations
on an affine open for the simple extension over an affine parameter
model, inverting the finitely many denominators needed for the map.
The equations hold and these denominators are nonzero eventually.
This supplies the required $\K$-points. The conclusion concerns the
integral closure of $R$ in the extension, even where the chosen
equation does not give a normal model. The abstract data also allow
$s=0$. Then there are no growing characters, $W=0$, $l=0$ and
$R=E$, so finite separability gives the conclusion directly.

The conclusion \texttt{RPH.Series.EtaleSplits} gives a root over
$\overline E(t,Z)$ after some positive power substitution in $t$.
It allows a countable characteristic-zero field $E$ algebraic over
a subfield $D$, using an embedding into an algebraic closure of $D$.
The proof of Corollary~\ref{rph:SPLIT} applies since this algebraic
closure embeds into $\C$. The generic algebra of the pulled-back
normalization is a product of copies of $\overline E(t,Z)$, so
projection to one factor gives the root.

\paragraph{The coefficient fields in the threshold argument.}
For the coefficient maps of Lemma~\ref{lem:sums}, write
$T=\C(e_1,\ldots,e_p)$ in the $r$ rational variables $y_i$ there,
taking the elementary symmetric functions of the $w_i$ in the
reciprocal case. For $0<p<r$ one needs every element of
$\C(y_1,\ldots,y_r)$ algebraic over $T$ to lie in $T$.
For $p=0$ this follows from algebraic closedness of the constants.
For $p=r$, dominance alone would not suffice. For instance,
$\C(y^2)$ is a proper subfield of $\C(y)$ of index two.

In the geometric proof the cover of coefficient space first
orders the roots and then lifts them. A loop in that space acts
on every entry of the ordered list by continuation in the
single-root cover. Thus it acts simultaneously on the choices,
with the same permutation of the blocks. In the fixed-product
case these choices must stay in the prescribed product class.
Transitivity on single roots alone would give no such conclusion.

\paragraph{Formal verification.}
The parameterized Lean statements expose five general hypotheses. They are
purity of the branch locus, factoriality of regular local rings
\cite[Tags 0BMB and 0AG0]{Stacks}, comparison of covers with finite
permutation actions \cite[Exp.~XII, Theorem 5.1]{SGA}, the general
geometry and height theory in
\texttt{geometric\_and\_arithmetic\_setup}, and the truncated
inequality in \texttt{truncated\_height\_inequality}.
The last two declarations are from \cite{VJTLean}.
Theorems~\ref{rph:THRESH}--\ref{rph:COEFF} use all five inputs.
Theorem~\ref{rph:S1} uses only factoriality, the setup and the truncated
inequality. The module \texttt{RPHInputs} supplies the proofs in this
build. See~\texttt{RPH.Final.entryI} through \texttt{RPH.Final.entryIV}.
The separate verification \cite{Suth} covers the truncated inequality.

\smallskip\noindent\emph{Main results.}
The proof files in the accompanying repository use Lean
4.35.0 with mathlib revision \texttt{56a00585}. We give some entry
points, all in the namespace \texttt{RPH}.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
\textbf{Result}&\textbf{Declaration}\\
\midrule
Distinct exponents & \texttt{Main.sparse\_threshold}\\
Laurent models & \texttt{Main.local\_tuple}\\
Visits on a union of classes & \texttt{Main.local\_union}, \texttt{Main.local\_frequency}\\
Arbitrary coefficients & \texttt{Coeff.criterion}, \texttt{Coeff.frequency}\\
Whole windows & \texttt{Visits.all\_windows}, \texttt{Coeff.capture\_width}\\
Adjacent times & \texttt{Coeff.times\_finite\_criterion},
  \texttt{Coeff.times\_infinite\_criterion}\\
Leading digits & \texttt{Coeff.leading\_digits\_criterion}, \texttt{Digits.decimal}\\
Simple primes & \texttt{Coeff.Data.simple\_primes\_on\_good}\\
Difference of floors & \texttt{SimplePrime.Gap.finite\_threshold}, \texttt{SimplePrime.gap\_infinite}\\
Root-field discriminants & \texttt{Disc.fields}, \texttt{Disc.quintics}\\
\bottomrule
\end{tabular}
\end{center}

The prime estimates use the setup, the truncated inequality and
factoriality. For each prescribed admissible $T$ see
\texttt{Coeff.Data.simple\_primes}. For bounded changes of center
see \texttt{Coeff.Data.simple\_primes\_on\_good\_of\_boundedDiff}.
The absolute-value formula
on one full-space class is \texttt{Coeff.Data.simple\_full}.
The assertions on the degree and Galois group of
the rounded families also use the two other inputs through
Hilbert specialization.

\smallskip\noindent\emph{Uniformity.}
For power tuples the definition \texttt{RPH.Uniform} records the varying field, degree, heights,
discriminant and both inclusions of permutation images after relabeling.
The three root tests of Section~\ref{rph:UNIFORM} are equivalent to
$\U$ by \texttt{RPH.uniform\_iff\_root\_exclusion},
\texttt{RPH.uniform\_iff\_rational} and
\texttt{RPH.uniform\_iff\_irreducible}. For general centers the
corresponding four declarations have the suffix \texttt{At}.
For the diagonal sequence in \eqref{eq:small}, see
\texttt{RPH.not\_uniformOn\_iff}.
\par The proofs treat root orderings, resolvents and traces, including
the bounds for each construction. For the small basis there are
two proofs. One uses a power basis, the other a volume estimate
(\texttt{RPH.BasisVolume.reductionAt}). The code uses Kronecker substitution with
Mignotte's bound for monic factors.

\smallskip\noindent\emph{Thin sets and the boundary.}
On all rational points \texttt{RPH.Pointwise.comparison} identifies
polynomial tests with thinness for integral schemes, using the degree
of the induced extension of function fields. Descent holds for finite
separable extensions in \texttt{RPH.Pointwise.Extension.descent}.
The proofs include exponential avoidance from $\U$
(\texttt{RPH.Covers.exponential}), the regular action of a Galois
group through a primitive element (\texttt{RPH.Primitive.specialization\_on})
and the necessity argument using the finite normalization
(\texttt{RPH.Pointwise.necessity}). For surjective affine maps
\texttt{RPH.PointAffine.thin\_pull} treats all rational points.
At and above the finite threshold \texttt{RPH.BoundaryFull.threshold}
gives dominance, equality of degrees over the splitting field and
over $\C$, divisibility by $2^r$ and a thin set containing an
infinite subsequence at even times. For the same translate,
\texttt{RPH.BoundaryPoints.threshold} proves thinness of the full
image on splitting-field points, its cylinder and the restriction
to rational points.
\par Suppose the projection has the same dimension $s>0$ as the
torus and the map before the power substitution is dominant.
For any such class the degree calculation is
\texttt{GeometricField.pullback\_degree}.
Its application to squaring gives the obstruction to \eqref{eq:G}
in \texttt{GeometricField.square\_obstruction}. The classification
also detects failure directly by a sign change.

\smallskip\noindent\emph{Local models and genericity.}
The development constructs the Galois field, torus and rational
projection, allows each prescribed multiple of the torsion exponent
(\texttt{RPH.Frame.exists\_at}) and bounds the projected shifts.
For a finite list of Laurent models, \texttt{RPH.Main.laurent\_result}
combines the tests, the windows and the visit counts.
From one real Laurent expansion per class, use
\texttt{RPH.Main.laurent\_seed\_result}.
\par The finite criterion \texttt{RPH.GeometricField.finite\_criterion}
uses the geometric generic fiber, the finite \'etale algebra of roots
and the norm argument in Proposition~\ref{rph:KUM}.
The proof with prime divisors is \texttt{RPH.Kummer.principal\_tests}.
The translated coordinate criterion is \texttt{RPH.RegularConstants.psi\_iff}.
The formalization
\cite{SubspaceLean} gives the fixed Subspace Theorem in the required
form via \texttt{RPH.Specialization.fixed}. The proofs of genericity
and dominance are \texttt{RPH.Specialization.generic\_rows} and
\texttt{RPH.Specialization.dominates}, the latter using \eqref{eq:G}.
For total degree the dimension ratio and the moving bound are
\texttt{powers\_subsequence} and \texttt{matrix\_liminf}
in \texttt{Moving.Total}. The rational closure of the parameter
sequence and its extension to $\K$ are used in
\texttt{RPH.ParameterRational.irreducible\_roots}.

For consecutive powers \texttt{RPH.Main.real\_threshold} uses
the complex roots of the minimal polynomial to distinguish the Pisot
and Salem cases.
The applications of purity and comparison are
\texttt{RPH.Series.purity\_of\_branch} and
\texttt{RPH.Splitting.etale\_splits}. The latter includes the lattice
calculation, the common power, descent of all the projections and
passage to the generic point.

\smallskip\noindent\emph{Heights and ramification.}
In \texttt{ModelHeight}, \texttt{exists\_parameter\_model}
constructs the fixed smooth base. The proofs in its
\texttt{OverBase} namespace include
\texttt{simultaneous\_resolution}, the pullback of the product of
coordinate bundles in \texttt{target\_bundle}, and the identification
of the boundary for all the translated coordinates.
The code constructs compatible local bases, verifies the effective
Cartier divisors for all the translates
(\texttt{RPH.LogForm.all\_effective}) and bounds the poles uniformly
on finitely many charts. The same sections give the local equations
and the comparison of norms in
\texttt{RPH.ModelHeight.OverBase.logarithmic\_model}.
The interior Jacobian calculation and the pullbacks of the pole
corrections enter \texttt{jacobian\_reach} in the same namespace.
The bound on the denominators in \eqref{eq:denom} then follows from
\texttt{RPH.ModelHeight.pole\_bound\_over\_base}.

The proof in \texttt{RPH.ModelHeight.pole\_bound\_three\_heights}
uses both the comparison of the three heights in Section~\ref{rph:COUNT}
and the two inequalities through the local height of the pole divisor
in Section~\ref{rph:POLE}. It gives \texttt{RPH.Main.by\_heights},
which uses the full torus image for necessity.

\smallskip\noindent\emph{From covers to specialization.}
For finite extensions the deduction from lifted points is given
by \texttt{RPH.Main.etale\_of\_points}.
The deduction of \'etaleness includes the one-denominator calculation,
the kernels and bases of Section~\ref{sec:etale} and the order of
the two limits. The local factor two and the estimates for the
half-width boxes are proved in \texttt{RPH.IntegralSharp.arch\_bound}
and \texttt{RPH.BoxHalf.middle\_error}. The finite tests are chosen
before the rounding.
For general centers \texttt{RPH.Main.by\_conjugatesAt} combines
the product over embeddings, the short basis from volume estimates
and the additive height bound for monic factors obtained by local
compactness. The version \texttt{RPH.Main.by\_exact\_bounds} uses
the bounds of Section~\ref{rph:ROOTK}, the factor labels and
orbit divisibility. See \texttt{RPH.Ordering.models\_eventually}
for the discriminant and monic model, and
\texttt{RPH.Sharp.of\_test} for the converse from the irreducible test.

\smallskip\noindent\emph{The three power-sum families.}
The threshold proof includes \eqref{eq:rank}, \eqref{eq:powers}
and the algebraic proof of Lemma~\ref{lem:sums} over $\C$
in \texttt{RPH.FreeClosure.tests}, with transfer to arbitrary
characteristic-zero fields as in \texttt{RPH.SumFibres.pair}.
In the product and reciprocal cases \texttt{product\_ring} and
\texttt{pair\_ring} in \texttt{FreeClosure} give polynomial
representatives of the same integral multiple.
For the second proof the code constructs the ordered \'etale
covers and the local permutations, proves the boundary relation
for generating loops and verifies \eqref{eq:product}.
The open on the geometric generic fiber, the corresponding ordered
cover and connectedness by transport of all lifts are treated
together in \texttt{RPH.Ordered.Geometric.tests}. This test
gives the threshold in \texttt{RPH.Main.by\_connectedness}.
The direct comparison of embeddings in \texttt{RPH.Ordered.tests}
gives it independently in \texttt{RPH.Main.by\_monodromy}.

\smallskip\noindent\emph{Exponents and coefficient columns.}
The Laurent calculation for arbitrary distinct exponents gives
\texttt{RPH.Sparse.pair} and \texttt{RPH.Sparse.product}.
For vector coefficients, \texttt{mixed\_rows} and
\texttt{fixed\_rows} in the same namespace implement
Lemma~\ref{lem:mixed}. The orbit ranks, the conjugate columns
and the identification of $L_c$ enter
\texttt{RPH.Coeff.arithmetic}. The rate in
Corollary~\ref{rph:SPARSERATE} is computed in
\texttt{RPH.Main.sparse\_frequency}. The example with adjacent
powers of the quartic base is \texttt{RPH.Coeff.quartic\_frequency}.

\smallskip\noindent\emph{Applications.}
The one-coordinate obstruction, the two trace identities,
the threshold of the Salem quartic, the two discriminants at a
repeated limiting root and the five distinct real roots for the
second quintic are checked directly. For $X=3/2$ the code proves
\eqref{eq:G} in five coordinates. With the inputs above, it gives
eventual $S_5$ for both quintics. The splitting field before
rounding, the relative errors and the failure of solvability by
radicals are included in \texttt{RPH.Radical.transition}.
For the simultaneous groups the diagonal argument is formalized
in \texttt{RPH.Joint.generic\_direct}, with the degree assertion for
the root substitution in \texttt{RPH.Joint.finite\_model}. The specialization, disjointness
and real-root conclusions are given by \texttt{RPH.Joint.simultaneous},
\texttt{RPH.Joint.Direct.linearDisjoint} and
\texttt{RPH.Main.from\_threshold}. The alternative proof by
varying the constant term includes disjointness of the branch
sets in \texttt{RPH.Critical.joint\_separate}.
The comparison on each path is \texttt{RPH.GroupComparison.monodromy}.
The induction on the degrees and specialization give
\texttt{RPH.Main.joint\_by\_monodromy}. The same inputs suffice
for the linear and rational function criteria and for
\texttt{RPH.Main.gap\_threshold}.
The code includes both proofs of the exclusion of varying exponents.
The two-root formula and the double covers in the Fibonacci and
trace examples are proved in \texttt{RPH.GapBinet.fibonacci\_below}
and \texttt{RPH.GapBinet.trace\_cover}.

\smallskip\noindent\emph{Finite computations.}
For the geometric-series quintic, \texttt{RPH.FinitePrimeFactors.least}
identifies both least witnesses at every index from $1$ to $10000$,
and \texttt{RPH.FinitePrimeGroup.all\_rows} proves irreducibility
and the full symmetric action throughout this interval.
The conclusion about every complex root is verified in
\texttt{RPH.ChartCriteria.quintic\_table}.
The equivalence in \texttt{RPH.FiniteSquares.full\_rows} verifies
all entries of the square table and excludes every other index
in the interval. These conclusions are independent of the geometric
inputs above. The orders of the $54$ finite permutation groups
follow from \texttt{RPH.FiniteProduct.checks}. The column spaces,
ranks and weights of the $108$ matrices are verified in
\texttt{RPH.FiniteMatrix.matrices\_108}.

\smallskip\noindent\emph{External verification.}
The separate verification \cite{Suth} includes the truncated height
inequality \cite{VJTLean} in Lean 4.34.1 with mathlib revision
\texttt{d13f23b7}. Our Lean 4.35.0 build uses the original definitions
and checks the degree-one application and the construction of the
counting model from coordinate maps. In Section~\ref{rph:TWIN} the
truncated count vanishes for $D$ and is bounded by
$\log\operatorname{rad}(b_n)$ for $D^+$.
This build includes the proof of the truncated inequality.

\paragraph{Project and AI assistance.}
The project repository is
\url{https://github.com/ixixi/rounded-powers-hilbert}.
AI tools assisted with proof development and checking, preparation
of the English manuscript, Lean formalization and the finite
computations.

\end{document}